\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=1in,headheight=15pt,headsep=16pt]{geometry}
\usepackage{booktabs,enumitem,xcolor,fancyhdr,tikz}
\usetikzlibrary{arrows.meta,calc}
\definecolor{ink}{HTML}{16314C}
\definecolor{sea}{HTML}{00655B}
\definecolor{warm}{HTML}{A13B1E}
\usepackage[colorlinks=true,citecolor=sea,linkcolor=sea,urlcolor=sea,
bookmarksnumbered=true,bookmarksdepth=2,hypertexnames=false,
pdftitle={Universal Tours and Fixed Routes for Steiner Forest},
pdfauthor={Mohammad Hajiaghayi}]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\OPT}{\operatorname{OPT}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\len}{\operatorname{len}}

\newcommand{\hd}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\head}[1]{\hd{#1}}
\newcommand{\subhead}[1]{\par\medskip\noindent\textbf{#1.}\enspace}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\cost}{\operatorname{cost}}

\newcommand{\cC}{\mathcal C}
\newcommand{\cD}{\mathcal D}

\newcommand{\vol}{\operatorname{vol}}

\newcommand{\MST}{\operatorname{MST}}
\newcommand{\norm}[1]{\lVert #1\rVert_2}
\newcommand{\nuc}[1]{\lVert #1\rVert_*}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\ee}{\mathrm e}
\newcommand{\lab}{\mathcal I}
\newcommand{\ms}{\mu}
\newcommand{\A}{\mathcal A}

\newcommand{\bo}{\mathbf 1}

\newcommand{\Ent}{\operatorname{Ent}}
\newcounter{procedure}
\newenvironment{procedure}[2]{\par\medskip\noindent\begin{minipage}{\linewidth}\refstepcounter{procedure}\label{#1}%
\noindent{\color{ink}\textbf{Algorithm \theprocedure.\enspace #2}}\par\nobreak
\vspace{1pt}\hrule height .45pt\smallskip
\begin{enumerate}[label=\arabic*.,leftmargin=1.85em,topsep=0pt,itemsep=2pt]}
{\end{enumerate}\smallskip\hrule height .45pt\end{minipage}\par\medskip}
\setlist{topsep=3pt,itemsep=1pt,parsep=0pt,leftmargin=1.65em}
\AtBeginDocument{\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt plus 2pt minus 2pt}
\setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Universal Tours and Oblivious Steiner Forest\par}
\vspace{5pt}
{\large Mohammad Hajiaghayi\par}
{\small University of Maryland, College Park\quad
\href{mailto:hajiagha@umd.edu}{\texttt{hajiagha@umd.edu}}\par}
\end{center}

\begin{abstract}
In the universal traveling salesman problem (TSP), a single cyclic
order must serve every requested subset of a metric space. For oblivious
Steiner forest or Steiner tree, we fix a path for each pair of vertices and charge
each edge in the union of the requested paths once.
For queries of $k\ge2$ points in infinite-dimensional Hilbert space,
the sphere argument of Erschler and Mitrofanov gives the exact
supremum $\lfloor k/2\rfloor$ for the closed-tour ratio of every order.
For an $n$-vertex square grid we obtain a lower bound of
$\Omega((\log n)^{0.51})$ and an upper bound of $O((\log n)^{2/3})$.
On weighted planar graphs we construct an order with ratio
$O(\log n/\log\log n)$. For fixed paths, we prove an $O(\log n)$
upper bound for arbitrary positive edge lengths in planar graphs and
a matching lower bound on unit grids.
The lower bound holds both for subsets of a fixed matching and for
demands to a common root.
On general graphs our lower bounds are
$\Omega((\log n)^{3/2}/(\log\log n)^2)$ for tours and
$\Omega((\log n)^{3/2}/(\log\log n)^{9/2})$ for fixed paths to one root.
For both problems we give randomized algorithms with expected polynomial
running time and simultaneous ratio $O((\log n)^{3/2})$ on finite
Hilbert metrics and on subsets of $\ell_\infty^q$ with $q=O(\log n)$,
under the input assumptions of Section~\ref{sec:geo}.
\end{abstract}

\section{Introduction}\label{sec:intro}
How well can one tour serve every subset of a metric space?
Once we know the subset, we may skip unrequested points but
must preserve the cyclic order of the remaining points. In network
design the analogous choice is a path for every pair of vertices.
When the demands become known, we take the union of their paths.
We compare the cost in each model with the optimum for the given
query.

\hd{Universal TSP}
Let $X$ be a metric space with distance $d$. Fix a cyclic order $\pi$
of $X$. On a finite set $S$ of $k\ge2$ points, list its elements
$x_1,\ldots,x_k$ in the restricted order and set $x_{k+1}=x_1$ to
close the tour. Define
\[
 \ell_\pi(S)=\sum_{i=1}^k d(x_i,x_{i+1}),\qquad
 \OPT_{\rm tsp}(S)=\min_{\sigma}\ell_\sigma(S),
\]
where the minimum ranges over all cyclic orders of $S$.
The approximation ratio of $\pi$ is the supremum of
$\ell_\pi(S)/\OPT_{\rm tsp}(S)$ over the allowed queries.
The universal traveling salesman problem asks for an order minimizing
this ratio. In the path variant we use a linear order and omit the
return edge in both costs. Closing a path at most doubles its length,
and deleting an edge from a tour cannot increase its length. We use
this factor-two comparison only for asymptotic bounds.

There are two parameters. We may order an entire space and bound the
loss on sets of $k$ points. Alternatively we may choose the order
separately for each finite space of $n$ points and serve all its
subsets. In a planar graph metric the $n$ points are the vertices of
a connected planar graph and $d$ is shortest-path distance. Our square
grid has unit edges between lattice neighbors. We also consider the
Euclidean distance on the same sites. A Hilbert metric is the distance
induced by the norm of a real Hilbert space.

\hd{Oblivious Steiner tree and Steiner forest with fixed routes}
In a connected undirected graph $G=(V,E)$ with positive edge lengths
$w$, choose one simple path $P_{xy}$ of original edges for each
unordered pair. A set $D$ of demands costs
\[
          w\!\left(\bigcup_{\{x,y\}\in D} E(P_{xy})\right).
\]
Here $w$ sums the weights of the distinct edges, regardless of
the direction of traversal. The Steiner forest optimum is the minimum
weight of a subgraph connecting every demand pair. The subgraph may
join different pairs and use additional vertices. In the single-sink
case all pairs have the form $\{x,o\}$ for a common root $o$ fixed
in advance. The optimum is the cost of a Steiner tree. The prescribed
paths to $o$ may diverge after meeting. Requiring all paths to lie
in one spanning tree imposes an additional restriction.
We take ratios only when the optimum is positive. Trivial queries
have cost zero. Unless specified otherwise, logarithms are natural.

\hd{Our results}
For universal TSP, the distinction between the two parameters is
already visible in Hilbert space. An order of the entire space can
perform as poorly as the triangle inequality permits. On a finite
Hilbert metric, dimension-independent guarantees depend only
polylogarithmically on $n$. In the plane, the geometry of an optimum
path permits a different improvement. We show that every grid order
loses more than a square root of the logarithm, while slowly rotating
projections suffice for the two-thirds power. A different order uses
a planar embedding and remains effective on graphs with unbounded
degree and arbitrary edge-length ratios.

For fixed routes, restricting the demands to a matching or to a
single root still forces logarithmic loss on a grid. We prove the
matching planar upper bound for arbitrary positive edge lengths.
The same bound was stated for the more general buy-at-bulk
problem~\cite{sbi}.
We determine how the worst ratio changes with the number of
endpoints and connected components in the demand graph.
In general graphs both tours and fixed routes incur a superlogarithmic
loss. The lower bounds hold also on finite Euclidean examples and
match the power of the logarithm in our geometric upper bounds up to
iterated logarithms.

\section{Comparison with previous bounds}\label{sec:comparison}
The tables compare the best choice of a \emph{single} order or path
system against its worst query. Write $L=\log n$ and $\ell=\log\log n$
for sufficiently large $n$. An entry gives the function inside the
indicated asymptotic bound. Each lower bound is witnessed by some
instance of the class. Each linked entry points to its proof.

\begin{table}[htbp]
\centering\small
\caption{Closed universal tours. The first row concerns infinite-dimensional
real Hilbert space. The first two rows use query size. The remaining
rows use the size of the finite space. The last two columns include
unchanged upper bounds where indicated.}\label{tab:tours}
\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.24}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lllll@{}}
\toprule
 &\multicolumn{2}{c}{Earlier bounds}&\multicolumn{2}{c}{Bounds with this work}\\
\cmidrule(lr){2-3}\cmidrule(l){4-5}
Setting & Lower $\Omega$ & Upper $O$ & Lower $\Omega$ & Upper $O$\\
\midrule
Hilbert space, $k$ points & $k$ \cite{EM} & $k$ &\multicolumn{2}{c}{exactly \hyperref[thm:Hilbert]{$\lfloor k/2\rfloor$}}\\
Unit square, $k$ points & $\sqrt{\log k/\log\log k}$ \cite{Kra} & $\log k$ \cite{PB} &
 \hyperref[cor:unit]{$(\log k)^{0.51}$} & $\log k$ \cite{PB}\\
\midrule
Square grid & $(L/\ell)^{1/6}$ \cite{HKL} & $L/\ell$ \cite{CS} & \hyperref[grid:main]{$L^{0.51}$} & \hyperref[rotate:main]{$L^{2/3}$}\\
Planar graph & $(L/\ell)^{1/6}$ \cite{HKL} & $L$ \cite{BLT14,Filtser} & \hyperref[grid:main]{$L^{0.51}$} & \hyperref[planar:main]{$L/\ell$}\\
General graph & $L$ \cite{GKSS,BCK} & $L^2$ \cite{ghr} & \hyperref[m03-thm:main]{$L^{3/2}/\ell^2$} & $L^2$ \cite{ghr}\\
Finite Hilbert & $L/\ell$ \cite{EM} & $L^2$ \cite{ghr} & \hyperref[m03-thm:main]{$L^{3/2}/\ell^2$} & \hyperref[m04-thm:both]{$L^{3/2}$}\\
\bottomrule
\end{tabular*}
\end{table}

\noindent
The earlier lower bound in the last row uses the sphere lemma of~\cite{EM} and a net size
calculation given below. Expander lower bounds need not transfer to
Hilbert space. For planar graphs we use the grid for the lower bound.
The general graph upper bounds in both tables remain unchanged.

\clearpage
\begin{table}[htbp]
\centering\small
\caption{Fixed paths with union cost. Entries omit $\Omega$ for
lower bounds and $O$ for upper bounds. The dash indicates that we
found no comparable earlier grid lower bound for submatchings.
The planar upper bound was stated in~\cite{sbi}.
Section~\ref{sec:planarforest} proves it for the union cost without
a restriction on the spread. The dagger denotes the elementary reduction in
Proposition~\ref{prop:leaves}.}\label{tab:paths}
\setlength{\tabcolsep}{2pt}\renewcommand{\arraystretch}{1.22}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lllll@{}}
\toprule
Graph or metric & Demands & Earlier lower & Lower here & Upper\\
\midrule
Unit grid & One root & $L/\ell$ \cite{AA93,JLNRS05} & \hyperref[th:single]{$L$} & \hyperref[th:forest]{$L$} \cite{sbi}\\
Unit grid & Submatchings & --- & \hyperref[th:forest]{$L$} & \hyperref[th:forest]{$L$} \cite{sbi}\\
Weighted planar & Unrestricted & $L$ \cite{IW91} & \hyperref[th:forest]{$L$} & \hyperref[th:forest]{$L$} \cite{sbi}\\
Weighted planar & Perfect matchings & $L^\dagger$ \cite{IW91} & \hyperref[th:weighted]{$L$} & \hyperref[th:forest]{$L$} \cite{sbi}\\
General graph & Rooted or general & $L$ \cite{BCK} & \hyperref[m02-thm:main]{$L^{3/2}/\ell^{9/2}$} & $L^2$ \cite{ghr}\\
Weighted graph & Perfect matchings & $L^\dagger$ \cite{BCK} & \hyperref[prop:leaves]{$(L^{3/2}/\ell^{9/2})^\dagger$} & $L^2$ \cite{ghr}\\
Finite Hilbert & Rooted or general & $L/\ell$ \cite{AA93} & \hyperref[cor:rooted-hilbert]{$L^{3/2}/\ell^{9/2}$} & \hyperref[m04-thm:both]{$L^{3/2}$}\\
\bottomrule
\end{tabular*}
\end{table}

\hd{How the number of requests affects the planar bounds}
For a demand set $D$ on a vertex set $V$, the demand graph is $(V,D)$.
Let $k$ count the distinct endpoints and $b$ the connected components
of this graph, including isolated vertices. The weighted planar ratio is
$\Theta(\log(2+\min\{k,b\}))$. On a unit grid, fixing only $k$
gives $\Theta(\log(2+\min\{k,n/k\}))$. Thus a perfect matching on
a unit grid has constant ratio, even though submatchings of one
matching can force logarithmic loss. Theorems~\ref{th:weighted}
and~\ref{th:gridforest} also give sharp bounds for a prescribed number
of pairs. Theorem~\ref{th:menu} shows that allowing a choice among
$\lfloor\exp(n^\delta)\rfloor$ entire tables after the query still
leaves logarithmic loss for every fixed $0<\delta<1/2$.

\hd{Other geometric upper bounds}
For $n$ points in $\R^q$ in the maximum norm we obtain
$O(\sqrt q\log n)$ for both problems. This gives the same
three-halves power when $q=O(\log n)$. The constructions for finite
Hilbert and maximum-norm metrics are randomized and run in expected
polynomial time with the rational inputs specified in
Section~\ref{sec:geo}. Their accepted output satisfies a simultaneous
guarantee. The grid and planar upper bounds are deterministic and
polynomial time. The grid lower bound includes a polynomial-time
procedure to find a violating query given an order.

\subsection{Space-filling curves, grids and the plane}
Platzman and Bartholdi~\cite{PB} obtained a single order of the square
with approximation ratio $O(\log k)$, using the Sierpi\'nski curve.
Bertsimas and Grigni~\cite{BG} gave a matching worst case for that
heuristic. This left a question about the best order, with two
formulations. In one, a single order of the square must serve
every query of at most $k$ points. In the other, the algorithm sees
the finite mesh and can change its order with the mesh. A lower bound
in the first formulation need not be realized on a grid of size
polynomial in $k$.

Hajiaghayi, Kleinberg and Leighton~\cite[Corollary~2.1 and Theorem~3.1]{HKL}
proved the first unbounded lower bound against arbitrary grid orders,
of order $(\log n/\log\log n)^{1/6}$, and a randomized $O(\log^2 n)$
upper bound on planar graph metrics. The lower bound tests an order for
large alternating jumps or reversals along nearly straight lines.
Christodoulou and Sgouritsa~\cite{CS} gave an $O(\log n/\log\log n)$
order on a finite grid, refuting the proposed logarithmic lower
bound for the mesh formulation. The side length in those statements
can be replaced by the total vertex count inside the logarithms,
since $\log(m^2)=2\log m$ for side $m$.

Eades and Mestre~\cite{Eades} proved a logarithmic lower bound for
hierarchical universal solutions on the plane. Kravaris~\cite[Theorem~1.2
and Section~1.2]{Kra} obtained $\Omega(\sqrt{\log k/\log\log k})$
for arbitrary orders of the square and explicitly distinguished
the finite-grid question. Our proof gives the grid size directly.
Restricting one order of the square to a mesh of at most $k$ points
and padding the resulting query proves the $0.51$ exponent for
exactly $k$ points as well (Corollary~\ref{cor:unit}).
The logarithmic conjecture for a single order of the square,
in the formulation of~\cite[Conjecture~1.1]{Kra}, remains open.

The two-thirds upper bound uses the necessary half of the analyst's
traveling salesman theorem of Jones~\cite{Jones}, in the form
recorded by Schul~\cite{Schul}. That theorem controls the sum of
squared deviations from lines for a given rectifiable curve. It does
not specify an ordering in advance. We use it on an optimum path
\emph{after} ordering all the sites by integer projections. The
choice of projection directions does not use the query.

\subsection{Which Hilbert-space question has a linear answer?}
The order ratio of Erschler and Mitrofanov~\cite{EM} is defined using
paths, with the parameter counting one fewer than the maximum
number of points. Their Lemma~6.1 shows that every order of a fine
net of a sphere admits a long sequence alternating between small
neighborhoods of two antipodes. In particular their lemma already yields
linear loss in infinite-dimensional Hilbert space. Their Corollary~6.6
gives another route through large cubes. Theorem~\ref{thm:Hilbert}
makes the cyclic consequence exact, including the odd case, and
gives a direct proof with a finite witness bound. The sphere lemma also implies the
finite lower bound recorded in the comparison table. Take a net at
resolution $1/(10k)$ on the sphere in $\R^{k-1}$. The alternating
sequence has $k$ sites and costs $\Omega(k)$, whereas grouping its
two clusters costs $O(1)$. A maximal separated set has at most
$(1+20k)^{k-1}$ sites by the volume argument of
Theorem~\ref{thm:Hilbert}. Take $k$ a sufficiently small constant
times $\log n/\log\log n$, rounded down, and add sites up to size $n$.
Every order restricts to the net. Mitrofanov~\cite{Mit} studies a
related qualitative characterization using the covering dimension of
compact spaces.

The linear statement concerns unbounded dimension. The Hilbert
space-filling curve is a particular way to order a planar region
and poses a different question. For doubling spaces,
Erschler and Mitrofanov~\cite{EM} prove a dichotomy for the path
ratio of a given order. Either the ratio grows at most logarithmically
in the query size or its supremum is maximal at every size. Some
spaces admit much better orders. For example, their Theorem~B
in~\cite{EMH} gives a bounded ratio on a fixed bounded-degree
hyperbolic graph, with a constant depending on the graph.

For the finite Hilbert row of Table~\ref{tab:tours}, $n$
counts all available points. A universal logarithmic bound for fixed
doubling dimension~\cite{JLNRS05} can have constants depending on
dimension. The bound in Section~\ref{sec:geo} is uniform over dimension,
including dimensions that grow with $n$.

\subsection{Planar and general graph metrics}
Jia, Lin, Noubir, Rajaraman and Sundaram~\cite{JLNRS05} introduced
a sparse partition approach to universal problems. For universal
TSP their general bound was $O(\log^4 n/\log\log n)$. Gupta,
Hajiaghayi and R\"acke~\cite[Theorem~4.2]{ghr} reduced this to
$O(\log^2 n)$. A sparse partition separates the points into classes
of bounded diameter with few classes meeting each sufficiently small
ball. The planar sparse covers of Busch, LaFortune and
Tirthapura~\cite{BLT14} suffice for logarithmic loss. More generally,
the decompositions of Klein, Plotkin and Rao~\cite{KPR} and
Fakcharoenphol and Talwar~\cite{FT} yield sparse covers for
excluded-minor graphs. Filtser~\cite[Theorem~3 and Corollary~4]{Filtser}
makes this implication explicit and obtains logarithmic loss for any
fixed excluded minor. See also~\cite{FC} for improved dependence on
the excluded minor. Our construction uses the planar rotation of a tree
to order the children of a class. This extra ordering step permits
a larger ratio of successive scales. The argument does not give
the same saving on every excluded-minor family.

Gorodezky, Kleinberg, Shmoys and Spencer~\cite{GKSS} and Bhalgat,
Chakrabarty and Khanna~\cite{BCK} established logarithmic lower bounds
for universal TSP on general metrics. Their expander arguments also
give linear dependence on query size in the relevant range.
Section~\ref{sec:generalT} improves the logarithmic lower bound for
a single output with the stronger dependence on ambient size shown
in Table~\ref{tab:tours}. It does so already in Euclidean space.
The loss from translating dimension to the number of sites accounts
for part of the denominator. A separate loss comes from analyzing
labels at several depths of an arbitrary order.
Section~4 of~\cite{HKL} raised the possibility of $\Theta(\log n)$
loss on general metrics. Theorem~\ref{m03-thm:main} rules this out for
a single order. The separate expander conjecture in~\cite{HKL}
concerned a logarithmic lower bound.

\subsection{Network design and the order of quantifiers}

\hd{The a priori TSP}
Schalekamp and Shmoys~\cite{SS08} give a universally optimal
cyclic order in a tree metric. A depth-first order crosses each
edge of the minimal subtree of a query twice, which is necessary for
any closed walk. Combining this fact with the random tree embedding
of Fakcharoenphol, Rao and Talwar~\cite{FRT04} gives expected
$O(\log n)$ loss for a fixed query. In fact, the expected tree
length of a fixed optimum tour bounds the expected cost of the
sampled order in the original metric. In the a priori problem a
distribution on queries is given, and one minimizes the expected
length of the restricted tour. Under independent activations,
Blauth, Neuwohner, Puhlmann and Vygen~\cite{BNPV} give constant
approximations to the best such expected length. These benchmarks
allow a particular query to have high loss.

\hd{One path for every pair}
Gupta, Hajiaghayi, and R\"acke~\cite[Theorems 1.1 and 2.1]{ghr}
obtain a simultaneous $O(\log^2 n)$ guarantee for integral routing
with a common monotone subadditive load function and sum objective.
Taking $f(t)=\min\{1,t\}$ charges an edge exactly once when the integer
load $t$ is positive. The benchmark is exactly Steiner forest, since
one may route each pair inside any feasible forest and remove cycles
from any feasible path union. Even if the benchmark permits splitting,
remove flow cycles and sample one path per unit request from its
flow decomposition. The probability of using an edge is at most one
and at most its total flow. The expected union cost is therefore at
most the fractional cost for this $f$.
With doubling constant $\lambda$,
Theorem~4.1 of~\cite{ghr} improves the bound to
$\lambda^{O(1)}\log n$, which already covers the square grid.
For arbitrary planar graphs Srinivasagopalan, Busch, and
Iyengar~\cite[Theorem~2]{sbi} state an $O(\log n)$ bound
for oblivious buy-at-bulk. Filtser~\cite[Corollary~5]{FC}
states a bound of $O(r^6\log n)$ for graphs
excluding $K_r$ as a minor. Both constructions are also oblivious
to the common concave cost function. In the single-sink problem of
Goel and Post~\cite{GP12}, the demands are known when the tree is
chosen and the guarantee is simultaneous over cost functions.
The recent nonuniform buy-at-bulk result of Gholami and
Hajiaghayi~\cite{GH26} gives an $O(\log h)$ approximation for
$h$ supplied requests. Its simultaneous bounds concern total buying
cost and the length of each of those $h$ paths. Here the demands
themselves are unknown. Our planar upper bound
specializes to the union cost and refines the dependence on the
number of endpoints and the components of the demand graph.

\hd{A single spanning tree}
Jia et al.~\cite{JLNRS05} construct universal Steiner trees in
the metric closure using sparse partitions. The planar sparse covers
of Busch, LaFortune, and Tirthapura~\cite{BLT14} give $O(\log n)$
in this model. The weak covers of Filtser~\cite[full version,
Theorem 3 and Corollary 4]{Filtser} give the same order for
every fixed excluded minor. Expanding a metric tree yields fixed
paths in the graph, which may separate after meeting. Requiring
one spanning tree of the input graph imposes a further constraint.
Busch et al.~\cite{BDRRS12} obtain polylogarithmic stretch under
this constraint for graphs excluding a fixed minor. Busch et
al.~\cite{BCFHHR23} obtain $O(\log^7 n)$ for general graphs and
$O(\log n)$ for bounded doubling dimension, including square grids.
Section~7 of~\cite{BCFHHR23} asks to narrow the gap with the
$\Omega(\log n)$ lower bound, pointing out the $O(\log^2 n)$
upper bound even in the metric closure.
Corollary~\ref{cor:suffix} raises the lower bound for one tree
in both models to $\Omega((\log n/\log\log n)^{3/2})$.
The extra strength over Table~\ref{tab:paths} comes from counting
how many different continuations are possible on the same edge.

\hd{What the grid lower bound adds}
For a prescribed root, a fixed system of paths to the root gives
an online Steiner tree algorithm. When a terminal arrives, add the
edges of its path that are absent from the current network. Thus the logarithmic lower bound of Imase and
Waxman~\cite{IW91} already applies on planar diamond graphs
(see also~\cite{AEFT12}). For the Euclidean plane, Alon and
Azar~\cite[Theorem 1.1]{AA93} proved an online lower bound
$\Omega(\log n/\log\log n)$ using points of a square grid.
Jia et al.~\cite[Section 5.2]{JLNRS05} applied this reduction to
universal Steiner trees. Counting all grid vertices instead of the
side length changes the logarithms by constant factors. To see the
comparison for paths, suppose we have a system for each possible
root. Use the first arrival as root and draw the purchased grid
edges in the plane. Conversely, doubling a Euclidean comparison
tree, shortcutting to its terminals and joining consecutive terminals
by grid paths costs at most $2\sqrt{2}$ times the tree length.
This gives a lower bound for the worst choice of root.
Theorem~\ref{th:single} applies to every fixed root. Our
$\Omega(\log n)$ bound holds on the unit square grid itself, for
arbitrary rooted paths and also for submatchings of one fixed
matching. The proof uses the commitment to paths and does not
extend to adaptive online routing.

\hd{Randomization and simultaneous guarantees}
Bhalgat, Chakrabarty, and Khanna~\cite[Theorem 1]{BCK} proved
an $\Omega(\log n)$ lower bound even for a distribution on collections
of paths to a root. Their hard query has $\Theta(\log n)$ terminals
and can be fixed before sampling. This is tight in expectation for a
fixed query by probabilistic tree embeddings~\cite{FRT04,BCK}.
The spanning-tree embedding result of Hajiaghayi~\cite{Haj26} also
gives this expected guarantee using trees of original edges.
Indeed, for a fixed optimal forest, the union of the tree paths
replacing its edges contains the tree path for each demand. Summing
the expected lengths of the replacement paths proves the bound.
Our superlogarithmic lower bounds for general metrics concern the
maximum over queries for a realized solution. The bad query in these
bounds may depend on that solution. The planar fixed-route lower bounds also hold
for a fixed query in expectation.

For a finite instance, let $R(A,S)$ denote the ratio of an output $A$
on a query $S$ with positive optimum. For any distribution $\mathcal P$
on outputs we have
\[
   \max_S \E_{A\sim\mathcal P}R(A,S)
        \ \le\ \E_{A\sim\mathcal P}\max_S R(A,S).
\]
Indeed every individual ratio is pointwise bounded by the maximum.
The general lower bounds here apply to the right side for every
distribution, including point masses. This is the distinction made
in Section~1.1.1 of~\cite{ghr}. For the sum objective, the question
in Section~5 of~\cite{ghr} concerns the gap from logarithmic to
squared logarithmic loss. Theorem~\ref{m02-thm:main} rules out
the logarithmic end even with the single predetermined cost
function $\min\{1,t\}$. A logarithmic upper bound on
the left side does not contradict them. For fixed paths on grids,
Section~\ref{sec:menu} goes further by allowing a whole table to be
selected from a list after the query. It does not allow selecting
a different table for each pair.

\section{Our Approach and Techniques}\label{sec:techniques}
The upper bounds compare the cost of the prescribed solution with
the length of a walk through the requested vertices. For the lower
bounds we ask which restrictions on the order or the paths follow
from an approximation guarantee for every such walk.

\subsection{Counting crossings in a grid order}
Consider four points in increasing order of rank. Suppose the first
pair and the last pair both straddle the same vertical strip. The path
induced by the order on any query containing the four points must
cross the strip at least twice, once in each of the two disjoint rank intervals. The
difficulty is that witnesses at different scales may count the same
edge of the restricted order.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\fill[sea!9] (2.3,0) rectangle (2.93,2.07);
\draw[sea,densely dashed] (2.3,0)--(2.3,2.07) (2.93,0)--(2.93,2.07);
\draw[ink!55] (0,0) rectangle (5.23,2.07);
\draw[thin,ink!70,dashed] (.27,.56)--(4.96,1.5);
\foreach \x/\y/\a in {.55/.62/1,1.34/.77/3,3.81/1.27/2,4.56/1.42/4}{
 \fill[ink] (\x,\y) circle (2pt);
 \node[above=2pt] at (\x,\y) {$\a$};}
\draw[warm,thick,-{Stealth}] (.55,.54) .. controls (1.55,-.12) and (3.1,.4)..(3.81,1.18);
\draw[warm,thick,-{Stealth}] (1.34,.86) .. controls (2.05,1.77) and (3.04,1.94)..(4.56,1.5);
\node[below] at (2.615,-.07) {Two disjoint rank intervals};
\begin{scope}[shift={(6.35,0)}]
\draw[ink!35] (0,0) rectangle (5.23,2.07);
\draw[sea!35] (2.62,0)--(2.62,2.07);
\draw[ink!50,densely dashed] (0,.21)--(5.23,1.86) (0,1.86)--(5.23,.21);
\draw[very thick,sea] (0,.21)--(2.62,1.035)--(5.23,.21);
\draw[very thick,warm] (0,1.86)--(2.62,1.035)--(5.23,1.86);
\foreach \x/\y in {0/.21,0/1.86,2.62/1.035,5.23/.21,5.23/1.86}{\fill[ink] (\x,\y) circle (2pt);}
\node[below] at (2.615,-.07) {Exchanging two tails};
\end{scope}
\end{tikzpicture}
\caption{Left, the numbers are ranks in the prescribed order. Both
rank intervals $[1,2]$ and $[3,4]$ force a crossing of the shaded strip.
Right, two lines of opposite comparison signs exchange their tails.
Following the two new paths forces reversals near their common point.}
\label{fig:signs}
\end{figure}

\hd{Bounding the multiplicity of a crossing}
Normalize ranks to $[0,1)$. In each typical square of side $r$ we select
representatives of small subsquares. Their ranks must be separated
by at least $r^2$ divided by a polynomial in the number of scales,
and must lie in a common interval of controlled length. At a fixed
vertical cut, associate with each crossing edge the midpoint of its
two endpoint ranks. If $a$ edges cross the cut, the positive
differences between these midpoints lie in only $O(a)$ dyadic
intervals of the form $[2^i,2^{i+1})$. The rank conditions bound
the number of scales that can contribute to any one interval.
Integration over the position of the cut bounds the total width
of the certified strips in terms of the ordered path length.

To find the representatives we measure how much the rank distribution
changes on passing from a square to one of its cells. Conditional
entropy bounds the average change. A total variation estimate would
lose a square root. We need only the mass of bins whose conditional
probability decreases by half. Relative entropy controls that mass
linearly. Two different rank precisions then let us use larger
discounts on typical lines and smaller discounts on perturbed ones.

\hd{Optimizing over paths}
A path receives a discount when it visits representatives certifying a
reversal. Suppose all query ratios are small. The preceding count
forces the total discount on each horizontally nondecreasing
polygonal path to be at most a small fraction
of its length. To derive a contradiction, take the infimum of the
discounted cost as a function of the two endpoint heights in a strip.
Exchanging the tails of crossing paths gives an approximate Monge
inequality. On a lattice of heights we take a convex combination
with a strictly convex quadratic cost in the relevant range. Bilinear
interpolation then gives a Monge function. Its negative mixed derivative
is a positive measure on pairs of endpoint heights.
The cost of consecutive strips is their min-plus product, obtained
by minimizing the sum over the intermediate heights. We reduce the
individual costs while preserving this product. For the reduced costs,
coupling opposite quantiles at intermediate heights gives a measure
on minimizing paths. Almost every pair of paths exchanges vertical
order at most once.

\hd{Keeping the same perturbation across scales}
At a typical center, two sets of slopes of opposite comparison signs
in a short interval force endpoint mass to concentrate near the line
of middle slope. The costs used to test
straight lines differ from the costs generating the measure on paths.
To transfer a concentration between them we partition the endpoint
plane into long thin rectangles. Many tested centers can use the
same rectangle. The second inequality in \eqref{T2-eq:tile} lets us
charge the error against \emph{all} the mass in that rectangle.
Using just the guaranteed mass for one center would lose a factor
in the final exponent.

Group the paths according to their starting heights. Within a
group we use the cumulative mass below a given height as a coordinate.
The single crossing property controls the change of this coordinate
along a line of interest. We introduce a small signed speed in this
coordinate and reflect at the ends of the allowed interval. Uniform
rank is preserved, so charges from different levels can be added.
For each test we round the label density in the tested square down
to a dyadic threshold $\theta$. The speed bound and the allowed
perturbation are both proportional to $\theta$. We sample one
threshold for the entire block and count only tests with that
threshold. For each label, we stop subdivision at the first squares
where its density reaches $\theta$. These squares have disjoint
interiors for that label. Summing their areas times $\theta$ over
all labels of a fixed width costs at most the area of one period.
We resolve overlaps in rank by giving priority to the larger squares.
This preserves a single distribution of paths across the tested levels.
Section~\ref{sec:gridpowers} compares the total discount with the cost
of the perturbation.

\subsection{Why the two upper bounds use different orders}
On the grid, sort by two integer projections at each scale. Their
directions are close, and they rotate slowly as the scale decreases.
Inside a long thin strip the earlier cuts are nearly parallel or
cross the strip transversely. In the first case the arithmetic
of the projections limits the number of intersections. In the
second case a larger square records the cost of the earlier cut.
For a query of optimum length $W$ we fit lines to its path.
Where projection on the fitted line is reliable, displacements
telescope. Jones's bound controls the sum of the squared errors. The remaining
cost comes from portions of the path whose directions follow the
moving perpendicular. Bounding changes in their average velocities
leaves a factor of order
$p^2+T/p+\sqrt{pT}$, where $T$ is the last level starting from zero and
$p$ sets the rotation period. Taking $p$ of order $T^{1/3}$ balances
all three terms.

In a planar graph, the ambient drawing says little about distances
along the edges. Instead we fix one shortest-path tree and use
distance from its root as a coordinate. Inside a distance band, the
tree provides a cyclic order of the places where branches enter
the band. Uncrossing shows that a short walk among branches can be
changed into one respecting this order. Where distance from the root
is nearly affine along an optimum walk, consecutive bands therefore
have small total cost. At exceptional locations the cost is bounded
by an increase in the sum of chord lengths or a change in the cost
of covering the walk by sets of bounded diameter. Each quantity telescopes as the scale changes.
This gives the saving of $\log\log n$ without a bound on degree,
doubling dimension or spread.

\subsection{A lower bound for subsets of a fixed matching}
For each origin in a square of side $m$, fix its partner in a
translated copy of the square. A line in the first square gives
$m$ demands with an optimum of cost at most $3m$. If $a_e$ prescribed
paths use an edge $e$, then the origins of those paths occupy
at least $2\sqrt{a_e}$ rows and columns in total. The edge therefore belongs to the union for a uniformly chosen
row or column with probability at least
$\sqrt{a_e}/m$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=.85,font=\small]
\foreach \s in {0,3.6}{
 \draw[step=.6,ink!22,thin] (\s,0) grid +(3.01,3.01);
 \draw[ink!55] (\s,0) rectangle +(3,3);
 \draw[line width=2pt,sea] (\s,1.2)--+ (3,0);
 \foreach \i in {0,...,5}{\fill[sea] (\s+.6*\i,1.2) circle (2.5pt);}
}
\draw[sea,very thick] (3,1.2)--(3.6,1.2);
\draw[warm,very thick,-{Stealth}] (.6,1.26) ..controls (1.35,3.27) and (3.85,3.27)..(4.2,1.27);
\draw[warm,very thick,-{Stealth}] (1.8,1.14)..controls (2.4,-.18) and (4.5,-.18)..(5.4,1.14);
\node at (1.5,3.39) {Origins};
\node at (5.1,3.39) {Partners};
\node[ink,align=left,anchor=west,text width=5.9cm] at (7.2,1.6) {A tree of length $O(m)$ connects the highlighted row and its translate. The arcs indicate two of the demand pairs. The prescribed paths may be arbitrary.};
\end{tikzpicture}
\caption{A row query from a single matching. A column query uses two
parallel columns and one horizontal connection. The query family is
fixed before any paths are selected.}\label{fig:matching}
\end{figure}

An origin sends charge at rate $1/(1+t)$ after traveling distance
$t$ along its prescribed path. Each path must travel at least $m$,
so the charge from all origins is at least $m^2\log(1+m)$.
At an interior point on $e$ at most $(2t+1)^2$ origins can have
reached it within distance $t$. Sorting the arrival distances bounds
the combined rate by $4\sqrt{a_e}$. This is exactly the dependence
on multiplicity needed by the line experiment. In particular the
cost of each edge is counted only once per query. Repeating the
experiment while excluding edges already selected gives the lower
bound against a list of complete tables in Theorem~\ref{th:menu}.

For the upper bound consider an optimal forest of weight $W$.
At scale $s$ use a sparse cover, choosing a set containing the
entire radius-$s$ ball of each vertex. All route segments originating
in a ball of radius $s/2$ use a constant number of fixed paths,
because the sets at both ends of a segment contain the center of
that ball. A traversal of each doubled component of the optimum
bounds the cost per scale by $O(W)$. To see the dependence on the number $b$ of components
of the demand graph, including isolates, route in a light spanner.
Capping edge lengths at $W/b$ bounds the total weight of its short
edges by $O(W)$. Only $O(\log(2+b))$ larger scales can contribute.

\subsection{From a short walk to a map of a high-dimensional cube}
The general lower bounds have a common geometric test. Start with
a fine grid in a cube of dimension $d$. We cap distances at one
for tours. For fixed paths we add unit spokes to a common root.
A low-ratio solution would yield a map close to the identity on the
cube. Its image must contain an inner cube by Brouwer's fixed-point theorem.
We show that if the ratio were too small, the integral of the absolute
Jacobian determinant would be smaller than the volume of that cube.
The two problems require different ways to construct the map.

For a tour, subdivide the order recursively. Each point stops at
a depth and receives a label. We color the label by its depth.
A fixed-point argument makes every short walk encounter few labels
\emph{of each color}. Combining colors immediately would weaken the
result. Instead we assign independent bounded random perturbations
to the labels and maximize a perturbed objective. At each family size we bound the rank of
the corresponding derivative term. Its nuclear norm, the sum of its
singular values, has an upper bound that decreases with family size.
Splitting at the scale where the available rank is comparable to
$d$ gives the bound
$\Omega(d^{3/2}/\sqrt{\log d})$.

For paths to a root, labels cannot simply count individual edges.
An edge may be arbitrarily short. We organize path prefixes by
their union weight, assign a distribution to families of prefixes
and penalize overlap through the squared norm of the mean incidence
vector. The convex minimization bounds the Gram matrix of the
derivative of that vector by a positive semidefinite matrix.
The other side of
the determinant expansion comes from the fact that frequently used
edges have positions that can be visited by a short tour. Integrating
over the cube gives $\Omega(d^{3/2}/(\log d)^3)$. In both constructions
the logarithm of the number of sites is of order $d\log d$.
This conversion gives the precise denominators in the two tables.

\subsection{Simultaneous control of the geometric constructions}
Each label at scale $s$ has a representative point and a
function with values in $[0,1]$. High values allow a
point to use that label. A random collection of labels covers each
point with high constant probability, and squared differences for a
pair at distance $\Delta$ have exponential tails at scale
$(\log n)\Delta^2/s^2$ in Hilbert space. A separate union bound at
every point and every scale would be too expensive.

We sample groups of geometrically increasing sizes. The sizes counted
at a point depend on failures there and at nearby scales. We test
the total dyadic weight of failures and the total squared
variation over intervals of consecutive scales. A violation can be
detected by a separate maximization at each scale, so the tests
remain polynomial despite the number of possible choices. The
forest uses bounded-degree graphs on the indices of label families to specify which
pairs of labels can be joined. The tour
requires a single parent per label and uses a depth-first traversal.
Repeated parent use is controlled before converting squared changes
to absolute changes. This is where the square root of the logarithm
enters the per-scale estimate.

\hd{Organization}
Section~\ref{sec:hilbert} proves the exact query-size statement.
Sections~\ref{sec:gridlower}--\ref{sec:planar} analyze grid and planar
orders. Sections~\ref{sec:planarforest} and~\ref{sec:singles} treat
fixed routes in planar graphs. Sections~\ref{sec:generalT}
and~\ref{sec:generalF} give the high-dimensional lower bounds.
Section~\ref{sec:geo} proves the geometric upper bounds. In the planar
proofs $N$ denotes the total vertex count called $n$ in the tables.
Auxiliary symbols are local to the individual proofs.

\section{Exact ratios in Hilbert space}\label{sec:hilbert}
Here we keep the query size fixed and allow the ambient dimension
to grow. For an infinite metric space $X$ and an order $\pi$,
let $\rho_k(X,\pi)$ be the supremum of the closed-tour ratio over
subsets of exactly $k$ points. Write $\rho_k^{\rm path}$ for the
corresponding path ratio in a linear order. We count both legs on
two points. A cyclic order on an infinite set need only specify
consistent cyclic orders on its finite subsets.

\begin{theorem}[Finite witnesses for the extremal ratios]\label{thm:Hilbert}
Let $H$ be an infinite-dimensional real Hilbert space. For each
integer $k\ge2$, every cyclic order $\pi$ of $H$ and every linear
order $\sigma$ of $H$ satisfy
\[
       \rho_k(H,\pi)=\lfloor k/2\rfloor,\qquad
       \rho_k^{\rm path}(H,\sigma)=k-1 .
\]
These are the largest possible ratios in any metric space. In fact
for $0<\varepsilon<1$ there is a single set of at most
$(1+8k/\varepsilon)^k$ points on the unit sphere of $\R^k$
on which every order has a $k$-point witness attaining at least
$1-\varepsilon$ times the corresponding bound.
\end{theorem}

The alternating configurations needed here already follow from
Erschler and Mitrofanov~\cite[Lemma~6.1 and Corollary~6.6]{EM}. Their parameter counts
steps, so $k$ points correspond to $k-1$ steps. We give a direct
argument that keeps track of the finite witness and the parity
of the closed tour.

\begin{proof}
First put the points of a query on a circle in optimum tour order,
at arc spacings equal to the optimum edge lengths. Write $W$ for the
circumference. If the shorter arc between two points has length $a$,
their metric distance is at most $a$ by the triangle inequality.
A uniformly rotated semicircle separates the pair with probability
$2a/W$, since its starting position ranges over two arcs of length
$a$ that give a separation. Every cycle crosses every cut an even
number of times. Its expected crossing count is therefore at most
$2\lfloor k/2\rfloor$. Summing the separation probabilities bounds
its length by $W\lfloor k/2\rfloor$. For paths, each of the $k-1$
steps is at most the length of an optimum path by the triangle
inequality.

For the converse put $\eta=\varepsilon/(4k)$ and take a maximal
$\eta$-separated subset of the unit sphere in $\R^k$. It covers the
sphere by balls of radius $\eta$. Disjoint ambient balls of radius
$\eta/2$ lie inside the ball of radius $1+\eta/2$, so volume comparison
gives the claimed cardinality. Fix any linear order of this set,
writing $p_1,\ldots,p_m$ in that order. For a cyclic order cut at any
one position. For a unit vector $x$ define
\[
 a_i(x)=(2\eta-\|x-p_i\|_2)_+-(2\eta-\|x+p_i\|_2)_+ ,
 \qquad t_+=\max\{t,0\}.
\]
The two summands have disjoint positive supports. At least one
coefficient is nonzero by the covering property. Consider the
continuous odd map on the sphere given by
\[
        x\longmapsto\sum_{i=1}^m a_i(x)(i^j)_{j=0}^{k-2}
                       \in\R^{k-1}.
\]
By the Borsuk--Ulam theorem~\cite{Matousek} it has a zero $x$.
At this zero the nonzero coefficients in order have at least $k-1$
sign changes. Otherwise place one simple root between consecutive
nonzero indices at each change of sign. The product of the resulting
linear factors, with a suitable overall sign, is a polynomial $p$ of
degree at most $k-2$ with $a_i(x)p(i)>0$ whenever $a_i(x)\ne0$.
Its sum against the coefficients would be positive, contradicting
the vanishing of all the displayed moments.

Select one point from each of the first $k$ runs of signs.
They alternate between the balls of radius $2\eta$ about $x$ and
$-x$. Each switch costs at least $2-4\eta$ by the reverse triangle
inequality. The cycle makes at least $2\lfloor k/2\rfloor$ switches
and the path makes $k-1$. An optimum may group the two balls,
paying at most $4+4\eta(k-2)$ for a cycle and $2+4\eta(k-2)$
for a path. Thus for both objectives the fraction of the upper
bound attained is at least
\[
    \frac{1-2\eta}{1+2\eta(k-2)}\ge 1-2\eta(k-1)\ge 1-\varepsilon.
\]
The first inequality follows by multiplying out, and the second
uses the choice of $\eta$. Every such finite set embeds isometrically
in $H$. Sending $\varepsilon$ to zero gives the suprema.
\end{proof}

The finite witness also explains why the two parameters give
different answers. For a fixed relative error, the logarithm of
the size used here is $O(k\log k)$. A dimension-independent
polylogarithmic bound in the number of available vertices can
therefore coexist with a linear loss in the size of a query.

\section{A lower bound for every grid order}\label{sec:gridlower}
\subsection{Statement and outline}
Let $T$ be a positive integer, $m=2^T$ and $N=m^2$. Take the centers of the mesh squares
of side $1/m$ in the unit square. Denote this set by $X$. A linear
order $\prec$ gives a path on every $S\subseteq X$ by visiting
the elements of $S$ in restriction order. Let $P_\prec(S)$ denote
its Euclidean length and $P^*(S)$ the minimum path length.
\begin{theorem}\label{grid:main}
For all sufficiently large $T$, every order has a set of at least
two vertices for which
\[
        P_\prec(S)>T^{0.51}P^*(S).
\]
\end{theorem}
All constants are independent of the order. Closing a path changes
its length by at most a factor of two. Grid distance after scaling
is between Euclidean distance and $\sqrt 2$ times Euclidean distance.
Restricting to a power-of-two subsquare gives the asymptotic lower
bound for every sufficiently large side length. This gives the same
worst-case lower bound for planar graph metrics. One can attach
a path to a corner of a grid to obtain any prescribed vertex count.
The assertion concerns one deterministic order for all queries.
Section~\ref{T2-sec:find} gives a polynomial-time construction of the
set in the theorem.

See Hajiaghayi, Kleinberg and Leighton~\cite{HKL} for the grid
problem, and Kravaris~\cite{Kra} for the distinction between the
size of the underlying grid and the number of points requested
from one order of the plane. We use the idea of testing the
order with lines. To exceed the square root we will need paths
that can bend.

\hd{Outline}
We argue by contradiction. A path can receive a discount in a strip
by exhibiting four vertices that force two crossings of a common
interval. Two types of discount allow different amounts of
separation in the order. We look at optimal costs in strips as
functions of the two endpoint heights. After a small rounding
these are Monge functions. Their negative mixed derivatives assign mass
to endpoint pairs. For a block of many levels the product of
the costs in the finest strips has a measure on minimizing paths
for reduced costs, with uniform vertical marginals and at most
one crossing between two paths.

We need to pass between the costs with all discounts and the
costs in this product. On average, following straight lines
instead of optimizing loses very little per level. An entropy
estimate applied to cost differences shows that these differences
are nearly independent of vertical position at a fixed slope.
We use this to transfer local concentrations of mixed derivative
mass between the two models. The transfer uses a test rectangle
that is short in one coordinate only.

At a typical point, one of two coordinate systems gives a change
of order orientation as we vary the slope. Splicing straight paths
at this point proves a local concentration of mass. The transfer
gives many paths from the block construction near this change
of orientation. A group defined by a range of starting heights
has small net flow across such a line. We can therefore produce a
reversal by adding a small drift to the vertical ranks within the
group. The drift is maintained across many levels. Its cost
will be much less than the sum of the discounts it receives.

\hd{Parameters}
All comparisons below concern $T\to\infty$. Put
\[
 Q=T^{1/100},\qquad Z=Q^{0.0005},\qquad
 h=Q^{-51.001},\qquad D=\lfloor Q^{48.95}\rfloor .
\]
Assume that every ratio is at most $R=Q^{51}=T^{0.51}$.
The two rank resolutions below let us bound the number of crossings
separately for two kinds of tests. We check all powers together in
Section~\ref{sec:gridpowers}. Choose
$q=\lceil 1000\log_2 T\rceil$, $M=2^q$. Use depths $t$ in one
residue class modulo $q$ in $[T/4,T/2]$ and lengths $r=2^{-t}$.
We choose the residue class below. Divide consecutive levels into
blocks of $D$ transitions, discarding an incomplete last block.
Adjacent blocks share one boundary level. The top width of a
block is $L$. The lower estimate for discounts uses
only interior levels. It omits $o(D)$ levels per block as specified
in Section~\ref{T2-sec:groups}. Strips always have dyadic horizontal
intervals. We work also with the two
coordinates interchanged.

Typical means outside a set of probability $o(1)$. A random level
is uniform among retained levels. A random point is uniform in
area on the unit square. Its strip and square at the chosen level
are understood. Absolute constants and fixed powers of $\log T$
are smaller than any fixed positive power of $Z$ for large $T$.

\subsection{Two precisions for the rank}
Let $\tau(v)$ be the rank starting at zero, divided by $m^2$.
An order interval of resolution $j$ groups ranks in the same
half-open interval of length $4^{-j}$. At a level $t$ subdivide
each spatial square $B$ of side $r$ into squares of side
$r2^{-g}$, $g=\lceil30\log_2 T\rceil$. We call these subsquares cells.
The following selection is made once, in the original coordinates.
\begin{lemma}\label{T2-lem:rank}
We can choose the residue class and, for typical level and square,
two nested order intervals $I_1\subseteq I_2$ of lengths at most
$r^2 4^{2 Z}$ and $r^2 4^{2 Q^{5.14}}$, respectively, with the
following property. We place at most one representative vertex in
each cell of $B$. All representatives have ranks in $I_2$. The
fraction of all cells with no representative is at most $Q^{-5.13}$,
and the fraction without a representative in $I_1$ is at most
$Z^{-1/4}$. Distinct representatives have ranks separated by at
least $r^2 T^{-400}$.
\end{lemma}
\begin{proof}
For a uniform vertex let $X_j$ be its spatial square at depth $j$,
and $Y_j$ its order interval at resolution $j$. Then
$\Ent(Y_j\mid X_j)=O(\log T)$ uniformly for $0\le j\le T$. Break the order into
consecutive pieces, starting a new one when the next vertex is
at distance at least $2^{-j}$ from the first vertex of the current
piece. If there are $k$ pieces, the path visiting the initial
vertex of each piece in order has length at least
$(k-1)2^{-j}$. Their optimum is $O(\sqrt k)$ by sorting by height
in each of $\lceil\sqrt k\rceil$ vertical strips and joining the
strips. Thus $k=O(R^2 4^j)$. Each piece meets only a constant
number of spatial squares. Refining also at the $4^j$ order
boundaries shows that the support of $(X_j,Y_j)$ has size
$O(R^2 4^j)$. Subtract $\Ent(X_j)=j\log4$.

For $K=Z$ or $Q^{5.14}$ average over integers $b\in[K,2K]$
and depths $t\in[T/4,T/2]$. The average of
\[
 \Ent(Y_{t-b}\mid X_t)-\Ent(Y_{t-b}\mid X_{t+g})
\]
is $O(g\log T/K)$. Indeed for each fixed $j=t-b$ the sum over
the allowed $t$ telescopes with multiplicity at most $g$.
Choose one offset for each $K$ and a common residue class for $t$
so that both averages are bounded by a constant times their
respective bounds, by averaging their normalized sum. The
discarded levels have vanishing relative size. Use the two
resolutions $t-b$ for $I_1,I_2$.

The entropy difference is the mean relative entropy of the
conditional rank distribution in a cell with respect to its
distribution in its square. We need to bound only the mass of
bins whose conditional probability drops by at least one half.
Write $p_i$ for the cell probabilities and $q_i$ for the square
probabilities, omitting zero $q_i$. With $u_i=p_i/q_i$,
\[
  D_{\rm KL}(p\|q)
   =\sum_i q_i(u_i\log u_i-u_i+1)
   \ge \frac{1-\log 2}{2}\sum_{i:p_i<q_i/2}q_i .
\]
The identity uses equal total probabilities. The inequality follows
because the summand in parentheses is nonnegative and decreasing up to
one. The mean deficient mass is therefore $O((\log T)^2/K)$ by the
entropy estimate. Keeping the first power of $K$ will matter.
In a typical square, for either resolution, the total probability
in bins of conditional probability less than $T^{-10}$ is $o(1)$.
Indeed the mean number of bins meeting a square is $O(R^2)$ by
the support bound at resolution $t$, and coarsening the order
bins can only decrease their number.

Choose the nested bins by sampling one vertex in $B$. For a
random cell the chance that the sampled bin at either specified
resolution has cell mass below half its square mass is at most
the deficient mass just bounded. Average over the vertex and the
cell, and apply Markov's inequality at each resolution. The two
mean errors divided by their respective allowed exceptions tend to zero.
Thus for typical $B$ there is a choice satisfying both fractions with
both square masses at least $T^{-10}$. In each cell use the first
bin if its cell mass is at least $T^{-10}/2$, and otherwise use
the second if possible. There are at most $4T^{60}$ cells. Each
used bin there supplies at least $cT^{-70}r^2m^2$ candidates, so
greedily excluding rank neighborhoods of radius $r^2T^{-400}$
around previous choices suffices. Here $m^2r^2\ge2^T$.
\end{proof}
A cell is \emph{available} if it contains a selected representative.
A representative and its cell are \emph{primary} if the representative
has rank in $I_1$. We put no
representatives in exceptional squares.

\subsection{Discounts along a path}\label{T2-sec:discount}
Work in one of the two coordinate systems. We use paths that
are polygonal and nondecreasing in $x$, allowing vertical
segments. Extend the configuration of representatives vertically
by periods of length $H=4$. A test uses points in just one copy.
Let $I$ be an interval of width $r$ at a chosen level. A certificate
uses four representatives of a single square with horizontal
interval $I$. For a subinterval of $I$ of length $\eta r$,
$\eta=10^{-5}$, the first two in rank order straddle the
subinterval in horizontal projection and so do the last two.
For a primary certificate all four must be primary. For a
general certificate they may be any four selected representatives.

The path must pass within distance $\lambda r$ of each of the
four vertices, where
\[
             \lambda=h Q^{-5.15}.
\]
Partition $I$ into $M$ equal children. Each visit must occur
at an interior child boundary, with four distinct columns for
the four visits. The visits must lie strictly between two further
interior child boundary columns at horizontal separation at least
$.3r$, with endpoint heights on the path differing by at most
twice that separation. If the path has vertical steps on those
columns we allow any choices bracketing the visits. A certificate
gives a discount $hr$ if primary and $hQ^{-5.14}r$ otherwise. Use
at most one, of largest value, per $I$. These are interior
conditions. The discount rule applies at all retained levels,
including block boundaries, except that we need no discount at
the very top. At the finest retained level we still subdivide
geometrically into $M$ children to specify the visit columns.
Below, the tested levels are the smaller collection used to
lower-bound the discounts.

\begin{lemma}\label{T2-lem:budget}
The sum of all discounts on a path is at most one tenth its
length, for $T$ sufficiently large. The same holds for any
subpath, counting only certificates witnessed within it.
\end{lemma}
\begin{proof}
Take the set of witnessing vertices, projected back to $X$. If
$V$ is path length and $U$ the sum of the widths of the certified
intervals, its optimum is at most $V+8\lambda U$. Indeed follow
the path with short detours and project the visited vertices back
to $X$. A step between copies can only shorten.

For either type with order bound $r^2 4^{2K}$, mark the straddled
interval. At a fixed abscissa off the vertex projections, assign
to each step of the ordered query crossing it the midpoint of the
ranks of its two endpoints. A mark covering this abscissa gives
two such times separated by a distance in
$[r^2 T^{-400},r^2 4^{2K}]$, by using the sections between the
first two and last two ranks of the certificate.

For $k$ distinct real numbers, the set of their positive pairwise
distances meets at most $Ck$ dyadic distance bins. Start with all
the numbers. In increasing order of
integers $j$ take a maximal $2^j$-separated subset of the current
set, starting at least ten levels below the smallest gap. Every original number is
within $2^{j+1}$ of a survivor after stage $j$. If a distance is
in $[2^i,2^{i+1})$, its two representatives at stage $i-4$ are
distinct and at distance less than $2^{i+2}$. A deletion therefore
occurs between stages $i-3$ and $i+2$. Each deletion accounts for
at most six bins. The cases of zero or one number require no bins.

A bin accounts for $O(K+\log T)$ levels, with at most one mark
per level at the abscissa. Integration bounds the sum of the
widths of the given type by
$C(K+\log T)R(V+8\lambda U)$, because the integral of the number
of crossings is the horizontal variation of the ordered query.
Use $K=Z$ and $K=Q^{5.14}$ respectively. Multiplying by the
discount rates and adding gives an upper bound
$O(Z^{-1})(V+8\lambda U)$ on the sum of discounts. This absorbs
the last term since that sum is at least $hQ^{-5.14}U$.
\end{proof}

\hd{Signs on sampled paths}
Suppose at least four representatives from one square are encountered from left to
right in the required portion of a path, with successive
abscissas separated by at least $2\eta r$. If there is no
certificate then for each cut leaving at least two points on
each side, the ranks on one side all precede the ranks on the
other side. Otherwise take the minimum and maximum ranks on each side.
The two minima both precede the two maxima, since neither side
lies entirely before the other. These four representatives give
a certificate. These separations must all have the same sign,
since the first and last point determine it. Thus every pair
other than a possible exceptional pair at either end compares
according to this sign. We also use this argument for any chosen
subsequence. In particular a comparison between two interior
representatives determines the sign when there are additional representatives on
both sides. All applications use fixed disjoint ranges of
abscissas with much larger spacing than $2\eta r$.

\subsection{A mixed derivative and a path measure}
In this subsection we give a separate result on functions of two
real variables. The letter $D$ in this subsection alone denotes a
product of kernels. Paths move from left to right through
consecutive vertical strips.
Write $a,b$ for the heights at the two sides of a strip. A kernel
$F(a,b)$ is called admissible here if it is continuous,
$F(a+H,b+H)=F(a,b)$ for a fixed period $H>0$, and for all
sufficiently large $|b-a|$ it equals $P|b-a|+c_F$. We fix $P>0$.
We also require the Monge inequality
\[
 F(a,b)+F(a',b')\le F(a,b')+F(a',b)
                           \qquad(a<a',\ b<b').
\]
Comparison with the two tails shows that $F$ is $P$-Lipschitz
in each variable and $F(a,b)\ge P|b-a|+c_F$.
Let $\ms_F=-\partial_a\partial_b F$ in the distributional sense.
It is the positive measure assigning each rectangle
$[a,a']\times[b,b']$ the right side minus the left side above.
Indeed these rectangle increments are additive and continuous
under shrinking of either side. Both marginals are $2P$ times
Lebesgue measure by sending the two bounds of the other coordinate
to infinity. Its support has bounded $|a-b|$. Define
\[
 \A(F)=\int F\,\dd\ms_F .
\]
Here and below integrals of periodic functions against jointly
periodic measures run over one period of the first coordinate
and all of the other coordinates. One can use any coordinate to
choose the fundamental domain.

\begin{lemma}\label{T2-lem:polar}
For two admissible kernels $F,G$ with the same tail constant,
\[
  \A(F)-\A(G)=\int (F-G)\,\dd(\ms_F+\ms_G).
\]
\end{lemma}
\begin{proof}
The difference vanishes outside a band. The mixed derivative is
self-adjoint by integration by parts on the cylinder. In coordinates
$(a,d=b-a)$ the operator is $\partial_d^2-\partial_a\partial_d$.
For continuous kernels this follows by smoothing and passing to the
limit on compact sets, since all mixed derivative measures are
locally finite with uniformly bounded mass after smoothing.
In particular $\int G\,\dd(\ms_F-\ms_G)=\int(F-G)\,\dd\ms_G$.
Expand the difference of the two integrals defining $\A$.
\end{proof}

For consecutive strips define the min-plus product by
\[
        (F*G)(a,b)=\min_y \{F(a,y)+G(y,b)\}.
\]
The minimum is attained. This product is admissible with tail
constant $c_F+c_G$. To check the Monge inequality, take minimizers
for the two crossed endpoint pairs. Assign their minimum and maximum
to the uncrossed pairs in increasing order. The sum does not increase
by the Monge inequality in each strip. The assertion about tails
follows by interpolating far-separated heights with long increments
of the same sign and using the lower bounds from the tails.

\begin{theorem}\label{T2-th:reduction}
Let $C_1,\ldots,C_k$ be admissible, with product $D$.
There exist admissible $\widehat C_i\le C_i$, with the same
individual tail constants and product $D$, and a jointly periodic
measure $\nu$ on paths $(y_0,\ldots,y_k)$, such that
\begin{enumerate}
\item its marginal on $(y_0,y_k)$ is $\ms_D$ and its marginal on
$(y_{i-1},y_i)$ is $\ms_{\widehat C_i}$ for every $i$,
\item $\sum_i \widehat C_i(y_{i-1},y_i)=D(y_0,y_k)$ almost everywhere.
\end{enumerate}
In particular
\begin{equation}\label{T2-eq:vol}
 \sum_i\A(C_i)-\A(D)=
 \sum_i\int(C_i-\widehat C_i)\,\dd(\ms_{C_i}+\ms_{\widehat C_i})
 \ \ge0.
\end{equation}
\end{theorem}

\begin{proof}
\hd{Reducing the kernels}
Visit the strips in sequence. With $L$ and $U$ the products before
and after the current strip, replace its cost by
\[
       \widehat C_i(y,z)=
           \sup_{a,b}\{D(a,b)-L(a,y)-U(z,b)\}.
\]
When there is no preceding strip impose $a=y$ and omit $L$, and
likewise for the last strip. This decreases the cost weakly and
keeps the product unchanged. The replacement preserves the tails,
as one sees by extending any sufficiently long step by long steps
of the same sign. It is Lipschitz by the formula. It is Monge
because the supremum may be taken first in $a$ and then in $b$.
For example, for $\sup_a[D(a,b)-L(a,y)]$ evaluated at
$y_1<y_2$ and $b_1<b_2$, use near maximizers for $(y_1,b_1)$
and $(y_2,b_2)$. Reassign their smaller value to $(y_1,b_2)$ and
their larger value to $(y_2,b_1)$. Both sums for $D$ and $-L$
can only increase. The second supremum is handled the same way.
The suprema are attained. With $y,z$ fixed, an endpoint beyond
the tail threshold of its adjacent kernel can be brought back
to that threshold without reducing the objective, by the
$P$-Lipschitz bound for $D$.

Consequently every pair of heights in each reduced strip
appears in a minimizing path for some outer endpoints. Later
reductions preserve this property since the product stays fixed.
It is inherited by every consecutive subchain by restriction.
More precisely, for any one strip in the subchain and any
prescribed pair there, restrict a full minimizing path realizing
that pair. The restriction minimizes between its own endpoints,
since an improvement would improve the full path.

\hd{Joining two consecutive strips}
Write $F$ for the first reduced kernel, $G$ for the product of
the remaining reduced kernels. For fixed $a,b$, put
$h(y)=F(a,y)+G(y,b)$. This function is nonincreasing up to its
minimum and nondecreasing afterwards. Indeed, if $u<y<v$, take $b'$
for which $y$ minimizes $F(a,\cdot)+G(\cdot,b')$. Such a $b'$ exists
by the preceding paragraph. For $b'\ge b$ the Monge inequality
implies $h(y)\le h(v)$, and for $b'\le b$ it implies $h(y)\le h(u)$.
Hence $h(y)\le\max\{h(u),h(v)\}$, which suffices.

At each intermediate height $y$ use the conditional measures of
$\ms_F$ on the first coordinate and of $\ms_G$ on the last,
normalized to probability by their common marginal $2P\dd y$.
Couple them in opposite order by using a uniform quantile
$\xi$ for the first and $1-\xi$ for the second. This is a jointly
periodic measure on triples with the correct two adjacent marginals.
We show that its outer marginal is exactly $\ms_D$.

For any admissible $F$ one has
\begin{equation}\label{T2-eq:cut}
 F(a,b)-c_F=\frac12\int_{\R^2}
       |{\bf1}_{x<a}-{\bf1}_{z<b}|\,\dd\ms_F(x,z).
\end{equation}
Here the integral runs over the full plane. It is finite by the
band condition. For almost every $b$ the conditional mass, before
normalization, at $z=b$ with $x<a$ equals $P-\partial_bF(a,b)$,
by taking rectangle increments from the negative tail in $x$.
This shows that the right side has the same $b$ derivative as $F$.
The first-coordinate identity is identical, so the difference is
constant. To see its value, the signed integral of
$ {\bf1}_{x<a}-{\bf1}_{z<b}$ equals $2P(a-b)$ plus a constant.
In the two opposite tails the unsigned integral equals this
signed integral or its negative. Comparing the equal tail constants
on the two sides gives \eqref{T2-eq:cut}.

Fix $a,b$. Let $u(y)$ and $v(y)$ be the two conditional probabilities
that the outer coordinates are below $a$ and $b$, respectively.
We have $h'(y)=2P(1-u(y)-v(y))$ almost everywhere.
For a proposed intermediate height $c$, the cut formulas for
$F(a,c)$ and $G(c,b)$ count the conditional mismatches with
$ {\bf1}_{y<c}$. Their sum, after subtraction of the tail constants
and division by $P$, integrates $2-u-v$ below $c$ and $u+v$ above
$c$. By the monotonicity of $h$, at a minimizer this chooses the
smaller expression pointwise almost everywhere. That smaller
expression is exactly the probability of a mismatch between the
outer indicators in the opposite-quantile coupling. Thus the outer
marginal gives the cut formula for $D$. Taking rectangle increments
recovers $\ms_D$.

The triple is minimizing almost everywhere as well. Suppose the
realized $y$ lies strictly above all minimizers for its outer
endpoints. By continuity and compactness, these endpoints can both
be increased slightly to rational bounds $a,b$ while preserving
the strict condition. For these rational bounds we have $h'(y)\ge0$
almost everywhere on the indicated set of heights. Thus $u+v\le1$,
and in the opposite-quantile coupling the probability of both
coordinates lying below their bounds is zero. Take the countable
union over rational choices. Below all minimizers, use rational
lower bounds instead. The interval property of the minimizer set
exhausts the alternatives.

\hd{Extending the coupling to all strips}
Disintegrate the inductively constructed measure for the remaining
strips given its two endpoints and insert the conditional path into
the triple. The relevant marginal is $\ms_G$, so induction gives
both assertions, the one-strip case being immediate. Integrating
the equality of costs and using Lemma~\ref{T2-lem:polar} proves
\eqref{T2-eq:vol}.
\end{proof}

\begin{corollary}\label{T2-cor:cross}
Almost every pair of paths from $\nu$ changes relative vertical
order at most once at the boundary columns. For any subchain $I$
let $\rho_I$ be its endpoint marginal, and let $B_I$ be defined
by the cut formula \eqref{T2-eq:cut} with measure $\rho_I$ and
tail constant the sum of the tail constants in $I$. Then $B_I$
is admissible with $\ms_{B_I}=\rho_I$. For any partition into
subchains $J$,
\[
        B_I\le\mathop{*}_{J} B_J,\qquad
        \A(B_I)=\sum_J\A(B_J).
\]
At the full chain $B_I=D$, and at individual strips the $B_I$
are the reduced kernels.
\end{corollary}
\begin{proof}
The marginal has uniform projections and bounded displacement.
In the cut formula the signed integral for $I$ is $2P(a-b)$,
by telescoping the signed integrals along the chain. Thus the
tails are correct. The formula is Lipschitz, and rectangle
increments recover $\rho_I$. The inequality follows from the
triangle inequality for the indicator differences along each path.

By integrating the cut formula,
$\A(B_I)-2PH c_{B_I}$ equals half the measure of ordered pairs
of paths whose relative order changes between the two ends of
$I$. The first path is restricted to a fundamental domain and
the other ranges over all translates. Almost surely there are
no ties at the finitely many columns. The sum of these counts
for the individual steps equals the count between the outer
endpoints by Theorem~\ref{T2-th:reduction}. Since the former counts
every change, almost no pair changes order twice. The same
counting identity now holds for every subdivision.
\end{proof}

\subsection{The three costs in a block}\label{T2-sec:three}
Set $P=20$, $H=4$, and charge a straight step of width $r$
and slope $s$ the amount $rJ(s)$, where
\[
 J(s)=
 \begin{cases} 1+s^2,& |s|\le10,\\
                 P|s|-99,& |s|\ge10 .
 \end{cases}
\]
A vertical step costs $P$ times its length. This cost is convex
in displacement and dominates length. Write
$J_r(a,b)=rJ((b-a)/r)$. For a strip $I$ of width $r$ let $F_I$
be the infimum of the costs of paths between prescribed endpoint
heights, with discounts on strict descendants. Let $G_I$ allow
the discount also on $I$. Both are $P$-Lipschitz in each endpoint
by adding vertical steps, are periodic, and satisfy
\[
     0\le F_I-hr\le G_I\le F_I\le J_r,\qquad
     F_I=\mathop{*}_{J\text{ child of }I}G_J .
\]
The first lower bound follows from Lemma~\ref{T2-lem:budget}.
The product formula follows by cutting paths at child boundaries,
since child certificates use interior points. On the finest level
$F_I=J_r$.

\hd{Tails}
Both costs equal $J_r$ for absolute endpoint slopes at least $9$.
Let $s$ be the endpoint slope truncated to $[-10,10]$.
The supporting line to $J$ at $s$ gives the lower bound
$(1-s^2)w+2s\,\Delta y$ on the undiscounted cost for a
displacement $(w,\Delta y)$. Each discount has an enclosing
portion of width $w\ge .3|I'|$ in its own interval $I'$,
with endpoint slope $s'$ satisfying $|s'|\le2$. These portions
have nested or disjoint horizontal interiors, because their ends
are child boundaries. For every maximal such portion of path
length $V$, the excess over this linear lower bound is at least
$w(s-s')^2\ge49w$ by convexity. It is also at least $V-41w$
since $(1-s^2)w+2ss'w\le41w$.
Thus it is at least $V/2$. The discounts inside this portion
total at most $V/10$ by Lemma~\ref{T2-lem:budget}. There is no ambiguity from vertical steps. A descendant's
enclosing endpoints are
strictly inside its own interval, and hence cannot coincide with
an ancestor's enclosing boundary. Separate maximal portions have
the same strict separation. Summing the excesses proves the
tail assertion.

\hd{Monge approximation}
There is an admissible $C_I$ with tail constant $-99r$,
equal to $J_r$ beyond absolute slope eleven, such that
\begin{equation}\label{T2-eq:approx}
       |C_I-F_I|\le e r,\qquad e=T^{-200}.
\end{equation}
Indeed $F_I$ satisfies the Monge inequality up to $4r/M$.
Intersect two nearly optimal paths with crossed endpoints and
exchange their tails. At most one certificate per path per
strict descendant level is lost at the cut, for a total possible
loss at most $2r/(M-1)$. This also holds for a vertical intersection,
since a certificate uses only interior points. Let the errors of
optimality tend to zero.

On a height lattice of mesh $d$ between $r M^{-1/4}/2$ and
$r M^{-1/4}$ dividing $H$, mix the sampled $F_I$ with $J_r$
using weight $16M^{-1/2}$ on $J_r$. Any adjacent lattice square
where a violation was possible has all four absolute slopes below
ten by the tail assertion. The added Monge slack there is
$16M^{-1/2}(2d^2/r)$, which suffices. Bilinear interpolation
preserves the Monge inequality by nonnegative rectangle increments
on each lattice square. The Lipschitz bound and the tails give
\eqref{T2-eq:approx}. At the finest level take $C_I=J_r$.

\hd{The product and the path measure}
In a block of top width $L$ work separately in each top strip.
For every interval $I$ of the block let $U_I$ be the product of
the $C_i$ of the bottom strips $i$ contained in $I$. Apply
Theorem~\ref{T2-th:reduction} to these bottom strips over the
whole top strip and take $B_I$ from Corollary~\ref{T2-cor:cross}.
Normalize the path measure by dividing by $2P$, so that its
marginal at every bottom boundary is Lebesgue measure. Write
$\nu$ for this normalized measure henceforth. Paths are linearly
interpolated between bottom boundaries. Each has slopes bounded by
eleven almost surely, since each reduced bottom kernel is at most
$C_i$ and at least the common tail lower bound.
The three families satisfy
\begin{equation}\label{T2-eq:three}
 B_I\le U_I,\qquad C_I\le U_I+2er,\qquad
 C_I\le\mathop{*}_{J\text{ child}} C_J+2er.
\end{equation}
For the last two statements use \eqref{T2-eq:approx} and ignore
intervening discounts. The same upper comparison holds for $C_I$
against the product of $C_J$ at any one finer level. All three families have the same tails
outside absolute slope eleven.

\subsection{Estimates averaged over levels}\label{T2-sec:avg}
For a family $V_I$ and a straight line $\ell$ of slope $s$ write
$V_I(\ell)$ for its value at the two line heights, and set
\[
 d_I(V,\ell)=\frac1r
 \left(\sum_{J\text{ child of }I} V_J(\ell)-V_I(\ell)\right).
\]
Use line measure $\dd s\,\dd a$ with $a$ the initial height in
a period. A change to the height at any other abscissa preserves
this measure. Unless otherwise indicated we integrate $|s|\le 16$.
The defects vanish outside absolute slope eleven for $C,U,B$.
For the original costs we will also need the nonnegative loss
\[
  l_I(\ell)=r^{-1}\left(\sum_{J\text{ child}} F_J(\ell)
                                                   -G_I(\ell)\right).
\]
We average over strips at a level with weight $r$ per strip.
A level sum of areas $\A$ uses no extra weight, as these areas
already scale with strip width. Average parent quantities over
transitions in the retained blocks. At a shared boundary, $C_I$
is unchanged between the blocks, while $U_I,B_I$ are defined in
the block currently under consideration. A bottom interval has
no children within that block and contributes no defect there.

\begin{lemma}\label{T2-lem:avg}
The following estimates hold, in either choice of coordinate axes.
\begin{enumerate}
\item Averaged over levels and strips the integrals of $l_I$ and
$|d_I(V)|$ for $V=C,U,B$ are $O(\log T/T)$.
\item For a typical block the sum over its top strips $K$ of
\[
       \sum_{i\subset K\text{ bottom}}\A(C_i)-\A(C_K)
\]
is at most $D h^2 Q^{2.006}$. The analogous sum of the integrals
of $\sum_i C_i(\ell)-C_K(\ell)$ has the same bound.
\item For each of the differences
\[
 w_I=\frac{U_I-B_I}{r},\qquad
 w_I=\frac{U_I-C_I}{r}+2e
\]
the mean over levels and strips of $\int w_I\,\dd a\,\dd s$
and of
$\int w_I\,\dd(\ms_{U_I}+\ms_{V_I})$, with $V=B$ or $C$
respectively, is $O(D\log T/T)$. In the second integral the
argument of $w_I$ is the pair of endpoints.
\end{enumerate}
\end{lemma}

\begin{proof}
For straight tests the sums telescope because the line measure
is invariant. For $l_I$ use
$\sum_J F_J(\ell)-F_I(\ell)\ge0$ and
$\sum_J(F_J-G_J)(\ell)\le\sum_J F_J(\ell)-F_I(\ell)$.
The topmost possible extra $F_I-G_I$ has bounded integral after
summing over its strips. Thus the sum over all levels is $O(1)$.
For $C$ use \eqref{T2-eq:approx}, with total error $O(Te)$.
The nonnegative defects for $U$ telescope within each block to
the difference between the sum of the bottom costs and their
product. This is at most the corresponding difference for $C$
plus $2eL$ in a top strip. For $B$ the bottom costs can only
decrease and the top is the same product. This proves the first
assertion and the straight part of the second by Markov's
inequality. For the straight part of the third assertion,
fix a top strip $K$ and one intermediate subdivision into intervals
$I$. On a common line, suppressing its argument, we have
\[
 \sum_I U_I\le\sum_{i\text{ bottom in }K} C_i,\qquad
 \sum_I B_I\ge B_K=U_K,\qquad
 \sum_I C_I\ge C_K-2eL.
\]
The first inequality uses the line heights as competitors in each
product. The second uses Corollary~\ref{T2-cor:cross} and the last
uses the common-level comparison following \eqref{T2-eq:three}.
Since $U_K\ge C_K-2eL$, for either definition of $w_I$ this gives
\[
        \sum_I |I|w_I \le
          \sum_{i\text{ bottom in }K} C_i-C_K+4eL .
\]
This also controls the possible difference between the original
and reduced costs at the bottom. Integrating and summing over
levels counts the nonnegative right side at most $D+1$ times
per block. The telescoping estimate above gives the claimed mean.

For areas, $\A(C_I)=O(r)$ in absolute value by the support
and value bounds. Subadditivity, \eqref{T2-eq:three} and
Lemma~\ref{T2-lem:polar} show that
$\sum_J\A(C_J)-\A(C_I)\ge-O(er)$ for any subdivision within
a block at a common finer level. Thus the total area differences
in assertion 2 telescope to $O(1)$, with negative parts bounded
by $O(Te)$. There are $\Theta(T/(D\log T))$ blocks, proving
the area assertion by Markov's inequality.
At any intermediate level the sum of $\A(U_I)-\A(C_I)$ is
at most the block difference plus $O(e)$, by subadditivity
and comparison to $C_K$. The same bound holds for
$\A(U_I)-\A(B_I)$ since the $B$ areas add up to $\A(U_K)$
and $C_K\le U_K+2eL$. Indeed, Lemma~\ref{T2-lem:polar} gives
\[
 r\int w_I\,\dd(\ms_{U_I}+\ms_{V_I})
 =\A(U_I)-\A(V_I)+
 \begin{cases}
  0 & \text{for the comparison with }B,\\
  8PHer & \text{for the comparison with }C.
 \end{cases}
\]
Each measure has mass $2PH$ per period. The corrections therefore
sum to $O(e)$ per level, and averaging as for the straight tests
proves the remaining estimate.
\end{proof}

\hd{Variance of the secant slopes}
For a path let $s_I$ be its secant slope in $I$. Then
\begin{equation}\label{T2-eq:var}
 \int\sum_{J\text{ child}}\frac{|J|}r(s_J-s_I)^2\,\dd\nu
             =\frac1P\int d_I(B,\ell)\,\dd a\,\dd s .
\end{equation}
Indeed for two admissible kernels of the same tails on an
interval of width $r$, the difference of their integrals of
$((b-a)/r)^2$ against the respective mixed derivative measures is
$2r^{-2}\int(F-G)\dd a\,\dd b$, by integration by parts.
Use $J_r$ as reference. Its normalized slope distribution is
independent of $r$, and $\sum_J |J|s_J=rs_I$. This gives
\eqref{T2-eq:var}. A path's maximum deviation from its secant in
units of $r$ is bounded by the square root of this sum of
squared differences for that path, plus $22/M$, by interpolation
at the child boundaries. The squared difference from the
top-strip slope, averaged at an intermediate level over the
descendant strips with their width weights, is bounded by the
sum of the same variances along the intervening levels. This is
the variance identity for conditional means of the velocity.
Consequently the mean integrals of squared normalized deviation
and of $(s_I-s_K)^2$ are $O(\log T/T)$ and $O(D\log T/T)$,
respectively.

\subsection{Cost differences at a fixed slope}\label{T2-sec:ent}
We give details of how little a normalized cost difference $w_I$
can depend on position. For both choices it is nonnegative,
uniformly bounded, and uniformly Lipschitz in the endpoint heights
in units of $r$. The possible constant $2e$ poses no issue.
Let $I^+$ denote the parent.
\begin{lemma}\label{T2-lem:hell}
For either choice we have
\[
  \mathop{\rm mean}_{I}
    \int\big(\sqrt{w_I(\ell)}-\sqrt{w_{I^+}(\ell)}\big)^2
                              \,\dd a\,\dd s
                  \le C(\log T)^2/T ,
\]
where comparisons do not cross block boundaries.
\end{lemma}
\begin{proof}
Along one line in a parent let $m$ be the mean of the children's
$w$'s. Its difference from the parent value is bounded by
$|d_{I^+}(U)|+|d_{I^+}(V)|$. For $f(u)=u\log u$, $f(0)=0$,
the mean of $(\sqrt{w_I}-\sqrt m)^2$ is at most the mean of
$f(w_I)-f(m)$, by
$x\log(x/y)-x+y\ge(\sqrt x-\sqrt y)^2$.
We can replace $f(m)$ by $f(w_{I^+})$ with error bounded by
$C\log T\, |m-w_{I^+}|+O(T^{-10})$, by truncating the derivative
near zero. Also
$(\sqrt m-\sqrt{w_{I^+}})^2\le |m-w_{I^+}|$.
Telescope the entropy differences over each block. A bottom
value for $U-C$ is just the additive constant, and the top
$U-B$ difference is zero. For the other two boundary terms,
the sums over all blocks of their integrals in absolute value
are $O(\log T)$, since $|f(u)|\le C\log T\,u+O(T^{-10})$
on the bounded range and the total boundary integrals of $w$
are $O(1)$. For $U-C$ at the top use the straight block
difference. For $U-B$ at the bottom use
$\sum_i(C_i-B_i)(\ell)\le\sum_i C_i(\ell)-U_K(\ell)$.
Lemma~\ref{T2-lem:avg} finishes the proof.
\end{proof}

\hd{Local coordinates}
In a square of side $r$ use unit width and height, translating
and scaling both axes by the same factor, and divide all costs
by $r$. Use lower case $a,b$ for the resulting heights,
$s=b-a$, and $\mu$ for the corresponding mixed derivative
measure, which is the original measure transported and divided
by $r$. Its marginals are $2P$ times Lebesgue measure. Use
$w(a,s)$ for the difference $w_I$ in these coordinates.
Averages of nonnegative local integrals over a fixed bounded
height range are bounded by a constant times the previous
global averages, by bounded overlap of the translated windows.

Fix a smooth nonnegative function $\phi$ of integral one
supported on $[-5,5]$. Let $w_0(s)=\int \phi(a) w(a,s)\dd a$.
For a typical level and square, for both differences, we have
\begin{align}
 \int_{|a|\le6,\,|s|\le16}
       (\sqrt{w(a,s)}-\sqrt{w_0(s)})^2\dd a\,\dd s
                          &\le h^2 Q^{2.006},\label{T2-eq:H}\\
 \int_{|a|\le6,\,|s|\le16} w(a,s)\dd a\,\dd s+
 \int_{|a|\le6}w\,\dd(\mu_U+\mu_V)
                          &\le D h^2 Q^{2.006}.\label{T2-eq:m}
\end{align}
For \eqref{T2-eq:H}, on a fixed slope varying $a$ over this range
changes the parent normalized difference by $O(1/M)$.
Use Lemma~\ref{T2-lem:hell} and the reverse triangle inequality
for the $L^2(\phi)$ norm to replace its square root by
$\sqrt{w_0}$. For \eqref{T2-eq:m} use Lemma~\ref{T2-lem:avg}.
Both follow by Markov, since $h^2 Q^{2.006}=Q^{0.004}/T$.

\begin{lemma}\label{T2-lem:energy}
In each such square
\[
       \int_{\R} (w_0')^2\dd s\le h Q^{1.006}.
\]
\end{lemma}
\begin{proof}
For fixed $a$ the square roots in \eqref{T2-eq:H} are uniformly
$1/2$-H\"older in $s$. Thus the fourth power of the supremum of
their difference in absolute value is bounded by a constant
times its squared integral. This follows by integrating where
it stays at least half the maximum, and the difference vanishes
outside $[-11,11]$. By Cauchy--Schwarz the integral over $|a|\le6$
of the squared supremum is at most $C h Q^{1.003}$. With the uniform
first marginals, \eqref{T2-eq:m} now gives
\[
       \int\phi(a)w_0(s)\dd(\mu_U+\mu_V)
                \le C(h Q^{1.003}+D h^2 Q^{2.006}).
\]
In $(a,s)$ coordinates the signed measure $\mu_U-\mu_V$ is
$(\partial_s^2-\partial_a\partial_s)w$. Pair with $\phi w_0$
and integrate by parts. The first term gives $-\int (w_0')^2$.
The other is bounded in absolute value by
$\|\phi'\|_\infty\|w_0'\|_\infty\int_{|a|\le6,|s|\le16} w$.
To justify this calculation, subtract the common tail value of
the test profile before smoothing. This leaves the pairing unchanged
because the measures have equal first marginals. The resulting
compactly supported Lipschitz function admits smooth approximations
converging uniformly and in $W^{1,2}$, with uniformly bounded
derivatives. The same argument applies in the next test.
The Lipschitz bound and \eqref{T2-eq:m} prove the assertion.
\end{proof}

\hd{A comparison for both profiles}
Choose $\phi$ strictly positive on $[-3,3]$ in the preceding
argument. Write $w^V$ and $w_0^V$ for the difference and
its average using $V=C$ or $B$. For both $V$ we claim
\begin{equation}\label{T2-eq:profile}
       \int_{|a|\le 2} w_0^V(b-a)\dd\mu_C(a,b)
                                     \le C h Q^{1.006}.
\end{equation}
The assertion with $\mu_U$ follows directly from the proof
of Lemma~\ref{T2-lem:energy}. To change measures, test
$\mu_U-\mu_C$ against $\phi(a)w_0^V(s)$. Integration by
parts as in that proof gives
\[
 \int\phi w_0^V\dd(\mu_U-\mu_C)=
     -\int (w_0^C)'(w_0^V)'\dd s
     -\int \phi'(a)(w_0^V)'(s)w^C(a,s)\dd a\,\dd s .
\]
The first term is bounded by $h Q^{1.006}$ by Cauchy--Schwarz.
The other is $O(D h^2 Q^{2.006})=o(h)$ by \eqref{T2-eq:m}.
Since both profiles are nonnegative and $\phi$ is bounded
below on $[-2,2]$, this proves \eqref{T2-eq:profile}.

\subsection{Transferring a concentration}\label{T2-sec:transfer}
Keep the local coordinates and bounds \eqref{T2-eq:H}--\eqref{T2-eq:m}.
For $z=(x,y)$ in the central square
$[.495,.505]^2$ and $|s|\le 1.2$, the line through $z$ of slope
$s$ has endpoint pair
\[
               (a_z,b_z)=(y-xs,y+(1-x)s).
\]
Write $R_z(v)$ for the square of radius $v$ in the maximum norm
about this pair. We allow a measurable choice of $s=s(z)$.
All exceptional area bounds below are uniform in the choice.

\begin{lemma}\label{T2-lem:transfer}
Put $v=hQ^{2.02}$ and $W=hQ^{5.10}$. On a set of
central points suppose $\mu_C(R_z(v))\ge c h$, for a fixed $c>0$.
Except on a set of area $o(1)$ we have
\[
                \mu_B(R_z(W))\ge c h/2 .
\]
\end{lemma}
\begin{proof}
Fix $x$ and integrate over the relevant heights $y$. A given
endpoint pair belongs to $R_z(v)$ for a set of $y$ of length at most
$2v$, by interpolation at $x$. Apply \eqref{T2-eq:profile} to the
sum of the two profiles. Except on a set of length $O_c(Q^{-0.014})$,
each small square contains a point where both $w_0^C,w_0^B$ are
at most $hQ^{3.04}$. Indeed, integrating first over small squares,
then over $y$, bounds the exceptional length by
$C v h Q^{1.006}/(ch\cdot hQ^{3.04})$.

Partition the endpoint plane into half-open rectangles of width
$v$ in $a$ and height $W/4$ in $b$. For each rectangle $i$ meeting
the remaining centers
$(a_z,b_z)$, let $Y_i$ be their set of heights. Enlarge the rectangle
by $v$ on all sides to obtain $E_i$, and put $m_i=\mu_C(E_i)$.
Then
\begin{equation}\label{T2-eq:tile}
        m_i\ge ch,\qquad ch\,|Y_i|\le 2v m_i .
\end{equation}
The first assertion follows by including one small square. The second
follows by integrating the mass of all these squares over $Y_i$ and
using the multiplicity bound. We compare the error with the
\emph{whole} mass $m_i$ whenever several centers use the same rectangle.

Choose a smooth product cutoff $\psi_i$ equal to one on $E_i$, between
zero and one, supported in the further enlargement $E_i^+$ by $v$
horizontally and $W/8$ vertically. Its two derivatives are bounded
by $C/v,C/W$ and its mixed derivative by $C/(vW)$, by rescaling.
These supports have bounded overlap and each is contained in $R_z(W)$
for every $y\in Y_i$, since $v=o(W)$. All are inside the local
integration windows. For either profile, abbreviate it by $w_0$
and its full difference by $w$. On $E_i^+$, the energy bound and
a point passing the profile test give
\[
 w_0(b-a)\le hQ^{3.04}+C\sqrt{W h Q^{1.006}}
                 \le hQ^{3.065}.
\]
Here the slope varies by $O(W)$, and $(5.10+1.006)/2=3.053$.

Test $\mu_C-\mu_B$ against $\psi_i$. Each difference contributes,
up to sign, the integral of $w(a,b-a)\partial_a\partial_b\psi_i$
in the endpoint coordinates. For the part $w_0(b-a)$ integrate
by parts in the first coordinate and use Cauchy--Schwarz in the
second. The absolute contribution is at most
\[
             C v\sqrt{hQ^{1.006}/W}=C h Q^{-0.027},
\]
by the energy estimate. For the rest define
\[
 e_i=\frac1{vW}\int_{E_i^+}
  \left(\sqrt{w(a,b-a)}-\sqrt{w_0(b-a)}\right)^2\,\dd a\,\dd b .
\]
Factoring the difference of squares, the absolute error is at most
$C(e_i+\sqrt{e_i h Q^{3.065}})$ by Cauchy--Schwarz. By
\eqref{T2-eq:tile}, bounded overlap and \eqref{T2-eq:H},
\[
 \sum_i |Y_i|\frac{e_i}{m_i}
 \le \frac{C_c}{hW}h^2 Q^{2.006}
 = C_c Q^{-3.094}.
\]
Here $\sum_i |Y_i|\le1$ since the selected center is single-valued
at fixed $x$, and $\sum_i e_i\le C h^2Q^{2.006}/(vW)$ by bounded
overlap. Divide each error by $m_i$. Using $m_i\ge ch$ and applying
Cauchy--Schwarz to the weighted sum, we bound the sum of these
relative errors with weights $|Y_i|$ by
\[
 C_c\big(Q^{-0.027}+Q^{-3.094}
                 + Q^{(3.065-3.094)/2}\big)=o(1).
\]
Consequently outside a set of $y$ of length $o(1)$ the discrepancy
on the cutoff is at most $m_i/2$. The cutoff captures at least
$m_i$ for $\mu_C$, hence at least $m_i/2$ for $\mu_B$. Integrating the
uniform estimate in $x$ proves the lemma.
\end{proof}

\subsection{Lines through a typical point}
We record the elementary maximal estimate used for selecting
representatives for comparison tests. We call a representative
used in such a test a \emph{marker}. In a unit strip with vertical
coordinate $y$,
fix $x_0\in[0,1]$. For a set $E$ of finite area, $0<d<1/2$,
and $u$ in a bounded interval, consider
\[
   \mathcal M_d E(u)=
     \sup_{|s|\le 10}\frac1{2d}
      \int_0^1\int_{|y-u-(x-x_0)s|\le d}\bo_E(x,y)\dd y\,\dd x .
\]
\begin{lemma}\label{T2-lem:max}
On any interval of bounded length,
$\int(\mathcal M_d E)^2\dd u\le C\log(2/d)|E|$.
\end{lemma}
\begin{proof}
Choose any measurable slope at each $u$. The intersection area
of the two tubes for $u,u'$ is at most
$C d^2/(d+|u-u'|)$. If $|u-u'|>4d$ and the tubes meet, the
slopes differ by at least $|u-u'|/2$, proving the estimate,
and otherwise the area bound $2d$ suffices.
The integral operator of tube averaging times its adjoint
has kernel bounded by $C/(d+|u-u'|)$, with both row and column
integrals $O(\log(2/d))$. Cauchy--Schwarz gives the claimed
squared norm bound. Take nearly maximizing slopes from a
countable dense set, using continuity of integrals over moving
tubes.
\end{proof}

Work henceforth in typical level squares satisfying all the
preceding local bounds for both orientations. Take a central
point $z=(x_0,y_0)$. Except on $o(1)$ area it is in a primary
cell and the following holds for either coordinate system.
For every line through $z$ of slope at most two in absolute
value, at all but $o(1)$ length of abscissas in the portion
under consideration inside the square, we can use a primary
representative within distance $T^{-20}$ of the line point.
Indeed apply Lemma~\ref{T2-lem:max} to the nonprimary cells with
$d=T^{-21}$. Their area is at most $Z^{-1/4}$ and $\log T$
is negligible compared to $Z^{1/4}$. At all but $o(1)$
lengths of $x$ the indicated cross-section of the tube cannot
be entirely nonprimary. The width of a cell is at most
$T^{-30}$. All marker ranges below are separated from the
boundary of the square.

In each strip, use the straight loss $l_I$ of
Section~\ref{T2-sec:avg} in normalized units. At a typical central
point the measure of slopes in $[-1.2,1.2]$ at which this
loss exceeds $h/100$ is at most $h Q^{2.012}$, in both systems.
This follows by changing the initial line height to its height
at $x_0$, using Lemma~\ref{T2-lem:avg} and Markov's inequality.
Call the other slopes good. The sampled path consisting of
straight line heights at child boundaries cannot exhibit a
primary certificate there when the slope is good. Otherwise
joining by arbitrarily near minimizers for the $F_J$ gives
$l_I\ge h$. Any marker within $T^{-20}$ of the line at the
designated abscissa can use the nearest child boundary, with
error less than $\lambda$. For enclosing columns take boundaries
near $x_0\pm .22$.

\hd{Marker convention}
For example use one primary marker at each of the twelve ranges
of $x-x_0$ centered at
\[
     \pm .03,\quad \pm .06,\quad \pm .09,\quad
     \pm .12,\quad \pm .15,\quad \pm .18
\]
of radius $.002$, together with the center representative.
A good line has one sign on its interior comparisons by the
sign test in Section~\ref{T2-sec:discount}. This applies to any
choice in the ranges, by holding a common interior pair fixed
when changing one other choice. Equivalently one may compare
each chosen pair to the same first and last points using additional
markers. The sign also applies to any comparison of the center
to a primary representative close to the line at $x-x_0\in[.089,.091]$,
by using that representative as the $.09$ marker.
For the straight test here and below closeness at most
$10T^{-20}$ suffices.

There is at least one coordinate system in which both good
signs have slope measure bounded below by an absolute constant.
Indeed use positive slopes in $[.99,1.01]$ and negative slopes
in $[-1.01,-.99]$ for the first coordinates, retaining those
that are good also after inversion of slope. Only $o(1)$
measure is lost. The two signs for each positive-slope line
agree, and for each negative-slope line they are opposite.
To see this use a common comparison of the center with a
primary representative at horizontal offset in $[.0895,.0905]$
and within $T^{-20}$ of the line. In the other system this
is an interior marker as well, with offset of absolute value
between $.088$ and $.092$. Additional markers on either side suffice.
If each system had just one sign outside an arbitrarily small
constant measure, the two requirements would contradict one
another. We select one system in which both signs have positive
constant measure.

\begin{lemma}\label{T2-lem:mass}
Except for $o(1)$ area in these tests, there is an interval of
slopes of length $v/10$, $v=h Q^{2.02}$, with midpoint $s=s(z)$,
containing good slopes of each sign of measure at least $c_0v$
for an absolute $c_0>0$,
and
\[
                        \mu_C(R_z(v))\ge h/2 .
\]
Here and below a bound on exceptional area may be averaged over
the levels and squares.
\end{lemma}
\begin{proof}
Slide the interval in $[-1.2,1.2]$. If no interval has both
measures at least $c_0v$, since the total bad measure is $o(v)$
the same sign must occupy all but $2c_0v$ of every interval, by
continuity. Disjoint intervals covering all but $v/10$ contradict
the lower bound on the other total measure for sufficiently
small $c_0$. We can halve $c_0$ and select a rational midpoint
by enumeration. Throughout we may make measurable choices by
using finite tests on representatives and countable dense
choices where inequalities have slack.

Suppose the asserted mass bound fails. Take one good line of
each sign in the selected interval. Their endpoint pairs are the
two crossed corners of a rectangle contained in $R_z(v)$. Splice
the lines at $z$ to obtain the two uncrossed pairs. At the
nearest child boundary use a common height, changing the summed
child costs by $O(P/M)$ by Lipschitz continuity. Both spliced
paths, sampled at the child boundaries, now have a primary
certificate. Indeed there are incompatible interior comparisons
on the left and on the right, and both sides have additional markers.
The enclosing columns near $x_0\pm.22$ still satisfy the slope
condition.

Write $S_1,S_2$ for the two spliced sums of child $F$ costs, in
units of $r$. Each bounds the corresponding $F_I$ from above,
and each exceeds the corresponding $G_I$ by at least $h$.
The original two sums were at most their $F_I$ costs plus $h/100$
each. By the rectangle identity for $\mu_C$, the sum of the
two original $F_I$ costs exceeds the sum for the new pairs by
at most $h/2+4e$. Write $F'_i,G'_i$ for the normalized costs at
the two new pairs. Each $S_i-F'_i$ is nonnegative, and
\[
  \sum_{i=1}^2(S_i-F'_i)\le h/2+4e+2h/100+O(P/M)<2h/3.
\]
Since $S_i-G'_i\ge h$, each pair has $F'_i-G'_i\ge h/3$.

Fix $x_0$. As the two slopes vary, one particular spliced pair
has endpoint area at least $c v^2$, by the Jacobian
$x_0(1-x_0)$. Any endpoint pair is used at a set of $y_0$
of length at most $2v$. Indeed, for spliced slopes $s_1,s_2$,
$(1-x_0)a+x_0b=y_0+x_0(1-x_0)(s_2-s_1)$, and
$|s_2-s_1|\le v/10$. Integrating also
over $x_0$, the integral of normalized $F_I-G_I$ bounds from
below $c h v$ times the exceptional area. Its mean over levels
and squares is $O(\log T/T)$ by Lemma~\ref{T2-lem:avg}, since
$F_I-G_I\le r l_I$. This proves the claim.
\end{proof}

\subsection{Grouping the paths by starting height}\label{T2-sec:groups}
We now work with the paths of the bottom product. Until returning
to the local square, lengths here are in original units.
For each top strip $K$, label a path by the dyadic bin containing
its initial height. Use every bin width $l$ of the form $L2^{-j}$
between
\[
           hQ^{-10}L/2\qquad\text{and}\qquad h Q^{28.10}L .
\]
We include the largest such width and take as smallest the
dyadic rounding down of $h Q^{-10}L$. There are $O(\log T)$
choices of width, the same list of $j$ in each top strip.
At each width we have a partition into labels. The initial
height has Lebesgue measure, so a label of width $l$ has mass
$l$. We keep labels on the full vertical line, using period
translations when integrating.

For label $j$ (the actual bin, including its width) and a bottom boundary
column $x$, let
\[
       V_j(x,y)=\nu\{\text{label } j,\ Y(x)\le y\},
\]
where $Y$ denotes the height of a path. At other $x$ use the
bottom boundary immediately to its left. Write $p_j(x,y)$ for
its derivative in $y$. Each $0\le p_j\le1$, and the sum at
any given width is one almost everywhere. In particular
$V_j$ is $1$-Lipschitz in $y$. The speed bound implies
\begin{equation}\label{T2-eq:Ulip}
 |V_j(x,y)-V_j(x',y)|\le 11(|x-x'|+r_{\rm bot}),
\end{equation}
where $r_{\rm bot}$ is bottom width. Indeed the two cumulative
distributions at columns distance $d$ apart are bracketed by
translating the height threshold by $\pm11d$.
For any square $B$ let $d_j(B)$ be the average of $p_j$ on $B$.

\hd{Levels used in the lower estimate}
Number the levels within a block from $0$ to $D$. We test
levels $2,\ldots,D-2$, so that the number of tests is $D-O(1)$
and $r_{\rm bot}\le r/M^2$. To use the discounts at all these
levels together, we will give a single law for the motion of the
ranks in each top strip. The law will use the first square along
a chain where the label density reaches a fixed threshold.

\begin{lemma}\label{T2-lem:labelentropy}
For a tested square $B$, let $\bar p_j$ denote the average of
$p_j$ on each fine subsquare of the subdivision of $B$ with relative
mesh $2^{-\lceil60\log_2 T\rceil}$. At a typical $B$,
\begin{equation}\label{T2-eq:uniform}
 \sum_j \frac1{|B|}\int_B |\bar p_j-d_j(B)|\le Q^{-18}.
\end{equation}
Here $B$ denotes a square, $|B|$ denotes its area, and $B_I$
remains the kernel associated to a strip. The sum includes all widths.
\end{lemma}
\begin{proof}
In a top square choose a uniform point and draw a label with
probabilities $p_j$ at that point, at one width. It takes only
$T^{O(1)}$ values since the speed is bounded and the smallest
width is at least $hQ^{-10}L/2$. Its conditional entropy given
successively finer squares is nonincreasing with total drop
$O(\log T)$. The mean squared $\ell_1$ change of conditional
probabilities between two nested partitions is bounded by twice
the drop, by the conditional relative entropy identity and
Pinsker's inequality. For \eqref{T2-eq:uniform} the successive
ranges of refinement are disjoint since $M\ge T^{1000}$.
The mean $\ell_1$ change at one width is therefore
$O(\sqrt{\log T/D})$. Sum over the widths and
apply Markov's inequality. The argument also works with top
squares in a period of height four.
\end{proof}

\hd{Control at individual columns}
In local coordinates in $B$ write $V_j$ for the cumulative
function divided by $r$, using the translated physical heights
as its arguments. An additive constant independent of $x,y$
may be removed. Put $d_j=d_j(B)$. For all labels there is a
common exceptional subset $E$ of area at most $Q^{-10}$ such
that outside it
\begin{equation}\label{T2-eq:density}
  |V_j(x,y')-V_j(x,y)-d_j(y'-y)|
                    \le Q^{-7}|y'-y|
\end{equation}
for every $y'$ in the square with $|y'-y|\ge T^{-24}$.
Indeed exclude points where the uncentered vertical maximal
average of $\sum_j|\bar p_j-d_j|$ exceeds $Q^{-7.5}$. The
one-dimensional weak maximal inequality and \eqref{T2-eq:uniform}
bound the area by $C Q^{-10.5}$. To see the maximal inequality,
cover a compact subset of the strict superlevel set in a column
by finitely many witnessing intervals, enlarging them slightly if
needed. Select disjoint intervals in decreasing order of length.
Their triples cover the finite family. Sum their lengths using
the threshold and apply inner regularity. The integrals
of $\bar p_j$ over any vertical interval differ from those of
$p_j$ at the given $x$ by $O(T^{-60}+1/M)$, by
\eqref{T2-eq:Ulip} at the endpoints and adjustment of the two
partial fine subsquares. This proves \eqref{T2-eq:density}.

At a typical central point we can use \eqref{T2-eq:density} there,
and for every line through it of slope at most two we can use
the same estimate with $2Q^{-7}$ in place of $Q^{-7}$ at
all but $o(1)$ length of the line's abscissas in the interior
region used for markers, for $|y'-y|\ge T^{-19}$.
In fact apply Lemma~\ref{T2-lem:max} to $E$ with $d=T^{-23}$.
At the indicated abscissas a point outside $E$ is available
within vertical distance $T^{-23}$, and the Lipschitz bound
gives the assertion. We will also use this reasoning directly
for estimates at distance $\lambda/100$ and larger.

\begin{lemma}\label{T2-lem:group}
At all but $o(1)$ area of the selected central points of
Lemma~\ref{T2-lem:mass}, in the selected coordinates there is a
label $j$ with $d_j\ge Q^{-5.12}$ for which
\begin{equation}\label{T2-eq:flux}
 \left|V_j\big(x,y_0+(x-x_0)s\big)-V_j(x_0,y_0)\right|
                      \le C(h+d_j h Q^{5.11}).
\end{equation}
Here $s$ is the midpoint slope from that lemma. The bound holds
at the abscissas within $.23$ of $x_0$ where the line satisfies the
density estimate following \eqref{T2-eq:density}. These exclude only
$o(1)$ length.
\end{lemma}
\begin{proof}
By Lemma~\ref{T2-lem:transfer} there
is a set of paths of normalized mass at least $c h$ with both
endpoint heights in the local strip within $hQ^{5.10}$ of the
line. Normalized mass in this proof is $\nu/r$, which has local
endpoint marginal $\mu_{B_I}/(2P)$ for the strip $I$ by Corollary~\ref{T2-cor:cross}.
At a real abscissa the cumulative ranks use the preceding bottom
boundary. The interpolated height differs there from the sampled
one by at most $11r_{\rm bot}/r$ in local units. We first remove
some exceptional paths. We detail the averaging justifying
the removals because a random central point selects the slope
adaptively.

We require maximum deviation from the secant in $I$, in units
of $r$, at most $hQ^{5.11}$. In top units the maximum deviation
in $K$ must be at most $hQ^{28.08}$, and
$|s_I-s_K|\le hQ^{28.08}$. By \eqref{T2-eq:var} and its consequences
the mean masses of violations in a period are
\[
 O\left(\frac{\log T}{T h^2 Q^{10.22}}
          +\frac{D\log T}{T h^2 Q^{56.16}}\right).
\]
For the top deviation the factor $D$ allows for using only the
tops of blocks in the average. For any fixed $x_0$ each excluded
path can occur for at most $2hQ^{5.10}$ length of $y_0$ by
interpolation of the endpoints. Summing over the squares of the
strip cancels the factor $1/r$ in normalized mass against their
vertical weight $r$ (only a bounded number of squares can occur
for one path). Thus the mean excluded normalized mass among the
selected paths is $o(h)$.

One further removal concerns crossings within a smallest bin.
For a path of that bin, at a bottom boundary column $x$ its
vertical rank among the paths of the bin is $V_j(x,Y(x))$
in original units. The total variation over the bottom columns
of the entire top strip, averaged over paths in a period,
is at most $H l_{\min}$, where $l_{\min}$ is the smallest bin
width. Indeed the change in rank is bounded by the mass of
partners switching relative order, and each pair switches at
most once by Corollary~\ref{T2-cor:cross}. Restrict the variation
to $I$ and divide by $r$. Its mean integral over paths and
strips at the level is at most $H l_{\min}/L$. Therefore the
mass with local variation exceeding $h$ is
$O(Q^{-10})$. Apply the same multiplicity bound as above.
Markov's inequality leaves at least $c' h$ normalized mass for
typical selected centers.

The remaining paths stay within $3hQ^{5.11}$ of the indicated
line throughout $I$ in local units. Their starting heights
in $K$ lie in an interval of length at most $10h Q^{28.08}L$.
Indeed use their top deviation and top slope at the common
column of the center, and then extrapolate back to the start.
The distribution of starting heights has no atoms. Choose
two of these paths, one in each outer quarter by starting
height, that have the at-most-one-crossing property with
almost every other path. They exist by Fubini. The open interval
between their starting heights carries at least half the
remaining mass.

Decompose this open interval into maximal whole dyadic bins of
the allowed widths, together with at most two end pieces in
smallest bins. There are $O(\log T)$ pieces since the interval
is shorter than the largest width. At each width at most two
whole bins are maximal, as otherwise an adjacent sibling pair
could be merged. Endpoints have zero mass. A label $j$ corresponding
to a piece carries at least $c''h/\log T$ of the selected
normalized mass. At the column of $x_0$ this mass lies within
$4hQ^{5.11}$ of $y_0$, using also the rounding of columns.
By \eqref{T2-eq:density} this implies $d_j\ge Q^{-5.12}$.

It remains to control the cumulative mass on the line. We need this
only at the center and at abscissas $x$ within $.23$ of $x_0$ where
the line has the density estimate following \eqref{T2-eq:density}.
At each such column the $j$-mass within $4hQ^{5.11}$ of the line
is at most $C d_j h Q^{5.11}$ by that estimate, since the heights
are internal and $Q^{-7}=o(d_j)$. The center has the same property.

If $j$ is a smallest bin, take one selected path in the piece with
rank variation at most $h$. Its rank differs from $V_j$ on the line by
at most the mass just bounded, at both columns. This proves the claim
since $d_j\ge Q^{-5.12}$. Otherwise almost every path of the label
starts strictly between the two chosen paths. No such path can lie
below both at one boundary column in $I$ and above both at another.
If it lies below first, it must have switched order twice with the
path starting lower, and in the other case with the path starting
higher. Thus a change of the indicator of being below the line can
occur only for paths within $4hQ^{5.11}$ of the line at one of the
two columns. The same mass estimate proves the claim. Moving to
boundary columns costs $O(1/M)$ by \eqref{T2-eq:Ulip}, negligible
compared with $h$.
\end{proof}

\subsection{Forcing a discount in cumulative coordinates}
\label{T2-sec:force}
We stay in the unit local square. For any label with
$d_j\ge Q^{-5.12}$ let $Y_j(x,u)$ be the increasing generalized
inverse of $V_j(x,\cdot)$ on the interior of its range. Take
the left endpoint in case of a flat interval. Endpoints of the
rank domain may be defined using the extremes of the support.
Use the dyadic thresholds
\[
 \Theta=\{2^{-a}:a\in\mathbb Z_{\ge0},\ 2^{-a}\ge Q^{-5.13}\}.
\]
For each such label in $B$ designate the largest $\theta\in\Theta$
at most $d_j$. For large $T$ this exists and $d_j/2<\theta\le d_j$.
For this local test set
\[
        A=h Q^{5.13}\theta,\qquad \delta=hQ^{-5.16}\theta .
\]
The designation depends only on the square and label. Thus the error
in \eqref{T2-eq:flux} is $o(A)$, including its additive $O(h)$
term. Scaling both quantities by the same density keeps the fraction
of useful speeds independent of the label.
We test paths sampled at child boundary columns of the form
\begin{equation}\label{T2-eq:lineU}
       Y_j(x,u+\alpha(x-x_0)),\qquad |\alpha|\le A .
\end{equation}
Only columns within $.23$ of $x_0$ are needed in the local
test. The path will later be supplied by a construction over
the whole top strip. The argument below ensures the inverse
is evaluated inside its domain at all required columns.

\hd{Availability of markers in cumulative coordinates}
We give details allowing the choice of the label and the center
to depend on the order. For each of the indicated labels define
a bad set in $(x,u)$ as follows. Include the points for which
the inverse lies in the square and either lies in a cell
without a representative or belongs to the set $E$ of
\eqref{T2-eq:density}. One may also include all ranks of nontrivial
flat intervals at that column, a null set. Outside the range
put nothing into the bad set. Write $b_j$ for its area.
At any one label width we have
\[
               \sum_j b_j\le Q^{-5.13}+Q^{-10}.
\]
Indeed $\dd u$ pulls back to $p_j(x,y)\dd y$ and the $p_j$
at a fixed width sum to one. The two exceptional sets in
physical coordinates are common to all the labels.
Set $d_*=T^{-22}$. For a typical central
point, simultaneously for all the indicated labels, every
rank line through $(x_0,V_j(x_0,y_0))$ with slope of absolute
value at most $hQ^{5.13}$ has the following property. Except for a
set of abscissas of length at most $10^{-5}$, the vertical
section of radius $d_*$ around the rank line has a positive length
outside the bad set. We count a section as bad when its intersection
with the bad set has full length $2d_*$, a measurable test.

To verify this, fix $x_0$ and apply Lemma~\ref{T2-lem:max} in
$(x,u)$ at radius $2d_*$. The relevant center ranks are in
an interval of length at most one for each label. If the
property fails at $u_0$, then at every rank within $d_*/2$
of $u_0$ the maximal average at radius $2d_*$ is at least
$10^{-5}/2$. Let $E_j^{\rm high}(x_0)$ be the set of ranks in the enlarged interval
where this lower bound holds. It has length $O(b_j\log T)$.
To avoid a measurability issue with the quantifier over slopes,
exclude all $u_0$ for which
\[
 |E_j^{\rm high}(x_0)\cap [u_0-d_*/2,u_0+d_*/2]|=d_*.
\]
This measurable condition includes every failure. To pull it back
to heights, restrict to centers satisfying \eqref{T2-eq:density}.
Around each excluded $y_0$ take the interval of radius $d_*/4$.
By the Lipschitz bound its rank image is contained in $E_j^{\rm high}(x_0)$ up to
a set of length zero, and its
rank mass is at least $d_jd_*/5$ by \eqref{T2-eq:density}. Select
disjoint intervals whose triples cover the excluded centers.
Their rank images have disjoint interiors since the map is
increasing. The length lost in heights is therefore
$O(Q^{5.12} b_j\log T)$ for label $j$. Summing first over labels
of a given width and then over the $O(\log T)$ widths bounds
the entire loss by
\[
          O\big(Q^{5.12} (Q^{-5.13}+Q^{-10})(\log T)^2\big)=o(1).
\]
Integrate in $x_0$ to obtain the assertion.

\begin{lemma}\label{T2-lem:drift}
For typical selected centers and the label in Lemma~\ref{T2-lem:group},
there is an interval of slopes $\alpha$ of length at least
$\delta$ in $[-A,A]$ such that every path through the sampled
heights \eqref{T2-eq:lineU} receives a discount at least $h Q^{-5.14}$
in local units. The same interval works for every
$|u-V_j(x_0,y_0)|\le\delta$.
\end{lemma}
\begin{proof}
Write $u_0=V_j(x_0,y_0)$ and $y_s(x)=y_0+(x-x_0)s$.
On all but $o(1)$ length of the abscissas within $.23$ of $x_0$
the physical line density estimate after \eqref{T2-eq:density}
applies at $y_s(x)$. At such abscissas every rank
within $2A$ of $u_0$ has inverse within $hQ^{10}$ of $y_s(x)$.
Indeed the cumulative displacement to either side at this
height distance is at least $d_j hQ^{10}/2$, whereas
\eqref{T2-eq:flux} gives error $o(A)$. All these heights
are in the interior of the square. The same reasoning works
at the nearest child column, with errors $O(1/M)$ by
\eqref{T2-eq:Ulip}. Choose two such columns at offsets in
$[-.222,-.218]$ and $[.218,.222]$. They enclose the markers
and give the required net slope at most two, uniformly for
$|\alpha|\le A$ and $|u-u_0|\le\delta$.

For any fixed $\alpha\in[-A,A]$, in each of the twelve marker
ranges take a good abscissa as above where the rank section of
radius $d_*$ about $u_0+\alpha(x-x_0)$ contains a point outside
the bad set. The preceding bound puts the whole section in the
interior range of the square. Its good point therefore has
an inverse height $y$ with an available representative, and
\eqref{T2-eq:density} holds at $(x,y)$. At heights $y\pm\lambda/10$
the rank differs from the rank at $y$ in the appropriate
direction by at least $d_j\lambda/20$. This is much larger than
\[
          d_*+4\delta+O(1/M).
\]
Thus the chosen representative is within $\lambda/2$ of the
sampled point at the nearest child column even if the starting
rank changes from $u_0$ by $\delta$ and the slope changes by
$2\delta$. Here we used \eqref{T2-eq:Ulip}, the cell diameter,
and the distance to the nearest column. The same robustness
holds for the center representative using \eqref{T2-eq:density}
at the center.

Now take one good straight slope $s_-$ and one $s_+$ of
opposite signs in the interval of Lemma~\ref{T2-lem:mass}.
The subscripts denote the two comparison signs.
For either slope choose an abscissa $x$ with
$x-x_0\in[.0895,.0905]$ where the physical line has the
density estimate and a primary representative within $T^{-20}$
of its point. Put
\[
     \alpha_\pm=
     \frac{V_j(x,y_0+(x-x_0)s_\pm)-u_0}{x-x_0}.
\]
Choose the abscissa to satisfy the density estimate also on the
midpoint line. This loses only $o(1)$ length. The two heights differ
by at most $h Q^{2.02}$. By \eqref{T2-eq:density} along the midpoint
line, the cumulative difference is at most
$C d_j h Q^{2.02}+O(T^{-19})$, using Lipschitz continuity for
differences below $T^{-19}$. This is $o(A)$, as is the error
in \eqref{T2-eq:flux}. The denominator is bounded away from zero,
so $|\alpha_\pm|\le A/2$. At this parameter we can use that primary
representative for the $.09$ marker with the same robustness, by
the density estimate there. Together with the center it prescribes
the good straight line's sign.

Subdivide the segment between $\alpha_-$ and $\alpha_+$ into
steps of length at most $\delta/2$, allowing two coincident
endpoints. At each parameter choose the robust markers just
constructed, using the prescribed ones at the two ends. If any
sequence gives a certificate we are done on an interval of
length $\delta$ around its parameter. Otherwise the two end
signs are different. Two neighboring sequences then have
different signs. Use a pair of negative-offset interior markers
from the first sequence and a pair of positive-offset interior
markers from the second. With additional outer markers these force a
certificate by the sign test. Both sequences are available
throughout an interval of length $\delta$ and throughout the
claimed range of center ranks. The enclosing columns stay
valid, proving the lemma.
\end{proof}

\subsection{A path distribution that maintains the drift}
\label{T2-sec:distribution}
We describe the construction in original units. In one top
strip $K$ and at one bin width $l$, keep the masses of all
labels. At every bottom boundary column the height marginal for
label $j$ will still be $\dd V_j(x,\cdot)$, a measure of mass $l$.
A convenient representation is to let its rank run in $[0,l]$
with Lebesgue measure and take its height by the generalized
inverse. If ranks are constant over time, this gives increasing
couplings at every step.

\hd{Stopping squares}
Choose one $\theta$ uniformly from $\Theta$ for the entire block.
In this construction $A=h Q^{5.13}\theta$ and
$\delta=hQ^{-5.16}\theta$ are fixed, regardless of the squares
encountered. We use a local test only when the chosen $\theta$
is its designated threshold.

For each label $j$ separately start at the top squares of $K$,
using the entire vertical line. Subdivide each square along
the successive levels of the block down to the last tested
level, stopping at the first square $S$ with $d_j(S)\ge\theta$
on each branch. Write $a_S$ for its side and $I_S$ for its
horizontal interval. A branch that never reaches $\theta$
contributes no stopping square. For fixed $j$ the stopping
squares have disjoint interiors. Only finitely many are relevant
for a given bin since the original paths have bounded speed.
Summing over top strips, labels of this width, and stopping
squares in one vertical period gives
\begin{equation}\label{T2-eq:stops}
       \theta\sum_{K,j,S} a_S^2
       \ \le\ \sum_{K,j,S}\int_S p_j\ \le\ H .
\end{equation}
Indeed, take the representatives with $S$ in $[0,H)$ vertically,
using simultaneous translation of the square and bin. All the
sides divide $H$, and at each width $\sum_jp_j=1$ almost everywhere.

\hd{One motion on all levels}
For $S=I_S\times[ka,(k+1)a]$ with $a=a_S$ and $x_1=\min I_S$ put
\begin{equation}\label{T2-eq:active}
 J_S=[V_j(x_1,(k-20)a),V_j(x_1,(k+21)a)] .
\end{equation}
The speed bound on the original paths brackets $V_j(x,y)$
inside $J_S$ throughout $S$, also when the preceding bottom
column is used. For each label, process the rectangles
$I_S\times J_S$ in order of nonincreasing $a_S$, breaking ties
by horizontal position and then increasing $k$. Whenever an
earlier rectangle overlaps $I_S$ in positive horizontal length,
its horizontal interval contains $I_S$, by dyadic nesting.
Remove from $J_S$ all parts already claimed by these rectangles.
For each remaining component $J$ of positive length declare
$I_S\times J$ active. Intervals may share endpoints, which
have zero rank measure. All operations commute with translation
of the original heights and bins by $H$.

The active rectangles for a label have disjoint interiors in
the plane of abscissa and rank. Every endpoint of a component
$J$ is an original endpoint of some $J_{S'}$ with
$I_{S'}\supseteq I_S$, including possibly $S'=S$. Indeed,
the set claimed earlier over $I_S$ is the union of the original
rank intervals of earlier rectangles covering $I_S$.
In particular, splitting a rectangle creates no new endpoint
values that need to be estimated.

At the left of an active rectangle, the initial velocity for a rank
in $J$ is drawn independently of the past, uniformly from $[-A,A]$. The rank moves with this velocity until it reaches an endpoint
of $J$, where the velocity changes sign. These reflections continue
as needed up to the right endpoint of $I_S$.
Keep the rank fixed elsewhere. At a common abscissa first finish
ending motions and then start new ones. No continuing motion
is restarted. A continuing component and a new component
have disjoint rank interiors. We may ignore null sets of ranks
at the finitely many event times for each label.

Initially ranks carry Lebesgue measure on $[0,l]$. On each new
component the joint measure is $\dd u\,\dd\alpha/(2A)$.
Conditional on a nonzero speed magnitude, uniform position and
fair sign unfold into uniform position on a circle of circumference
$2|J|$. Translation and folding preserve their law. Hence the joint
measure on every continuing component is preserved and the remaining
ranks carry Lebesgue measure. Induction over the ordered horizontal
endpoints gives the claimed marginals at every abscissa. The
displacement during any bottom step of width $d$ is at most $Ad$,
since all the horizontal endpoints are bottom boundaries.

\hd{Length of the intervals on which the drift is applied}
Take a tested $B$ of side $r$ with horizontal interval $I$, and
a selected label with the designated $\theta$. Since $d_j(B)\ge
\theta$, a stopping square $S$ contains $B$. For a central point
$(x_0,y_0)$ in original units, its rank $u_0=V_j(x_0,y_0)$
belongs to $J_S$. The first rectangle claiming $(x_0,u_0)$
therefore has horizontal interval containing $I$. We need free
motion only on $I$, even if that rectangle extends further.

For this tested level exclude centers within $3Ar$ in rank of
either endpoint of any $J_{S'}$ with $I_{S'}\supseteq I$ for
their label. We bound the exclusion simultaneously for all
eligible labels, restricting to centers satisfying
\eqref{T2-eq:density} and $d_j(B)\ge Q^{-5.12}$.
Fix one such endpoint $u$ and an abscissa $x\in I_{S'}$.
Around each offending height take an interval of radius $Ar$.
It stays in its tested square by centrality. Its rank image
has length at least $Q^{-5.12}Ar$ by \eqref{T2-eq:density}
after rescaling, since $A\ge h\gg T^{-24}$ and
$Q^{-7}=o(Q^{-5.12})$. All images are in $[u-4Ar,u+4Ar]$
by the Lipschitz bound. Select disjoint intervals whose triples
cover the offending heights. Their images have disjoint interiors
by monotonicity, so the excluded height length is $O(Q^{5.12}Ar)$.
This bound holds over the whole real height line. Thus it also
bounds the sum for all translates of a fixed bin and endpoint
when centers are restricted to one period, by translating the
integration domain back.

Integrating in $x$ and summing the two endpoints per stopping
square, the lost area at this level, for a fixed width and
threshold, is at most
\[
 C Q^{5.12} A\sum_{K,j,S':\,a_{S'}\ge r} r a_{S'}
 \ \le\ C H Q^{5.12}A/\theta
 \ =\ C H hQ^{10.25}
\]
by \eqref{T2-eq:stops}. This is $o(1)$ even summed over the
$O((\log T)^2)$ choices and both orientations. We use this as
an area bound averaged over tested levels. For every remaining
center, $|u-u_0|\le\delta r$ and $|\alpha|\le A$ allow free
motion on $I$ since $\delta r+Ar<3Ar$. Reflections outside
$I$ do not affect the argument, as the joint law at $x_0$
is the product law on the active component.

\hd{Total discounts}
Let $\Gamma_I$ be the largest discount at a tested $I$ certified
using the prescribed child boundary samples only. We require
the visits and both enclosing points at these columns, as in
Lemma~\ref{T2-lem:drift}. Set it to zero if there is none.
For any path through the prescribed samples its discount is
at least $\Gamma_I$. Use total mass over a period, and sum
over the top strips at each level. We choose the coordinate
system uniformly from the two possibilities and the width
index uniformly from its $O(\log T)$ choices, independently of
the threshold. All three choices are made once per block.
We use only expectations.

We spell out the measure conversion in the lower bound.
Fix $x_0$ in the central range in a tested square and one label
in the chosen orientation. Let $S_j$ be the set of selected
$y_0$ for this label where the above conclusions apply.
In local units, the $(u,\alpha)$-area forcing a discount in
the square is at least
\begin{equation}\label{T2-eq:areaU}
                       c Q^{-5.12}|S_j|\delta .
\end{equation}
Indeed take disjoint intervals of radius $\delta/2$ about
selected heights with triples covering $S_j$. By
\eqref{T2-eq:density} their rank images have length at least
$d_j\delta/2$ each, have disjoint interiors, and lie within
$\delta$ of the respective center ranks by the Lipschitz
bound. Apply Lemma~\ref{T2-lem:drift} on each image. We may use
outer length in this covering argument. For each label take
all eligible heights in the good section. Their outer lengths sum
to at least the length of that section, by subadditivity, so no
measurable selection of the two bracketing paths is required.
The test for receiving a discount on the samples is measurable,
since it uses finitely many columns and representatives. This
argument avoids assuming a pointwise lower bound on the density.

For a fixed strip and fixed $x_0$, the rank images in this
argument for different vertical squares have disjoint interiors
within each label. Returning to original units multiplies
\eqref{T2-eq:areaU} by $r$, since rank scales as height and drift
is unchanged. Divide by $2A$ for the speed distribution, include
the probability $1/|\Theta|$ of the designated threshold, and multiply by $hQ^{-5.14}r$
for the discount. We may select the fundamental domain at the
real abscissa corresponding to $x_0$. Use the current rank but
evaluate the inverse for this label at the preceding bottom
boundary, consistently with the convention for $V_j$. After
summing over labels this auxiliary height has Lebesgue marginal.
Translating both path and bin by $H$ shifts that height by $H$.
Restricting it to $[0,H)$ therefore counts exactly one period.
All the rank images just counted correspond to heights in
$[0,1]$, up to the null set of flat-interval ranks. This argument
does not require the auxiliary height to be the linear
interpolation between neighboring samples.

Sum over squares and labels, average over the choices of width,
threshold and orientation, and integrate $x_0$ over its fixed
central range. The factor $1/|\Theta|$ above enters just once.
The left hand side, the integrated discount at that level, is
independent of which intermediate column was used to describe
the distribution. The resulting lower bound is
\[
 \frac{c}{(\log T)^2}\, hQ^{-5.14}\, Q^{-5.12}\frac{\delta}{A}
           \sum_B r^2 \,|\{\text{selected centers in }B\}|,
\]
where the areas inside the sum are in local units. All the
exceptions together have mean area $o(1)$, whereas the central
square has a fixed positive area. The same is true on average
within a typical block by Markov's inequality. Since
$\delta/A=Q^{-10.29}$, summing over tested levels in such a block
gives
\begin{equation}\label{T2-eq:lower}
       \E\sum_{I\text{ tested}}\int \Gamma_I
                             \ \ge\ D h Q^{-20.6}.
\end{equation}
The integral denotes the path mass in the corresponding top
strip, including the signed drift choices. The expectation
includes the other choices of the construction. Each level
uses the same path distribution within its top strip.

\subsection{Comparison of the total costs}
We prove the reverse estimate in a typical block. The following
observations include the cost of the changes of coupling.
All integrals in this section use one vertical period, and all
bounds include the sum over top strips. We fix coordinate system,
width index and threshold, and integrate the random drifts.

\hd{The original path measure}
For the path measure $\nu$ of the bottom product, define
\[
          \mathcal E=\sum_{i\text{ bottom}} C_i
                                      -C_K
\]
along a path in its top strip $K$, evaluating the kernels at
the respective endpoint pairs. We have
\begin{equation}\label{T2-eq:orig}
                 \sum_K\int\mathcal E\,\dd\nu
                                  \le C D h^2 Q^{2.006}.
\end{equation}
Indeed multiplying the integral in $K$ by $2P$ gives
\[
    \sum_i\int(C_i-B_i)\dd\ms_{B_i}
                        +\int(U_K-C_K)\dd\ms_{U_K}
\]
by Theorem~\ref{T2-th:reduction}. Apply Lemma~\ref{T2-lem:polar}
using $B_i\le C_i$ and $C_K\le U_K+2eL$. The bound is the block
area difference plus $O(e)$ after summing over $K$.
Use Lemma~\ref{T2-lem:avg}.

\hd{Increasing couplings and drift}
At any bottom step, within a label the increasing coupling of
its two height marginals minimizes the integral of $C_i$.
This follows first for equally weighted finite samples by
uncrossing inversions, then by approximation, since the cost is
continuous on the bounded ranges for that label. It also follows
directly from the cut formula, since increasing coupling minimizes
the disagreement of two threshold indicators. Thus constant
rank can only decrease the summed bottom costs relative to $\nu$.

Consider the active components from $S$ of side $a=a_S$.
At the left of $I_S$ the inverse on the interior of $J_S$ has
range of length at most $41a$. At any later bottom column of
$I_S$ each quantile moves by at most $11a$ from its initial
value by the speed bound on the original paths. Thus the essential
range on $J_S$ has length at most $64a$. For a bottom step of
width $d$ in $I_S$, compare the terminal inverse at the new rank
with that at the starting rank of this step. On a component
$J$ the absolute difference is bounded by the difference of
the terminal inverse at the two translates by $\pm Ad$, extending
by the interior one-sided limits at the ends of $J$.
Integrating over uniform ranks gives at most $2Ad$ times the
oscillation on $J$, by monotonicity. This estimate allows jumps.
Since the components inside $J_S$ have disjoint interiors, their
oscillations sum to at most the oscillation on $J_S$. The total
integrated change for this square and step is therefore at most
$128Ada$, regardless of the number of components.

The Lipschitz bound for $C_i$ and the sum of step widths give
a cost at most $C A a^2$ per stopping square. By
\eqref{T2-eq:stops} the total increase of bottom cost is at most
\begin{equation}\label{T2-eq:driftcost}
              C A H/\theta = C H h Q^{5.13}.
\end{equation}
We may count one representative per period by the square
instead of by the bin, since their simultaneous translation
preserves costs. Starting a new velocity preserves the rank and
carries no additional cost.

The initial and final height marginals for each label over the
entire top strip are unchanged. Its initial height is restricted
to an interval of length $l\le L h Q^{28.10}$. Replacing the
initial argument of $C_K$ by a fixed height in that bin in
both distributions shows that the top cost integral changes
by at most $2P l$ times the mass of the label. Summing contributes
at most $C h Q^{28.10}$. There are exactly $H/l$ labels per
period in a top strip, each of mass $l$, and the $L$'s sum
to one.

\hd{Deriving the contradiction}
Along every prescribed sequence of bottom heights,
\[
            \sum_{I\subseteq K\text{ tested}}\Gamma_I
                       \le \sum_{i\text{ bottom}}C_i-C_K+2eL .
\]
To see this, join the bottom heights by arbitrarily near
minimizers for $F_i$. The sampled certificates at tested levels
are still present together. The top infimum $F_K$ therefore
allows all these discounts in addition to the strict descendants
of the bottom strips. Now use \eqref{T2-eq:approx}.
Combining this inequality with \eqref{T2-eq:orig} and
\eqref{T2-eq:driftcost}, the integrated discounts are bounded by
\[
      C\left(Dh^2 Q^{2.006}
          + hQ^{5.13}
          + h Q^{28.10} + e\right)
                  =o(D h Q^{-20.6}).
\]
This holds on typical blocks for both coordinate systems and
uniformly in the label width and threshold. It contradicts
\eqref{T2-eq:lower}, completing the proof of
Theorem~\ref{grid:main}.

\subsection{Finding a violating set in polynomial time}\label{T2-sec:find}
The preceding argument uses continuous functions and probability
measures. Neither is required as input to a search algorithm.
We give an explicit way to turn the proof into a finite search.

\begin{corollary}\label{T2-cor:algorithm}
Given the order of the grid, a deterministic algorithm using a
polynomial number of bit operations in $N$ finds a set with the
ratio in Theorem~\ref{grid:main}, for all sufficiently large $T$.
\end{corollary}
\begin{proof}
First, for each integer resolution $0\le j\le T$, perform the
greedy scan of Lemma~\ref{T2-lem:rank}. If the number $k$ of first
vertices exceeds $10^4 R^2 4^j$, return these vertices. Their
ordered cost is at least $(k-1)2^{-j}$ and their optimum is at
most $10\sqrt k$ by the strip construction, so this suffices.

Suppose all these scans pass. The proof of
Lemma~\ref{T2-lem:rank} only needs the resulting bounds on $k$.
The only other use of the assumed ratio is to prove
Lemma~\ref{T2-lem:budget}. If its conclusion held for both
coordinates with the representative selection in
Lemma~\ref{T2-lem:rank}, the argument from the Monge kernels through
the final comparison would give a contradiction. Consequently,
for some choice of axes, levels, and representatives, there is
a path or subpath with a list of certificates of total discount
$\mathcal D>0$ and length $V<10\mathcal D$. We need only its
portion between the first and last visits to the four-point
witnesses. Here we use the rule in Section~\ref{T2-sec:discount}
that the visits take place at distinct interior child columns
of their respective intervals. At a given level they are in
disjoint open strips for different certificates. Across levels,
a child boundary of an interval cannot be an interior child
boundary at a finer selected level. Thus \emph{each visit has
a distinct abscissa}, even if vertical steps were used.

\hd{Finite certificates}
Try both choices of axes and all $q$ residue classes. For one
class take all its levels in $[T/4,T/2]$, including any that
were discarded in the proof. At any one interval of width $r$
allow the choice of at most one quadruple. Use any four original
vertices in a single corresponding square. Require the horizontal
straddling test and the rank gap at least $r^2 T^{-400}$ between
consecutive ranks of the four. For a certificate of type 1 or type 2, the span of
the four ranks must be at most $r^2 4^{2\lceil K\rceil}$ for
$K=Z$ or $Q^{5.14}$, respectively. Give them the corresponding
discount $hr$ or $hQ^{-5.14}r$, rounded down to a power of two.
Assign the four vertices to any four distinct interior child
columns of their interval. This list of choices contains all the
witnesses above. Shared order intervals between different
quadruples and the enclosing heights are unnecessary in the search.

Let $\mathcal D'$ be the sum of rounded discounts for a choice,
and $S$ the union of its vertices. The crossing count from
Lemma~\ref{T2-lem:budget}, prior to applying any ratio hypothesis,
gives for every such choice
\begin{equation}\label{T2-eq:querycount}
              \mathcal D'\le C hZ P_\prec(S).
\end{equation}
It only uses one quadruple per interval, the rank bounds, and
the straddled interval of width $\eta r$. The rounding and
the ceilings cost at most a constant factor.

\hd{The objective}
Take the common finest lattice of columns, including the children
of the last level, and guess an interval $[a,b]$ of lattice
columns containing all assigned columns. Assign to every lattice
column $x$ a height $y_x$ from the $m$ vertex heights. At a column
assigned to a vertex $v$ require $y_x=v_y$. Define
\[
  W'=(b-a)+\sum_{x,x'\ {\rm consecutive\ in}\ [a,b]}|y_x-y_{x'}|
                         +2\sum_{(v,x)\ {\rm assigned}} |v_x-x| .
\]
Following this path with horizontal excursions shows $P^*(S)\le W'$.
We maximize $\mathcal D'-W'/100$.

This maximum is positive. For the path contradicting the budget
use the first and last visit columns for $a,b$ and assign the
actual vertex heights there and at all intermediate visits.
Use constant heights between successive visits, with a jump at
the next visit. The sum of horizontal span and vertical variation
for the actual visit points is at most $\sqrt2 V$. To project
the heights in different copies back to $[0,1]$ one can use the
$1$-Lipschitz function that sends $y+4j$ to $y$ for
$0\le y\le1$ and interpolates linearly across the gaps. Replacing
the projected visit heights by vertex heights then adds at most
$8\lambda U$ to the variation, where $U$ is the sum of the
certified widths. The horizontal excursions cost at most another
$8\lambda U$. Since $\lambda U\le Q^{-0.01}\mathcal D$ and
$\mathcal D'\ge\mathcal D/2$ for this choice, we have
$W'<100\mathcal D'$.

\hd{Dynamic programming}
For each interval keep a table indexed by its two boundary
heights. Store the maximum objective inside it, counting the
horizontal span separately as a fixed constant for the guess.
At a finest lattice step charge the vertical variation divided
by $100$ if the step is inside the guessed interval. At a parent
enumerate its quadruple, type, and four column assignments, or
the empty choice. Reject any assignment outside the guessed
interval or violating a prescribed height. The chosen quadruple
specifies only four internal boundary heights. Add its reward
less its excursion cost divided by $100$ and combine child tables
from left to right, maximizing over each common height with these
four restrictions. The same combination joins the coarsest
intervals without any additional quadruple. This gives the exact
maximum by induction. Storing choices recovers the vertices.

The lattice has at most $2^{T/2+q}+1$ columns, $M\le2 T^{1000}$,
and there are at most $2N^4M^4+1$ choices at a parent. These
are polynomial in $N$. The powers to be rounded have fixed
rational exponents, so integer comparisons suffice. All stored
objective values have polynomial bit lengths. Empty level
lists can be skipped. Finally any positive solution has
\[
        P_\prec(S)/P^*(S)\ \ge\ c/(hZ)
                         = c Q^{51.0005}>R
\]
for all large $T$, by \eqref{T2-eq:querycount}.
\end{proof}

\subsection{Choice of parameters for the grid lower bound}\label{sec:gridpowers}
We record the margins because the proof needs all its estimates at
the same exponents. Throughout this calculation $T=Q^{100}$,
$R=Q^{51}$, $h=Q^{-51.001}$ and $Z=Q^{0.0005}$. Every fixed power of
$\log T$ is absorbed by any fixed positive power of $Q$ or of $Z$.

\hd{Ranks and costs}
The mean mass of deficient bins for offset parameter $K$ is
$O((\log T)^2/K)$. For $K=Z,Q^{5.14}$ these bounds are respectively
$o(Z^{-1/4})$ and $o(Q^{-5.13})$. In the two crossing counts, multiplication
by the discount and by $R$ costs $hRZ=Z^{-1}$ and
$hRQ^{-5.14}Q^{5.14}=Z^{-2}$. The ratio of the detour allowance to the
smaller discount is $Q^{-0.01}$.
The quantity $h^2Q^{2.006}=Q^{0.004}/T$ dominates the mean losses
even with logarithmic factors, and $D h Q^{2.006}\le Q^{-0.045}$.
The bad slope length threshold $hQ^{2.012}$ is smaller than
$v=hQ^{2.02}$, while the loss tests multiply both by $h$ and
thus dominate $(\log T)/T$.

\hd{From area to path mass}
The profile cutoff uses $2.02+1.006<3.04$.
For the enlarged rectangles $W=hQ^{5.10}$, the exponent of the
profile contribution relative to $h$ is
$2.02+(1.006-5.10)/2=-0.027$. The integrated squared error divided
by the rectangle mass has exponent $2.006-5.10=-3.094$.
This leaves room for the local profile exponent $3.065$ in
Lemma~\ref{T2-lem:transfer}. After accounting for adaptive choices of
the center the total relative loss from excluding paths is bounded by
a constant times
\[
 Q^{5.10}\left[Q^{2.002}\log T
       (Q^{-10.22}+Q^{48.95-56.16})+Q^{-10}\right]=o(1),
\]
since the three exponents are $-3.118,-0.108,-4.90$.
The range of starting heights is shorter than the largest bin
width since $28.08<28.10$. It may straddle a bin boundary, which
is why we used a dyadic decomposition. At the center, mass of
order $h/\log T$ in an
interval of length $O(hQ^{5.11})$ implies density at least
$Q^{-5.12}$ by \eqref{T2-eq:density}.

\hd{Density and drift}
The mean entropy-based bound on the $\ell_1$ change at one width
has exponent $-48.95/2$ up to logarithms. This suffices for the
threshold $Q^{-18}$ even summed over the widths.
The loss from changing coordinates in the marker test is
$O(Q^{5.12}(Q^{-5.13}+Q^{-10})(\log T)^2)=o(1)$.
For the designated $\theta$ we have $d_j/2<\theta\le d_j$, so
$A=hQ^{5.13}\theta$ dominates both $h$ and $d_j h Q^{5.11}$.
The tolerance $\delta=hQ^{-5.16}\theta$ is much larger than
$T^{-19}$ and is $o(d_j\lambda)$.
The three factors in the expected discount, after removing $h$,
are $Q^{-5.14},Q^{-5.12}$ and $\delta/A=Q^{-10.29}$.
Their product $Q^{-20.55}$ absorbs the $O((\log T)^2)$ loss in
the choice of width and threshold. The resulting block gain is at least
$DhQ^{-20.6}\asymp hQ^{28.35}$. The three cost bounds divided
by $h$ are at most constant multiples of
\[
        Q^{-0.045},\qquad Q^{5.13},
             \qquad Q^{28.10}.
\]
All are $o(Q^{28.35})$. The rounding error is smaller still.
The block lengths are $o(T/\log T)$ and only $O(1)$ levels per
complete block are omitted in the gain estimate.

\begin{corollary}[One order of the square]\label{cor:unit}
For every order on the unit square and every sufficiently large integer
$k$ there is a set of exactly $k$ points whose ratio is
$\Omega((\log k)^{0.51})$, for the path and closed-tour conventions.
\end{corollary}
\begin{proof}
Take the largest $T$ with $4^T\le k$ and restrict the order to the
mesh in Theorem~\ref{grid:main}. Its witness has at most $k$ points,
and $T=\Theta(\log k)$ by maximality. For a cyclic order, first cut
it at any position. Closing the restricted order cannot reduce its
length, while closing the optimum costs at most a factor of two.
If necessary add distinct points arbitrarily close to a witness
point to reach size $k$. Restriction and the triangle inequality
show that the ordered cost cannot decrease. The optimum grows by
at most twice the sum of the added distances to the witness point,
by taking a detour for each and shortcutting. Choose these distances
so the total increase is at most the original optimum.
\end{proof}

\section{A rotating order for square grids}\label{sec:gridupper}
\subsection{Statement and approach}
Write $X_m=\{0,1,\ldots,m-1\}^2/m$ and $N=m^2$. For a linear order $\prec$ of
$X_m$ and $S=\{x_1\prec\cdots\prec x_k\}$, let
$P_\prec(S)=\sum_{i<k}|x_{i+1}-x_i|$, with $|\cdot|$ the Euclidean
norm. Write $P^*(S)$ for the minimum over orders of $S$.
The tour version adds the edge from $x_k$ back to $x_1$. Both costs
are zero for a query of size at most one.

\begin{theorem}\label{rotate:main}
For $m\ge 2$ let $T=\lceil\log_2(10m)\rceil$. There is an explicitly
computable order $\prec_m$ such that for every $S\subseteq X_m$,
\[
 P_{\prec_m}(S)\ \le\ C T^{2/3} P^*(S).
\]
The same conclusion, with an absolute change of constant, holds
for tours and for shortest-path distances in the square grid graph.
\end{theorem}
The cost of closing a path is at most its length, and
$|x|\le\|x\|_1\le\sqrt2|x|$, so it suffices to prove the displayed
estimate. The bound is $o(\log N/\log\log N)$, improving the grid
upper bound of Christodoulou and Sgouritsa~\cite{CS}. In particular,
a matching lower bound of order $\log N/\log\log N$ for general
planar graphs would require other examples than the full square
grids. Our order depends on $m$. The theorem does not provide a
single order of the plane with this guarantee in the size of a query.

\hd{Idea of the proof}
On a straight line, sorting by a nonconstant projection orders the
points along the line or in reverse. The quantitative estimate
deteriorates when the projection direction is nearly perpendicular
to the line. We rotate the projection direction
to limit the number of exceptional scales. A second nearby projection
keeps the ordered pieces local. We first bound the number of pieces
that can meet a thin strip. For a query we fit lines to an optimal
path at all locations and scales. At most scales the net displacement
along a fitted line accounts for the cost of joining the pieces.
The error in this accounting is quadratic in the angular error.
Jones's theorem controls this sum of squares. For the scales where
the fitted line is nearly perpendicular to the projection direction,
we use average velocities to bound the length of the corresponding
portions of the curve.

Throughout the proof $C$ denotes absolute constants that may increase
from one occurrence to the next. We use $A\lesssim B$ for $A\le CB$.

\subsection{A lexicographic order}
Let $p\ge100$ be an integer to be chosen later. At level $t=0,\ldots,T$ set $R_t=2^{-t}$.
Starting at $(p,-p)$, walk counterclockwise around the boundary
of $[-p,p]^2$ in unit lattice steps, repeating with period $8p$.
Write $v_t$ for the point after $t$ steps and $e_t$ for the next
unit step. Set
\[
 n_t=v_t/|v_t|,\qquad a_t^+=v_t+e_t,\qquad a_t^-=v_t-e_t.
\]
Then $|n_{t+1}-n_t|\le 2/p$. In any interval of at most $8p$
consecutive levels, an arc of angular length $h$ contains at most
$C(1+ph)$ of the $n_t$. Indeed the angular speed on a side at
coordinate $s$ is $p/(p^2+s^2)\ge1/(2p)$.

Assign $x$ the string of pairs
\[
 \left(\left\lfloor\frac{a_t^+\cdot x}{R_t}+\frac12\right\rfloor,
       \left\lfloor\frac{a_t^-\cdot x}{R_t}+\frac12\right\rfloor\right)
                   \qquad (t=0,\ldots,T)
\]
and sort the strings lexicographically, including within each pair.
A node at depth $t$ is a class with the same string through level $t$.
It consists of contiguous vertices in the order.

\begin{lemma}\label{T3-lem:node}
A depth-$t$ node has diameter at most $3R_t$ and has $O(1)$
children. If $x,y$ belong to distinct children and $x\prec_m y$,
then
\begin{equation}\label{T3-eq:forward}
              n_t\cdot(y-x)\ge -3|y-x|/p .
\end{equation}
\end{lemma}
\begin{proof}
For a difference $d$ in the node we have
$|a_t^\pm\cdot d|\le R_t$, so $|e_t\cdot d|,|v_t\cdot d|\le R_t$.
The coordinate perpendicular to $e_t$ has magnitude at most
$(1+1/p)R_t$ because the corresponding coordinate of $v_t$ is
$\pm p$. Each $a_{t+1}^\pm$ differs from $v_t$ by at most two,
so its projection ranges over an interval of length at most $7R_t$.
This gives the child bound. At the first differing entry of the next
pair the projection of $y-x$ is positive, giving~\eqref{T3-eq:forward}.
\end{proof}
At depth $T$ every node is a singleton. For the chosen $p$ below,
the construction uses $O(T)$ integers of $O(\log m)$ bits per point
and ordinary sorting, giving polynomial time.

\begin{procedure}{alg:grid}{Constructing the grid order of Theorem~\ref{rotate:main}}
\item Take $p=\max\{100,\lceil T^{1/3}\rceil\}$. Trace the square
boundary for $T+1$ steps as above, retaining the current position and
next step at every level.
\item For each grid site append its two rounded projections to its
key, in the order $+$ then $-$, from coarse to fine.
\item Sort lexicographically by the resulting integer keys and return
that order, with the last site followed by the first for closed tours.
\end{procedure}

\subsection{Counting the cuts that can affect a query}
We use auxiliary axis-parallel dyadic squares of side $R_t$.
Assign boundary points by the half-open convention. For intersections
and dilations we may use the closures. The cutting lines at depth
$j\le t$ are
\[
         a_j^\pm\cdot x=(2k+1)2^{-j-1},\quad k\in\mathbb Z .
\]
Let $K$ be a nonempty compact convex subset of a square $Q$ of side
$R_t$, contained in a strip of half-width $\beta R_t$ about a
line of unit direction $u$. Put
\[
 B=1+p(|n_t\cdot u|+\beta),\qquad
 U=1+\max |a_j^\pm\cdot u|,
\]
where the maximum runs over cuts meeting $K$ and is zero for the
empty family. Write $L(z)=1+\log(2+z)$. We call $t-j$ the lag
of a cut at level $j$ relative to level $t$.

\begin{lemma}\label{T3-lem:old}
For $Z\ge2$, the number of cuts meeting $K$ with
$|a_j^\pm\cdot u|\le Z$ and
$t-j\ge\lceil 10\log_2(10+Z+p\beta)\rceil$
is at most $C L(Z)$.
\end{lemma}
\begin{proof}
Set $H=\lceil10\log_2 p\rceil$. Among the levels with $j\le t-H$
there cannot be three pairwise $H$-separated levels with cuts
meeting $Q$. Indeed, for three such cuts, write the normals and
right sides as $b_i,c_i$. The integer vectors have a nonzero integer
dependence $\sum_i d_i b_i=0$ with $|d_i|\le8p^2$, by using the signed
minors in rank two and a nonzero coordinate of a parallel pair in
rank one. Evaluate at one point of $Q$ with error at most $4pR_t$
per line. This gives $|\sum_i d_i c_i|\le96p^3 R_t$.
If $j_*$ is the last level with nonzero coefficient, multiplication
by $2^{j_*+1}$ makes every earlier term divisible by $2^H$ but the
last term is an odd integer times a nonzero coefficient of modulus
below $2^H$. Thus
$|\sum_i d_i c_i|\ge2^{-j_*-1}\ge2^{H-1}R_t$, impossible.

Greedily starting intervals at the first uncovered hit therefore
covers these old levels by two intervals of $H$ consecutive levels.
Include the more recent levels in one more such interval. Split
each interval by sign and by the side traversed by $v_j$. There
are constantly many groups, since $H<p$. Inside one group the
normal is affine in $j$, and the levels with $|a_j^\pm\cdot u|\le Z$
span at most $C Z$ indices. To check the latter, if $Z\ge p/4$
use $H<p$. Otherwise the component of $u$ along the side must have
absolute value at least $1/3$, since the perpendicular coordinate
of the normal is $p$ in absolute value and its other coordinate
is at most $p+1$ in absolute value. The slope of $a_j^\pm\cdot u$
therefore has absolute value at least $1/3$.

For three levels $j_1<j_2<j_3$ in such a group use the dependence
\[
                   (j_3-j_2,\ j_1-j_3,\ j_2-j_1).
\]
All coefficients have modulus at most $10Z$. Evaluating at a
point of $K$ now has error at most $6(Z+p\beta)R_t$ per cut by
the strip condition. Three levels separated by
$\lceil\log_2(20Z)\rceil$ would give, by the same divisibility
argument,
\[
      2^{t-j_3-1}R_t\le|\textstyle\sum_i d_i c_i|
                     \le180Z(Z+p\beta)R_t .
\]
The required minimum lag rules this out. Thus only $O(L(Z))$
levels are possible and each has at most one cut per sign by
the same projection range bound.
\end{proof}

\begin{lemma}\label{T3-lem:strip}
The number of different prefixes through level $t$ on $K$ is at most
\[
                 C B\,L(B+U)^2 .
\]
Without the strip assumption the number in $Q$ is $O(p^2)$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{T3-lem:old} with $Z=2+B+U$. At most $O(L(B+U))$
cuts are left beyond the corresponding lag. At each more recent
lag $l=t-j$ at most $C(1+2^{-l}(B+l))$ cuts meet $K$ since
the normals differ from $v_t$ by at most $l+1$. Thus the recent
family has $O(B+L(B+U))$ lines.

Counting all pairs of recent lines would lose a power of $B$.
On a given recent cut inside $Q$ the projection on another recent
normal has range at most $C R_t L(B+U)$, by subtracting the two
normals. For each lag $l'$ and sign, at most
$C(1+2^{-l'}L(B+U))$ nonparallel cuts of that type intersect
the given cut inside $Q$. This sums to $O(L(B+U))$ per line.
The older lines have only $O(L(B+U))$ members in total. Thus the
number of pairs intersecting in $Q$, plus the number of lines
and one, is $O(B L(B+U)^2)$. Coincident lines can be identified
for this count. Inserting the lines one at a time gives the same
bound on faces of all dimensions in $Q$. Each prefix is constant
on a relatively open face, including faces on cutting lines.
Lines missing $K$ cannot separate its points.

For the unrestricted estimate take $\beta=2$, whence there are
$O(p)$ lines by the line count above. This proves both claims.
\end{proof}

\subsection{Geometry of a query}
Let $S$ have at least two points, diameter $D$ and optimal path
length $W$. Join its vertices in optimal order by a unit-speed
polygonal curve $\gamma:[0,W]\to\R^2$ with image $\Gamma$.
Take $t_0$ to be the first level with $R_{t_0}\le D$.
Since $D\le\sqrt2$, we have $D/2\le R_{t_0}\le D$.
At each level $t_0\le t\le T$ consider the dyadic squares $Q$
of side $R_t$ meeting $S$. There are $O(W/R_t)$ of them by covering
the curve by arcs of length at most $R_t$. In each such square
choose a best fitting line of direction $u_Q$ (a unit vector), where
\[
 \beta_Q=\frac1{R_t}\min_{L\text{ a line}}\ 
            \max_{y\in\Gamma\cap 20Q}\dist(y,L),
       \qquad \alpha_Q=|n_t\cdot u_Q|.
\]
Here $20Q$ is the concentric closed square with side $20R_t$.
We use the necessary half of Jones's planar traveling salesman
theorem~\cite{Jones}, in the form given by Schul~\cite[Eq.~(1.2)]{Schul}. It states, up to constant changes of scale,
\begin{equation}\label{T3-eq:jones}
                       \sum_Q R_t\beta_Q^2\lesssim W .
\end{equation}
Indeed for the dyadic ancestor $Q'$ of side $16R_t$,
$20Q\subseteq 3Q'$. The normalization changes by a constant and each
ancestor is used at most $16^2$ times. The Hausdorff length of the
image is at most $W$.

Call a node \emph{occupied} if it meets $S$.
Keep the occupied nodes at depths $t_0$ through $T$, with their
induced parent-child relations. These form a forest. Assign each
node $C$ at depth $t$ to the square $Q=Q(C)$ of an arbitrary one
of its queried vertices, called its anchor. All queried vertices of
the node are within $3R_t$ of the anchor by Lemma~\ref{T3-lem:node}.

For each $Q$ use $K_Q=\operatorname{conv}(S\cap Q)$ in
Lemma~\ref{T3-lem:strip} and write $B_Q,U_Q$ for its parameters.
The convex hull is in the strip given by $\beta_Q$. The number
$M_Q$ of nodes assigned to this square satisfies
\begin{equation}\label{T3-eq:mult}
                 M_Q\lesssim B_Q L(B_Q+U_Q)^2 .
\end{equation}
In particular there are $O(p^2)$ roots by the unrestricted bound
and the constant number of squares at depth $t_0$.

\begin{lemma}\label{T3-lem:align}
For each $b\ge1$,
\[
          \sum_{Q:\ B_Q\le b} R_t
             \lesssim \big(b(1+T/p)+\sqrt{pT}\big) W .
\]
\end{lemma}
\begin{proof}
Let $f=\gamma'$ on $[0,W]$, extended by zero elsewhere.
Write $w_t$ for its averages on the dyadic intervals of length
$R_t/16$ on the real line. These functions have norm at most one
pointwise.

For a square counted on the left start at a parameter representing a queried
point $y\in Q$ and follow the curve in one of the two parameter
directions until it first reaches distance $R_t/4$ from $y$.
Such a direction exists since some point is at distance at least
$D/2$ from $y$. This arc stays in $20Q$. Keep the whole dyadic
intervals of length $R_t/16$ inside its parameter interval.
The omitted ends have total length at most $R_t/8$, so
\[
           \sum_{I\ {\rm kept}} |I|\,|w_t(I)|\ge R_t/8.
\]
For every kept interval $I$, its displacement vector is $|I|w_t(I)$.
Its component perpendicular to the fitted line is at most
$2\beta_Q R_t$, so $|n_t\cdot w_t(I)|\le C_1 b/p$
by the bound on $\alpha_Q$. At fixed $t$, an interval can be
kept by only constantly many squares, since its image must be within
$R_t/4$ of each. It follows that the desired sum is at most a
constant times
\begin{equation}\label{T3-eq:alignedintegral}
 \int_0^W \sum_{t=t_0}^T |w_t(s)|
       {\bf1}_{\{|n_t\cdot w_t(s)|\le C_1 b/p\}}\,\dd s .
\end{equation}

Partition these levels into consecutive blocks of $8p$ levels,
with a possibly shorter last block. For a block $J=[a,d]$
put $w=w_a$ and $h_J=\max_{t\in J}|w_t-w|$.
At each $s$ the block contributes at most $C(b+p h_J)$ to the
integrand. If $|w|\le2h_J$ this follows by summing $3h_J$ per
term. Otherwise each contributing level satisfies
$|n_t\cdot w|\le C_1 b/p+h_J$. The angular counting estimate gives
at most $C(1+(b+p h_J)/|w|)$ such levels, each with weight at most
$3|w|/2$.

The dyadic maximal inequality and orthogonality give
\[
 \sum_J\int_{\R} h_J^2
       \le4\sum_{J=[a,d]}\|w_d-w_a\|_2^2
       \le4\|f\|_2^2=4W .
\]
For completeness, $w_t-w_a$ is the dyadic average of $w_d-w_a$
at level $t$ in the block. Taking the first interval on which its
norm exceeds $u$ gives
$u|\{h_J>u\}|\le\int_{\{h_J>u\}} |w_d-w_a|$.
Integration in $u$ followed by Cauchy--Schwarz proves the first
inequality. The second follows since $w_{t+1}-w_t$ averages to
zero on every interval at level $t$.
With $B_0$ blocks, Cauchy--Schwarz bounds~\eqref{T3-eq:alignedintegral}
by $C(b B_0+p\sqrt{B_0})W$. For $p\le T$ this gives the stated
bound. If $p>T$, counting all squares gives $O(TW)$, which also
suffices.
\end{proof}

\subsection{Cuts at coarser levels with large directional projections}
Fix a sufficiently large absolute constant $C_*$. Call $Q$
exceptional if $U_Q>C_*B_Q^{64}$. The particular powers here are
chosen to give summable geometric series.
\begin{lemma}\label{T3-lem:exc}
\[
 \sum_{Q\ {\rm exceptional}} M_Q R_t
            \lesssim \big(p^2+1+T/p+\sqrt{pT}\big)W.
\]
\end{lemma}
\begin{proof}
Group the exceptional squares by $Z\le U_Q<2Z$ for dyadic $Z$.
Then $Z\le4p$, $B_Q\lesssim Z^{1/64}$, and $M_Q\lesssim Z^{1/16}$
by \eqref{T3-eq:mult}. Choose a responsible cut, that is, one realizing
$U_Q$. Its normal $a=a_j^\pm$ satisfies $|a\cdot u_Q|\ge Z-1$.
Since $|a-v_t|\le t-j+1$ and $|v_t\cdot u_Q|\le2B_Q$, we have
$t-j\ge Z/2$ by the choice of $C_*$.

Put $k=\lceil(3/8)\log_2 Z\rceil$. For $t<t_0+k$, counting all
squares at each level gives a contribution at most
$Ck Z^{1/16}W$ for this group. Summing these initial contributions
over $Z\le4p$ costs $O(p^2 W)$.

For the other squares use the chain of dyadic ancestors from $Q$
to the square $Q'$ at level $t-k$, including both ends. If any
square $V$ on this chain has
\[
                 \beta_V> Z^{1/4}/(p(k+1)),
\]
charge to it. For an ancestor at distance $i$ the sum of side
lengths of all its level-$i$ descendants is $2^i$ times its own
side. Summing over $0\le i\le k$ and using \eqref{T3-eq:jones} gives
the bound
\[
       C Z^{1/16}\,2^k p^2(k+1)^2 Z^{-1/2}W
                     \lesssim Z^{-1/16}(k+1)^2p^2 W .
\]
This is summable over the dyadic groups.

On the remaining chains the fitted directions at the two ends
differ by at most $C Z^{1/4}/p$ in angle modulo $\pi$. Indeed
choose a queried vertex $z$ in $Q$. For two neighboring squares
on the chain of sides $r,2r$, both dilates contain the ball of
radius $r/4$ around $z$. The curve has a point at that distance
by connectedness and $D\ge r$. The direction from $z$ to that
point is within angle $C(\beta_{\rm small}+\beta_{\rm large})$
of both fits by perpendicular projection. Sum along the chain.
As $|n_{t-k}-n_t|\le2k/p$, this gives
\[
 B_{Q'}\lesssim Z^{1/4},\qquad
             Z/2\le |a\cdot u_{Q'}|\le 3Z .
\]

The responsible cut meets $K_{Q'}$ since $K_Q\subseteq K_{Q'}$.
Its lag relative to $Q'$ is at least $Z/2-k$. Thus
Lemma~\ref{T3-lem:old}, used with $3Z$ at $Q'$, gives only
$O(L(Z))$ possible responsible cuts. Here $Z/2-k$ exceeds the
required logarithmic lag for all the groups being considered,
by taking $C_*$ large. Each such line can be responsible for
only constantly many descendants at depth $t$. Its intersection
with the strip for $Q'$ has length at most
\[
       \frac{2\beta_{Q'}R_{t-k}|a|}{|a\cdot u_{Q'}|}
          \lesssim 2^k Z^{-3/4}R_t\lesssim R_t.
\]
This short segment meets $O(1)$ closed squares of side $R_t$.
Using the convex hull of the actual queried points in defining
$U_Q$ ensures that the hit is inside this strip.

Now sum over the ancestors $Q'$ by Lemma~\ref{T3-lem:align}. The
last contribution for the current $Z$ is at most
\[
 C Z^{1/16} L(Z) 2^{-k}
       \big(Z^{1/4}(1+T/p)+\sqrt{pT}\big) W .
\]
The largest power of $Z$ is $-1/16$. Summing proves the claim.
\end{proof}

For a nonexceptional square we have the uniform estimate
\begin{equation}\label{T3-eq:normult}
             M_Q\lesssim B_Q L(B_Q)^2\lesssim B_Q^{3/2}.
\end{equation}
First consider the nonexceptional squares with
$\beta_Q\ge\max(\alpha_Q,1/p)$. Each has multiplicity
$O(p^2\beta_Q^2)$, so the sum of $M_Q R_t$ over these squares
is $O(p^2W)$. For the remaining squares with $\alpha_Q\le 10/p$
use $B_Q\le21$, \eqref{T3-eq:normult}, and Lemma~\ref{T3-lem:align}
with constant threshold. Call all the squares still left
\emph{regular}. They satisfy $p\alpha_Q>10$, $\beta_Q<\alpha_Q$,
and \eqref{T3-eq:normult}. Assign to each node the classification of
its anchor square. We have proved
\begin{equation}\label{T3-eq:nonreg}
 \sum_{C\text{ nonregular}} R_{\mathrm{depth}(C)}
                 \lesssim (p^2+1+T/p+\sqrt{pT})W.
\end{equation}

\subsection{A telescoping sum for the cost}
For every node $C$, let $z_C$ be the vector from its first to its
last queried vertex in the constructed order. At a regular node put
$U_C=\pm u_{Q(C)}$, with the sign chosen so $n_t\cdot U_C=\alpha_{Q(C)}$.
At the other nodes put $U_C=0$.
Thus $U_C$ is an oriented direction or the zero vector, whereas
the parameter $U_Q$ of a square is a scalar.

A \emph{link} of $C$ is the vector from the last queried vertex of
one child to the first queried vertex of the next occupied child.
Let $\mathcal E_C$ be this list. Thus
\[
 z_C=\sum_{F\text{ child of } C}z_F+\sum_{d\in\mathcal E_C} d.
\]
All steps within roots occur exactly once as links, and leaves have
$z_C=0$. Therefore the within-root cost equals
\begin{align}
 &\sum_{C\ {\rm root}} U_C\cdot z_C+
   \sum_{C\to F}(U_F-U_C)\cdot z_F \nonumber\\
 &\hspace{35mm}+\sum_C\sum_{d\in\mathcal E_C}
                 (|d|-U_C\cdot d).
 \label{T3-eq:tel}
\end{align}
Here $C\to F$ denotes a parent and a child. The first sum and the
steps between roots cost $O(p^2D)$. Link terms at nonregular nodes
and parent-child terms with a nonregular endpoint cost at most a
constant times the sum of $R_t$ over nonregular nodes, since the
degree is bounded and consecutive radii differ by two.
By \eqref{T3-eq:nonreg} this is at most
\begin{equation}\label{T3-eq:costbad}
           C(p^2+1+T/p+\sqrt{pT})W.
\end{equation}

\begin{lemma}\label{T3-lem:charges}
Each remaining term is bounded above by a charge to a regular node
$C$ for a nonzero chord $d$ between queried points in $C$, or by
zero. Only $O(1)$ chords are charged to a node, with multiplicity.
Each charge can be bounded both by $2|d|$ and by
\begin{equation}\label{T3-eq:angular}
    C_2 \alpha_{Q(C)}^{-2}|d|\sin^2\angle(d,U_C).
\end{equation}
\end{lemma}
\begin{proof}
For unit vectors $w,U$ one has
$(1-U\cdot w)(1+U\cdot w)=\sin^2\angle(w,U)$.
For a link put $w=d/|d|$. By~\eqref{T3-eq:forward},
$|U_C+w|\ge\alpha_{Q(C)}-3/p\ge \alpha_{Q(C)}/2$,
so $1+U_C\cdot w=|U_C+w|^2/2\ge\alpha_{Q(C)}^2/8$.
This proves the link estimate.

For a parent-child term with $z_F\ne0$ put $w=z_F/|z_F|$.
If $n_{t+1}\cdot w\ge0$, use
$(U_F-U_C)\cdot w\le 1-U_C\cdot w$ and charge the parent,
since $n_t\cdot w\ge-2/p$. Otherwise use
$(U_F-U_C)\cdot w\le 1+U_F\cdot w$ and charge the child,
since $|U_F-w|\ge\alpha_{Q(F)}$.
Both bounds follow by the same identity. In each case the chord
is contained in the node receiving the charge in the sense that its
two endpoints belong to that node. The number of terms per node is
bounded by Lemma~\ref{T3-lem:node}.
\end{proof}

\subsection{Following each chord to its length scale}
For a chord $d$ charged to a node at depth $t$, write $\ell=|d|$.
Fix an endpoint $y$ and write $Q_j(y)$ for the
dyadic square of side $R_j$ containing $y$. Let $j_*=t$ if
$\ell>R_t$, and otherwise take the largest $j\ge t$ with
$R_j\ge\ell$. Here $\ell\ge1/m>R_T$. We have
\[
       \ell/3\le R_{j_*}\le2\ell.\qquad
\]
Write $k=j_*-t$, so that $\ell\le3\cdot2^{-k} R_t$.
\begin{lemma}\label{T3-lem:chain}
For $Q=Q(C)$ the chord satisfies
\[
 \ell\sin^2\angle(d,U_C)
       \lesssim R_t\beta_Q^2+
          \sum_{j=t}^{j_*} R_j\beta_{Q_j(y)}^2 .
\]
\end{lemma}
\begin{proof}
Use the distance between unoriented directions given by the smaller
angle modulo $\pi$. Both $20Q$ and $20Q_t(y)$ contain the ball of
radius $R_t/4$ about $y$ by the diameter bound for the node.
Likewise $20Q_j(y)$ and $20Q_{j+1}(y)$ contain the ball of radius
$R_j/4$ about $y$. In each comparison, $\Gamma$ has a point at that
distance from $y$ by connectedness and $D\ge R_j$. Join this point
to $y$. Its direction makes an angle at most a constant times the
respective $\beta$ number with each fitted line, by projecting the
segment perpendicular to the line and using $\theta\le(\pi/2)\sin\theta$
on $[0,\pi/2]$. Finally both endpoints of $d$ lie in $20Q_{j_*}(y)$
and $\ell\ge R_{j_*}/2$, so the same argument works for $d$.
The triangle inequality bounds the angle by
$C(\beta_Q+\sum_{j=t}^{j_*}\beta_{Q_j(y)})$. Weighted
Cauchy--Schwarz proves the lemma since
$R_t^{-1}+\sum_{j=t}^{j_*}R_j^{-1}\lesssim 1/\ell$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{rotate:main}]
For a regular node at $Q$ write $b_Q=p\alpha_Q$, so that
$B_Q\lesssim b_Q$. Split the charges by comparing $b_Q$ to
$(1+k)^6$.

When $b_Q\le (1+k)^6$, use the bound $2\ell$.
For fixed $k$, each relevant square has $O((1+k)^9)$ nodes
by \eqref{T3-eq:normult}. Thus Lemma~\ref{T3-lem:align} bounds the total
for this case by
\[
 C W\sum_{k\ge0}2^{-k}(1+k)^9
                \big((1+k)^6(1+T/p)+\sqrt{pT}\big)
      \lesssim (1+T/p+\sqrt{pT})W .
\]

For $b_Q>(1+k)^6$ use \eqref{T3-eq:angular} and
Lemma~\ref{T3-lem:chain}. Fix a square $Q'$ at level $j$ that can
appear on its right side, and a starting depth $t\le j$. There are
only constantly many possible anchor squares $Q$ at that depth.
Indeed, either $Q'=Q$, or $Q'$ contains an endpoint within $3R_t$
of the anchor. Since $k\ge j-t$, each such contributing square
satisfies $b_Q>(1+j-t)^6$. The sum of the coefficients of
$R_j\beta_{Q'}^2$ from one such $Q$, over all charged chords
and all $k$ in this case, is bounded by
\[
          C M_Q\alpha_Q^{-2}
          \lesssim p^2 b_Q^{-1/2}
          \le \frac{p^2}{(1+j-t)^3}
\]
up to an absolute factor, since only constantly many charges are
made per node. Repetition of a term at $j=t$ costs at most a factor
of two. The series over $t$ converges uniformly in $j$. Now
\eqref{T3-eq:jones} gives total cost $O(p^2W)$.

Together with \eqref{T3-eq:tel} and \eqref{T3-eq:costbad} we obtain
\[
     P_{\prec_m}(S)/W\lesssim p^2+1+T/p+\sqrt{pT}.
\]
Setting $p=\max(100,\lceil T^{1/3}\rceil)$ proves the theorem,
including the bounded range of $T$ by adjusting the absolute
constant. The choice is computable using integer arithmetic.
\end{proof}

\hd{What depends on the grid}
The construction works on any finite subset of the unit square
with minimum separation at least $1/m$. The only uses of this
separation are the stopping depth, the existence of $t_0$, and the
last scale of a charged chord. Thus the estimate also applies to
finite point sets in the Euclidean plane of polynomial spread after rescaling. The
spread of a finite metric is its diameter divided by its minimum
nonzero distance. The proof
uses the geometry of an optimal Euclidean path in two places, namely
the strip approximation~\eqref{T3-eq:jones} and the average velocity
bound in Lemma~\ref{T3-lem:align}. A planar drawing alone gives neither
estimate for shortest-path distances in a general planar graph.

\section{Universal tours in planar graph metrics}\label{sec:planar}
\subsection{The result}

Let $G$ be a finite connected planar graph with positive edge
lengths. Write $d$ for shortest-path distance. Given a linear
order $\prec$ and $S=\{v_1\prec\cdots\prec v_k\}$, put
\[
 P_\prec(S)=\sum_{i=1}^{k-1}d(v_i,v_{i+1}),\qquad
 P^*(S)=\min_\pi P_\pi(S).
\]
The closed tour costs include the edge from the last point to
the first. Use zero for both costs on sets of size at most one. Throughout, $C$ denotes absolute constants that can
increase from one use to the next. We write $a\lesssim b$ for
$a\le Cb$.

\begin{theorem}\label{planar:main}
For $N=|V(G)|\ge 2$, one can choose a single order $\prec$ with
\[
 P_\prec(S)\le C\,\frac{\log(2N)}{\log\log(4N)}\,P^*(S)
                          \qquad (S\subseteq V(G)).
\]
The conclusion also holds for closed tours. The construction is
deterministic and takes polynomial time for rational edge lengths
in binary.
\end{theorem}

Indeed closing a path costs at most its length, so it suffices to
prove the path bound. For comparison, the sparse partition
approach gives $O(\log N)$ for planar graphs \cite{Filtser,FC}.
Christodoulou and Sgouritsa~\cite{CS} proved
$O(\log N/\log\log N)$ on square grids. We obtain this latter
bound for arbitrary planar graph metrics. The proof uses no restriction on the spread.

\hd{Approach}
Use a hierarchy with a scale ratio $p$ that is a small power of
$\log N$. For a query of optimal length $W$, we aim to bound the cost per
relevant level by $O(W)$. A direct count of transitions between
children would give $O(pW)$. We will need the direct count only
at certain locations, and we bound the sum there over all levels.

Fix a root $o$ and set $f(x)=d(o,x)$. Suppose that within a
parent of scale $R$ all query points are close to a segment of
length $O(R)$ and $f$ is almost affine along it. A band of
$f$-values of width $r=R/p$ then corresponds to one interval on
the segment, up to a bounded overlap. Sorting the children inside
this band is a planar problem. Follow a shortest-path tree just
below the band and use the circular order of its branches. A short
walk through the children outside the tree can be put in this
circular order by uncrossing.

To analyze the exceptional locations, we use the optimal walk in
the metric graph, including the interiors of its edges. If a ball
contains many branches, the cost of covering it by very small sets
can exceed the cost of a single covering set. If there is one long
arc but the distance function bends, the sum of the lengths of fine
chords exceeds that of a coarse chord in a suitable metric. Both
effects have bounded total over scales. We give the estimates
explicitly because the number of children and the number of
overlapping enlarged balls can both be unbounded.

\subsection{The order}

\hd{Sparse partitions}
We use the following known fact \cite[Theorem~3 and Corollary~3]{Filtser}.
There are absolute $\lambda>0$ and $b<\infty$ such that at every
scale $R>0$ there is a partition into classes of weak diameter at
most $R$ for which any vertex ball of radius $\lambda R$ meets
at most $b$ classes. Weak diameter measures distances in the
ambient graph, so a shortest path may leave the class.
For the deterministic weighted construction
we use the reduction in Section~\ref{sec:routes}. Choose a fixed
integer $C>\max(1,\alpha)$, where $\alpha$ is the diameter factor
there. Use padding $s=R/C$ and set $\lambda=1/C$. This gives a
cover of weak diameter at most $R$ and overlap at most $b=\tau$.
Assign each vertex to a covering set containing its padded ball.
Every assigned class meeting a ball of radius $\lambda R$ has
its covering set containing the center. This gives the partition
and is deterministic with fixed tie breaking.

Let $p$ be a sufficiently large power of two, in particular
$p\ge 8/\lambda$. Use scales $p^j$ with integer $j$, from one
below the minimum distance to one at least the diameter of $G$.
Build nested partitions from the bottom up. Start with singletons.
At scale $R$ group the preceding classes of scale $r=R/p$ by
the sparse partition at $R$ containing their representatives.
Choose a representative from each nonempty new class. At the top
one can use the single class $V(G)$. Regard classes as nodes.

\begin{lemma}\label{T4-lem:parts}
A node of scale $R$ has diameter at most $2R$. Every vertex ball
of radius $\lambda R/2$ meets at most $b$ such nodes.
\end{lemma}
\begin{proof}
Inductively the diameter is at most $R+4r\le 2R$.
For the second assertion the representatives of all preceding
classes that hit the ball lie within $\lambda R/2+2r\le\lambda R$
of its center. At the bottom choose the scale smaller than
the minimum distance, and the top is immediate.
\end{proof}

\hd{Ordering the children}
Fix a planar embedding on the sphere, a shortest-path tree
$\mathcal T$ rooted at $o$, and the depth-first preorder of its vertices
using the planar rotations and a fixed starting edge at the root. At each nonroot vertex
scan clockwise starting immediately after the incoming parent edge.
For a node of scale $R$, sort its children, with respective
representatives $v$, by
\[
             \left(\lfloor f(v)/r\rfloor,\ 
                         \text{depth-first index of }v\right).
\]
Apply this rule recursively and list the leaves. All choices are
independent of $S$. The number of scales is polynomial in the
binary input length. The value of $p$ chosen at the end can be
obtained from integer bit lengths. A planar embedding can be
found in polynomial time, and the remaining operations use
shortest paths, partitions and sorting.

\begin{procedure}{alg:planar}{Ordering a weighted planar graph}
\item Choose the ratio $p$ as in the last step of this section.
Compute an embedding, the root distances and the depth-first indices
of the rooted shortest-path tree.
\item Start from singleton classes. At each larger scale put current
classes together if their representatives belong to the same
part of the new sparse partition. Pick one representative for
each resulting class. End with one class containing all vertices.
\item At every node sort children by the distance band of their
representatives, breaking ties by depth-first index. Concatenate the
children's lists in that order and return the list at the root.
\end{procedure}

\subsection{What the planar rotation guarantees}

Use the metric realization $X$ of $G$, with each edge an interval
of its given length. Extend $d$ and $f$ accordingly. In particular
$f$ is $1$-Lipschitz on $X$ and increases at unit speed on tree
paths going away from $o$.

\begin{lemma}\label{T4-lem:ports}
Suppose $v_1,\ldots,v_q$ are representatives in a single band
$jr\le f(v)<(j+1)r$. Suppose a walk formed by finitely many edge
segments in $X$ visits them, has length $L$, and lies entirely
in $f\ge (j-12)r$.
Listing these vertices in the chosen depth-first order has path
cost at most $C(L+qr)$.
\end{lemma}
\begin{proof}
If $j\le 14$, the bound follows by routing via $o$.
Otherwise choose a height $h\in((j-14)r,(j-13)r)$ containing
no tree vertex. The subtree below $h$ is a finite plane tree
ending at cut points in edge interiors. A sufficiently small
closed regular neighborhood of this tree on the sphere is a disk.
Each outgoing edge exits this disk once near its cut point.
Call the exit point of each such edge its \emph{port}. This description is obtained
by using small vertex disks and thin strips along the tree edges.
Use a piecewise-linear embedding and choose the ports strictly
below height $jr$, so all selected vertices are exterior.
Since the given walk stays strictly above height $h$, the disk
may be chosen disjoint from it. The portions of the outgoing
tree branches beyond their ports can also be kept outside the
disk except at the ports.

Associate each $v$ to the port on its tree path to the root.
Their distance along the tree is at most $15r$. Vertices of one
port are consecutive among the selected vertices. The order of
the distinct ports is the boundary order up to reversal and
cyclic shift. Indeed following the boundary around the tree
visits the outgoing branches in precisely the planar depth-first
order.

Double the given walk and make round trips to the ports along
the associated tree paths. This gives an exterior closed walk
of length at most $2L+30qr$ visiting all the ports. In the
exterior, a disk on the sphere, the ports can be visited in
boundary order at no greater cost. Here are details of this
uncrossing assertion. Subdivide the walk and access paths at
all endpoints of the finitely many edge segments, including the
ports, to obtain a finite exterior network.
Take a minimum traveling salesman cycle of the distinct ports
in its intrinsic shortest-path metric, breaking ties by the
minimum sum of Euclidean chord lengths in an auxiliary drawing
of the ports in strictly convex position in their boundary order.
For two crossing chords the two exterior routes must meet by
planarity. Switching there permits either uncrossed pairing at
no greater total cost. One pairing preserves a single cycle and
strictly shortens the auxiliary sum. Thus the cycle is in
boundary order. The assertion for at most two ports follows
directly. Finally, visit all selected vertices at each port by
tree excursions in the required order. Shortcutting in $d$ and
cutting the cycle proves the bound.
\end{proof}

We specify the segment approximation used in the proof. Fix
a query $S$, an optimal path of length $W$ visiting its points,
and its unit-speed realization $\gamma:[0,W]\to X$ by shortest
paths. Let $\Gamma$ denote its image.

\hd{A regular location}
For $R=pr$ and $z\in\Gamma$, call $(z,R)$ regular if there are
points $x(t)\in X$ for all $0\le t\le l$, $l\le 50R$, and an
affine function $F$ such that
\begin{align}
 d(x(t),x(t'))&\le |t-t'|+r, &
 |f(x(t))-F(t)|&\le r, \label{T4-eq:model}\\
 \text{every }y\in\Gamma\cap B(z,2R)&
 \text{ is within }r\text{ of some }x(t). \nonumber
\end{align}
Here and below balls are closed. No continuity of the choice
$t\mapsto x(t)$ is required.

A node is \emph{occupied} if it meets $S$. For the analysis choose
a queried vertex in each occupied node as its \emph{anchor}. The
representative used to construct the order is fixed independently
of $S$. The contribution of a node is the total length of the steps in the induced
order from the last queried vertex in one occupied child to the
first in the next occupied child. These contributions sum to
$P_\prec(S)$, since each consecutive pair is separated at exactly
one node where it passes between children.

\begin{lemma}\label{T4-lem:one}
If a node of scale $R$ has $k$ occupied children, its
contribution is at most $2Rk$. When its anchor $z$ gives a
regular location, its contribution is at most $C(R+rk)$.
\end{lemma}
\begin{proof}
The first bound follows from Lemma~\ref{T4-lem:parts}. For the
second, replacing each end of each step by the corresponding
child representative costs at most $4rk$ altogether. To each
occupied child assign a parameter $t$ with its queried anchor
within $r$ of $x(t)$. Its representative $v$ then satisfies
$d(v,x(t))\le3r$ and $|f(v)-F(t)|\le4r$.

For each occupied band $j$ form the interval $I_j$ spanned by
its assigned parameters. Throughout $I_j$, the affine function
$F$ lies in $[(j-4)r,(j+5)r]$. The intervals therefore have
bounded multiplicity, and their lengths sum to $O(R)$.
Inside one band list its parameters from left to right, adding
intermediate parameters to leave gaps at most $r$. Join the
associated $x(t)$ by shortest paths and visit the representatives
by excursions. By \eqref{T4-eq:model} the lengths of the individual
connecting paths are at most $2r$. If $q_j$ representatives occur
here, the resulting walk has length $O(|I_j|+rq_j)$, and lies
in $f\ge (j-12)r$. Lemma~\ref{T4-lem:ports} bounds the cost in the
required order by the same estimate.

For the steps between bands, list just the assigned parameters
of the first and last representatives of each occupied band, in
band order. Their total variation is $O(R)$. Indeed for any fixed
$t$ split the band indices according to whether $jr$ is below
$F(t)-6r$, within $6r$ of $F(t)$, or above $F(t)+6r$. The first
and last groups have all parameters on opposite prescribed sides
of $t$ by affinity, with sides exchanged if the slope is negative.
If $F$ is constant only the middle group occurs. The middle group
contains at most $13$ indices. Thus only a constant number of
consecutive pairs straddle $t$. Integrate over $t$. Applying
\eqref{T4-eq:model} to these steps gives $O(R+rk)$, proving the
lemma.
\end{proof}

\subsection{Two estimates for a metric walk}\label{T4-sec:walk}

We will use these estimates only for $\Gamma$ and $f$ as above.
Neither requires planarity. First put
\[
 H(s)=\inf\left\{\sum_i\diam E_i:
     \Gamma\subseteq\bigcup_i E_i,\quad
     E_i\subseteq\Gamma,\quad\diam E_i\le s,\quad
     \text{the cover is finite}\right\}.
\]
We have $0\le H(s)\le W$, by splitting the walk into short arcs,
and $H$ is nonincreasing in $s$. A subfamily of a cover that
covers a connected arc between two points at distance $d_0$
has sum of diameters at least $d_0$. This follows by projecting
by distance from the first point onto the real line. One may
take closures throughout.

Fix a small constant $c_0>0$ with $c_0<\min(10^{-4},\lambda/100)$.
For the scale pair $R=pr$ let
\[
       s=c_0r,\qquad E_R=H(s)-H(220R).
\]
Over any set of distinct scales $R=p^j$ the sum of $E_R$ is
$O(W)$. Indeed the intervals $[c_0R/p,220R]$ have bounded
multiplicity, with an absolute bound since $p\ge2$. One can
also split the scales into constantly many lists with disjoint
intervals and telescope separately.

\hd{The second estimate}
Use the auxiliary metric
\[
           d_+(x,y)=\sqrt{d(x,y)^2+|f(x)-f(y)|^2}.
\]
It is a metric by the triangle inequality in $\R^2$ and satisfies
$d\le d_+\le\sqrt2\,d$. Extend $\gamma$ constantly outside $[0,W]$.
For a dyadic parameter grid with origin $u$, let
\[
 V_u(h)=\sum_{i\in\mathbb Z}
  d_+\big(\gamma(u+ih),\gamma(u+(i+1)h)\big).
\]
Then $V_u(h)\le\sqrt2 W$ and $V_u(h/2)\ge V_u(h)$. We use
\[
 K=p^2,\qquad h_0=8KR,\qquad h_1=p^{-8}R,\qquad
 D_R=\E_u[V_u(h_1)-V_u(h_0)] .
\]
For any finite collection of scales choose the same uniform $u$
modulo the largest $h_0$. Its residue is uniform for each grid.
The grids are nested since $p$ is a power of two. Consecutive
scale windows $[h_1,h_0]$ shift by a factor of at least $p$, and
$h_0/h_1=8p^{10}$. Thus each elementary dyadic refinement
is used at most $1+\lceil\log_p(8p^{10})\rceil\le14$ times.
Telescoping for each shift and then averaging gives
\begin{equation}\label{T4-eq:telwalk}
              \sum_R D_R\lesssim W .
\end{equation}
The expectation is used only in the proof.

\begin{lemma}\label{T4-lem:arc}
Consider a subarc $\gamma|_{[a,b]}$ of parameter length at most
$KR$, whose two endpoints $A,B$ are both at distance $20R$
from a point $z$ of the subarc. Suppose it is contained in
$B(z,20R)$. At least one of the following holds.
\begin{enumerate}
\item Some family $x(t)$ and affine function $F$ satisfy the first
line of \eqref{T4-eq:model} with $l\le40R$, and every point of
the arc is within $r/4$ of the family.
\item Some list $a=t_0<\cdots<t_j=b$, $j\le 3$, satisfies
\[
 \sum_{i=1}^j d_+(\gamma(t_{i-1}),\gamma(t_i))-d_+(A,B)
                           >p^{-4}R .
\]
\end{enumerate}
If the second alternative fails, $d(A,B)\ge40R-Cp^{-4}R$.
\end{lemma}

\begin{proof}
Write $\delta=p^{-4}R$ and suppose every indicated excess is
at most $\delta$. For a given list let $L$ be the sum of its
$d$-distances and $u_0=f(B)-f(A)$. The Euclidean triangle
inequality gives
\[
 \sqrt{L^2+u_0^2}\le d_+(A,B)+\delta
                =\sqrt{d(A,B)^2+u_0^2}+\delta.
\]
Since $|u_0|\le d(A,B)$, this implies
$L\le d(A,B)+\sqrt2\delta$. Taking a list through $z$ gives
the claimed lower bound on $l=d(A,B)$. For $x$ on the arc
let $t_x=d(A,x)$. Taking a list through two points $x,y$ in
their order along the arc gives
\begin{equation}\label{T4-eq:axial}
       d(x,y)\le t_y-t_x+\sqrt2\delta
                         \le |t_y-t_x|+\sqrt2\delta ,
\end{equation}
by using $d(y,B)\ge l-t_y$. In particular $t_x\le l+\sqrt2\delta$.

In $\R^2$ use the points $(0,0)$, $(t_x,f(x)-f(A))$ and
$(l,u_0)$. Their two successive distances sum to at most
$d_+(A,B)+\delta$, by $|l-t_x|\le d(x,B)$. The middle point
is within $C\sqrt{R\delta}$ of the line through the endpoints.
Indeed if its perpendicular distance is $v$, the sum is at least
$\sqrt{d_+(A,B)^2+4v^2}$ by reflection or convexity.
As $|u_0|/l\le1$,
\[
      |f(x)-f(A)-(u_0/l)t_x|\le C\sqrt{R\delta}.
\]
For each $t\in[0,l]$ choose $x(t)$ with $t_{x(t)}=t$ by
continuity. The formula with $F(t)=f(A)+(u_0/l)t$ and
\eqref{T4-eq:axial} prove the first alternative. For the covering
property use the parameter $t_x$ clipped to $[0,l]$.
Indeed, $t_x-l\le\sqrt2\delta$ implies a covering error at most
$2\sqrt2\delta$ by \eqref{T4-eq:axial}, and the affine error is
at most $C R/p^2$. Both meet the bounds for sufficiently large $p$.
\end{proof}

\begin{lemma}\label{T4-lem:manyarcs}
For a collection of subarcs as in Lemma~\ref{T4-lem:arc}
with centers more than $100R$ apart and all satisfying its
second alternative, the number of these arcs times $p^{-4}R$
is $O(D_R)$.
\end{lemma}
\begin{proof}
Their parameter intervals are disjoint since their containing
balls are disjoint. With probability at least $7/8$, a specified
interval is inside a single interval of the $h_0$ grid.
On this event move all the witnessing times, including the ends,
to $h_1$ grid points within the subinterval $[a,b]$, in
nondecreasing order. This can be done with error at most $2h_1$
since $b-a\ge40R$. The witnessed excess decreases by
at most $C h_1$ since $\gamma$ is $\sqrt2$-Lipschitz for $d_+$.
Thus at least $p^{-4}R/2$ remains. Within any one coarse interval
these excesses add, by inserting the disjoint lists and using the
triangle inequality for all remaining gaps. Fine grid refinement
can only increase the sum. Take expectations and use linearity.
\end{proof}

\subsection{Packing the exceptional locations}

Call a parent exceptional if it meets $S$ and its anchor is
not regular at the parent's scale. Let $k_R$ be the total number
of occupied children of exceptional parents of scale $R$.
We restrict attention to $R\le W$.

\begin{proposition}\label{T4-prop:pack}
For every such $R$,
\[
      R k_R \ \lesssim\
         p^2 E_R+p^5 D_R+pR+W/p .
\]
\end{proposition}
\begin{proof}
Take a maximal collection $Z$ of exceptional parent anchors
at pairwise distance greater than $100R$. Every occupied child
of an exceptional parent has a queried point within $102R$ of
some $z\in Z$ by maximality and the parent diameter bound.

\hd{Counting distinct children}
Fix a finite cover as in $H(s)$ having total diameter at most
$H(s)+\xi$, where $\xi>0$. For each covering set that meets
$B(z,104R)$ for at least one $z\in Z$, assign the set to one
such center. Denote the sum assigned to $z$ by $M_z$.
We claim
\begin{equation}\label{T4-eq:mass}
                     r k_R\lesssim\sum_{z\in Z} M_z .
\end{equation}
For each counted child take one of its queried vertices $y$
near the indicated center. Assume for now that
$\diam\Gamma\ge 4c_0 r$. Follow $\gamma$ in either possible
direction from $y$ until first reaching distance $c_0 r$,
choosing a direction for which this happens. Such a direction
exists by the diameter assumption. All covering sets meeting
this arc are assigned somewhere, and their diameters sum to
at least $c_0r$. A single set can be used for only a bounded
number of children. In fact the corresponding $y$'s are within
$3c_0r$ of one another, and Lemma~\ref{T4-lem:parts} applies at
scale $r$. This proves \eqref{T4-eq:mass}. If the diameter assumption
fails, use $x(t)=z$ and $F(t)=f(z)$ for each anchor $z$, since
$4c_0r<r$. Thus every anchor is regular and $k_R=0$.

For each center with $M_z>500R$, replace all its assigned sets
by their union, of diameter at most $210R$. The assigned
subfamilies are disjoint even when the large balls overlap.
This produces a cover admissible for $H(220R)$, whence
\[
               \sum_{z:M_z>500R} M_z\le 2(E_R+\xi).
\]
The other centers cost at most $500R$ each in the sum of
\eqref{T4-eq:mass}. We next bound the number of centers, using
the much smaller pairwise disjoint balls $B(z,20R)$.

\hd{Time spent in the smaller balls}
At most two centers lie within $20R$ of an endpoint of $\gamma$.
At most $W/(KR)$ centers have more than $KR$ units of parameter
in their smaller ball. For every remaining center choose one
visit to $z$ and go both ways in parameter to the first points
at distance $20R$. This gives an arc as in Lemma~\ref{T4-lem:arc}.
By Lemma~\ref{T4-lem:manyarcs}, at most $Cp^4D_R/R$ such arcs
satisfy the second alternative.

\hd{Bounding the remaining centers by a change in covering cost}
At any remaining center the arc satisfies the first alternative
and has endpoints at distance at least $40R-Cp^{-4}R$ from
each other. Since $(z,R)$ is exceptional, there is a point
$y\in\Gamma\cap B(z,2R)$ farther than $r/2$ from this arc.
Otherwise the approximation in Lemma~\ref{T4-lem:arc} would
cover the required set to within $3r/4$.

Follow the walk from $y$ to distance $r/8$, staying in the
smaller ball. Such a point exists since $z$ and the long arc
belong to $\Gamma$. This short arc is separated from the long
one by more than $3r/8$. No covering set of diameter at most
$s=c_0r$ meets both. Hence the sets meeting $B(z,20R)$ have
total diameter at least
\[
                         40R-Cp^{-4}R+r/8 .
\]
Their union has diameter at most $40R+2s$. Replacing them
by that union saves at least $r/16$ for sufficiently large $p$.
For this count we return to the original fine cover. These
replacements can be made simultaneously since no fine set
meets two smaller balls. Thus the number of remaining centers
is at most $16(E_R+\xi)/r$.

Combining the bounds gives
\[
 \sum_z M_z\lesssim E_R+\xi+
             R+ W/K+p^4 D_R+p(E_R+\xi).
\]
Multiply \eqref{T4-eq:mass} by $p$, let $\xi$ tend to zero, and
use $K=p^2$.
\end{proof}

\subsection{Summing the contributions}

\begin{proof}[Proof of Theorem~\ref{planar:main}]
Take a query with at least two points. At a scale $R$ the
number of occupied nodes is at most $C(1+W/R)$. Indeed split
the walk into arcs of length at most $\lambda R/2$ and for
each arc containing queried vertices center a ball at one of
them. Apply Lemma~\ref{T4-lem:parts}. This also bounds the total
number of occupied children at scale $r$ by $C(1+W/r)$.

If the top scale is larger than $W$, start at the largest scale
at most $W$, which is larger than $W/p$. The occupied nodes there
form consecutive portions in the induced order. There are
$O(p)$ of them, so all steps between them cost $O(pW)$ altogether.
Otherwise start at the single top node. At scales $R<W/N$ the
crude bound $2RN$ per scale sums to $O(W)$.

There are at most $1+\log_p N$ remaining parent scales. At each
one the contribution from regular parents is $O(W)$ by
Lemma~\ref{T4-lem:one} and the two occupancy bounds. For exceptional
parents use Proposition~\ref{T4-prop:pack} and the crude estimate
$2Rk_R$ from Lemma~\ref{T4-lem:one}. In the resulting sum
$\sum R\le 2W$, $\sum E_R\lesssim W$ and
$\sum D_R\lesssim W$ by \eqref{T4-eq:telwalk}. Thus
\[
       P_\prec(S)\lesssim
       \left(1+\frac{\log N}{\log p}
                      +p^5\right)W .
\]
Choose $p$ to be the smallest power of two at least the maximum
of a sufficiently large absolute constant and
$\lceil\log_2(2N)\rceil^{1/8}$. This gives the theorem. The
constant lower cutoff on $p$ affects only the absolute factor.
\end{proof}

\section{Steiner forest in planar graphs}\label{sec:planarforest}
\subsection{The union cost of a fixed path system}\label{sec:forest}
Let $G=(V,E,w)$ be a connected undirected planar graph with
$N=|V|\ge2$ and positive rational edge weights. Write $d$ for its
shortest-path distance and $w(A)=\sum_{e\in A}w(e)$ for an edge set.
Before any demand is known, choose one simple path $P_{xy}$ in $G$
for each unordered pair $\{x,y\}$ of distinct vertices. We call this
path system a \emph{routing table}, or simply a table. For a nonempty
demand set $\cD\subseteq\binom V2$ its cost is
\[
  \cost_P(\cD)=w\left(\bigcup_{\{x,y\}\in\cD}E(P_{xy})\right).
\]
Thus the same original edge used by any number of paths, in either
direction, is purchased once. Let $W=\OPT(\cD)$ be the minimum weight of
any subgraph connecting the endpoints of every demanded pair. It may
connect different pairs to one another. Deleting cycles gives an
optimal forest. No root is prescribed. The empty query costs zero. Logarithms are natural.

\begin{theorem}[Planar fixed routes]\label{th:forest}
There is a deterministic polynomial-time construction of a table $P$
of original-edge paths such that, simultaneously for every $\cD$,
\[
   \cost_P(\cD)\le C\log(2+\min\{k,b\})\,\OPT(\cD).
\]
Here $k$ is the number of distinct endpoints, and $b$ is the number
of connected components of the \emph{demand graph} $(V,\cD)$,
including isolated vertices. Neither parameter is given to the
construction. Every $P_{xy}$ also has length at most $C d(x,y)$.

The worst-case ratio over $N$-vertex planar graphs is
$\Theta(\log N)$. The lower bound holds on square grids with unit
weights for demands drawn from one fixed matching. Even against a
distribution on path tables there is one fixed demand set giving the
lower bound in expectation.
\end{theorem}

\hd{Prior work}
Gupta, Hajiaghayi and R\"acke~\cite{ghr} study oblivious network design
in general graphs. Srinivasagopalan, Busch and Iyengar~\cite{sbi}
state an $O(\log N)$ deterministic planar result for oblivious
buy-at-bulk. Their common cost function of the edge load (called the
fusion function) can be chosen as
$f(t)=\min\{t,1\}$, which on integer loads is exactly the cost rule
above. The optimum agrees as well, since paths can be taken inside
any feasible subgraph. The proof of Theorem~2 in the arXiv version
of~\cite{sbi} charges one term per distance level and uses
$\kappa=O(\log N)$ for the number of levels. Even with minimum
edge weight one, Algorithm~2 there requires a scale
$\gamma_i\ge 2d(u,v)$ for each pair, and Section~5 there sets
$\gamma_i=(4\sigma)^{i-1}$ for constant $\sigma$.
Counting every level alone therefore does not give the estimate
at arbitrary spread. For the union cost we give a direct proof.
Section~\ref{sec:charge} sums the small scales geometrically within
each optimum component. This removes the spread dependence and
also gives a bound in terms of the number of endpoints.

\subhead{What makes the construction work}
At a distance scale $s$, all route segments associated with endpoints
within one ball of radius $s/2$ come from a constant-size list.
A walk around each optimal component controls the number of such
balls. The proof stops separately for each component, so unrelated
pairs at very different distances introduce no dependence on the
ratio of largest to smallest edge weights. For the dependence on $b$,
a light spanner controls all the short edges in one estimate.

\subsection{Constructing a routing table in the original graph}\label{sec:routes}
We use the common representative construction of Srinivasagopalan,
Busch and Iyengar~\cite[Algorithms~1 and~2]{sbi}, with routes
in a planar spanner to control the dependence on $b$.
We use the weak sparse cover theorem in the form of
Filtser~\cite[Theorem 3]{Filtser} with excluded minor $K_{3,3}$.
For each rational $s>0$, in polynomial time we can produce a family $\cC_s$
of vertex sets with the following properties for constants
$\alpha,\tau$ independent of the graph and scale.
\begin{enumerate}
\item For each $x$, some member contains the entire closed ball
$B(x,s)$ in $d$.
\item Every member has diameter at most $\alpha s$ in $d$.
\item Each vertex lies in at most $\tau$ members.
\end{enumerate}
One can increase the scale by a constant to avoid any distinction
between open and closed padding. Only distances in the original graph
matter. Paths between points of a member may leave it.

\hd{Implementing the cover for rational lengths}
We use only the unweighted planar case of the deterministic
cover construction in~\cite[Section~4.1, Theorem~3]{Filtser}.
The following reduction prevents a long edge with endpoints in
one distance band from keeping far apart vertices connected.
At scale $s$, make an auxiliary graph by deleting edges heavier
than $s$ and replacing each remaining edge $e$ by a path
of $\lceil Nw(e)/s\rceil$ unit edges with new internal vertices
distinct for different edges. It is planar and has at most
$N+N|E|$ vertices. In each connected component use an unweighted
weak cover with padding radius $2N$, weak diameter at most
$\alpha N$ for an absolute constant $\alpha$, and constant
overlap $\tau$. Singletons are permitted. Intersect its sets with
the original vertices and omit empty intersections.

Every original shortest path of length at most $s$ can be taken simple.
It survives and expands to at most $N+(N-1)<2N$ edges. Thus the
entire original closed ball about each vertex is padded by one set.
Conversely, a simple auxiliary path between original vertices traverses
entire replacement paths, and its contraction has length at most $s/N$ times
its hop count. This gives weak diameter at most $\alpha s$ in
the original graph. Restriction preserves the overlap bound.
All chain lengths are computed by rational arithmetic, and the size
bound is independent of the ratio of largest to smallest edge length.
We discard this auxiliary graph after constructing the cover.
All distances, the spanner and the routes below use the original graph.

\hd{Preparation}
First retain a greedy $2$-spanner $J\subseteq G$. Process edges by
nondecreasing weight, breaking ties consistently, adding $uv$ exactly
when the present distance exceeds $2w(uv)$. Thus
$d\le d_J\le 2d$, by replacing edges of a shortest path. Fix one
shortest original-edge path in $J$ between each pair of vertices,
with the reverse path used in the other direction. A repeated
representative uses the empty path. Use fixed vertex and edge orders
to break every remaining tie.

Use scales $s_0,2s_0,\ldots$ where $s_0$ is the minimum edge weight.
Stop at the first scale at least $2\diam(G)$. At each scale choose a
representative $z(A)\in A$ for each nonempty cover member $A$, and
fix $A_s(x)$ containing $B(x,s)$ for every $x$. At the extra scale
$s_0/2$ use singleton sets with their own representatives. They pad
all balls of that radius.

\hd{Route of an unordered pair}
Order the endpoints $x,y$ by a fixed vertex ordering and put
$L=L(x,y)$ equal to the first scale at least $2d(x,y)$. In particular
\begin{equation}\label{eq:meeting}
              2d(x,y)\le L<4d(x,y).
\end{equation}
For each $v\in\{x,y\}$ start at $v$ and visit the representatives
of $A_s(v)$ in order up to scale $L/2$, then visit the common
representative $z(A_L(x))$. Use the fixed paths in $J$ between
successive representatives. Concatenate the walk from $x$ with the
reverse of the walk from $y$ and erase cycles using a fixed rule.
Store this single simple path as $P_{xy}$. All choices, including
cycle erasure, precede the query. The edge union after erasure is
contained in the edge union before it.

\begin{procedure}{alg:forest}{Constructing all paths before the demands arrive}
\item Form the greedy spanner. Fix one shortest path in it for each
pair of vertices, using its reverse for the opposite direction.
\item At each dyadic scale choose one padded member for each vertex
and one representative per member. Fix the singleton level below
the minimum edge length.
\item For each unordered pair use the first scale at least twice its
distance. Join both chains of representatives to the common
representative at that scale using the fixed spanner paths.
\item Concatenate the two arms in opposite directions. Erase cycles
and store the result for this pair. Answer any query by taking the
union of its stored paths.
\end{procedure}

\begin{lemma}[Local count]\label{lem:local}
Call a segment a scale-$s$ segment if it goes from scale $s/2$ to
scale $s$ on the walk from one endpoint. Its length is at most
$3\alpha s$. Across \emph{all pairs}, the segments from endpoints
in any one ball $B(u,s/2)$ use at most $\tau^2$ distinct fixed paths
at that scale.
\end{lemma}
\begin{proof}
On the arm of $v$ the lower member contains $B(v,s/2)$. The upper
member contains this same ball, even at the last step from $y$,
since $d(x,y)\le L/2$ implies $B(y,L/2)\subseteq B(x,L)$.
The representatives are thus within $\alpha s/2+\alpha s$ of
one another in $G$. The stretch of $J$ gives the length bound.

If $v\in B(u,s/2)$, both members contain $u$. At either scale there
are at most $\tau$ choices of a member containing that single vertex.
Each ordered pair of choices specifies one fixed path. This proves
the count, including last steps whose common representative depends
on the partner.
\end{proof}

Geometric summation on the two arms gives
$\len(P_{xy})\le12\alpha L<48\alpha d(x,y)$.
For minimum and maximum edge weights $w_{\min},w_{\max}$ the number
of scales is $O(1+\log(Nw_{\max}/w_{\min}))$. The scale values
and sums of polynomially many input weights have polynomial bit
length. Constructing the covers, fixing shortest paths,
and explicitly listing all $\binom N2$ simple paths take polynomial
time. Even a direct table needs at most $O(N^3)$ vertex entries.

\subsection{Bounding the union cost component by component}\label{sec:charge}
Take any optimal forest after discarding unused pieces. Index its
nontrivial components by $a$, and let $W_a$ and $k_a$ denote their
weights and distinct demanded endpoint counts. Thus
$\sum_aW_a=W$, $\sum_a k_a=k$. Every demanded pair lies in one
component, but the optimal components need not equal the demand
components.

\begin{lemma}\label{lem:layer}
For demands belonging to component $a$, the cost of the union of
scale-$s$ segments is zero if $s\ge 4W_a$, and otherwise is at most
\[
        C_0\min\{k_a s,W_a\}.
\]
\end{lemma}
\begin{proof}
A pair in the component has $d(x,y)\le W_a$, so the scale cutoff
follows from \eqref{eq:meeting}. There are at most $k_a$ balls
of radius $s/2$ needed to cover its endpoints, using a ball centered
at each. Alternatively double the optimal component, traverse the
resulting walk of length $2W_a$, and start a new ball at the first
endpoint outside the current ball. Consecutive starting points
require more than $s/2$ walk length between them. This uses at most
$1+4W_a/s$ balls. Apply Lemma~\ref{lem:local} and $s<4W_a$.
\end{proof}

Summing the $k_as$ estimate over $s<W_a/k_a$ costs $O(W_a)$.
There are $O(\log(2+k_a))$ further scales before $4W_a$, each
costing $O(W_a)$. Hence
\begin{equation}\label{eq:percomp}
   \cost_P(\cD)\le C_1\sum_a W_a\log(2+k_a)
           \le C_1 W\log(2+k).
\end{equation}
This already proves the $O(\log N)$ upper bound. It also
works on any graph family with constant weak sparse cover parameters,
including every fixed excluded-minor family, by using the original
graph for the fixed shortest paths. The spanner is needed here only
for the additional bound in terms of $b$.

\subsection{When the demand graph has few components}
For $t>0$ write $J_{\le t}$ for all spanner edges of weight at most
$t$. The following use of planar spanner lightness
\cite{althofer} is included with proof.

\begin{lemma}\label{lem:prefix}
For the same table, optimum and demand graph as above,
\[
                 w(J_{\le t})\le3\bigl(W+(b-1)t\bigr).
\]
\end{lemma}
\begin{proof}
Apply Kruskal's algorithm in the same edge order and let $T$ be
the resulting minimum spanning tree (MST) of $G$. The greedy spanner contains $T$, since an edge
joining different Kruskal components also joins different components
in the current spanner. Thus $T_{\le t}$ spans the components of
$J_{\le t}$.

We recall why $w(J_{\le t})\le3 w(T_{\le t})$. For each connected
component of $J_{\le t}$ use its own plane embedding. The duals of
its edges outside the spanning tree form a tree on its faces.
Contracting the spanning tree shows dual connectivity, and Euler's
identity gives the edge count. Root the dual tree at any face and
assign each primal nontree edge to the child face on its dual edge.
Each such face is used once. A nontree edge $e$ is not a bridge,
so it lies on a simple cycle contained in that face's boundary walk.
In that cycle the last inserted edge $f$ has an alternative route
in the preceding spanner around the rest of the cycle. Acceptance
of $f$ implies cycle length greater than $3w(f)\ge3w(e)$.
Summing the assigned face perimeters gives
$3w(J_{\le t}\setminus T)\le2w(J_{\le t})$, as claimed.
Loops and parallel edges may first be removed, keeping one cheapest
edge for each adjacency.

Replace each edge weight by $\min\{w(e),t\}$. Kruskal's original edge order
is still nondecreasing, so $T$ is optimal for these capped weights.
The optimal Steiner forest, with unused vertices included as isolated
vertices, has at most $b$ components because it connects each demand
component. Adding at most $b-1$ edges connects it, at capped cost
at most $W+(b-1)t$. Hence $w(T_{\le t})$ is at most this value.
\end{proof}

Set $t=W/b$ for the analysis only. All segments of scales
$s\le t/(3\alpha)$ use only edges of $J_{\le t}$, so their entire
union costs at most $6W$. On the remaining scales apply
Lemma~\ref{lem:layer} separately to each component, summing
geometrically up to $W_a/k_a$ if necessary. This gives the stronger
estimate
\begin{equation}\label{eq:finer}
 \cost_P(\cD)\le C_2\sum_a W_a
   \log\left(2+\min\left\{k_a,\frac{bW_a}{W}\right\}\right).
\end{equation}
Indeed, after the geometric part, the ratio of largest to smallest
remaining scale is at most
$4W_a/\max\{W_a/k_a,W/(3\alpha b)\}$. The additive $O(W)$ terms
are absorbed by $\log 2$. This completes the upper bound of
Theorem~\ref{th:forest}. In particular when the demands connect
all vertices the very same table costs at most three times an MST,
since its paths all lie in $J$.

\subsection{The lower bound with no common endpoint}\label{sec:lines}
Write $[m]=\{1,\ldots,m\}$. Use a unit grid of side at least $2m$.
For each $x=(i,j)\in[m]^2$
let $x'=(i+m,j)$ and prescribe the possible pair $\{x,x'\}$.
These $m^2$ pairs constitute a matching. For a row or column $L$ of
the origin square $[m]^2$, let $\cD_L$ consist of its $m$ pairs.
A copy of $L$, its translate, and one length-$m$ connection give
\begin{equation}\label{eq:lineopt}
                    \OPT(\cD_L)\le 3m .
\end{equation}

\begin{lemma}[A charge on the actual paths]\label{lem:weightedcharge}
Orient the prescribed paths from their origins. Write $a_e$ for the
number of these paths containing edge $e$. For $0<p\le1$,
\begin{align}
 \sum_e w(e)\min\{pa_e,\sqrt{a_e}\}
      &\ge \tfrac14 m^2\log(1+pm),\label{eq:paththin}\\
 \sum_e w(e)\min\{\sqrt{a_e},1/p\}
      &\ge \tfrac1{12} m^2\log(1+\min\{m,1/p\}).\label{eq:pathdense}
\end{align}
The estimates also apply to any subset of the origins, with $m^2$
on the right sides replaced by the subset size and $a_e$ restricted
to its paths. They hold with extra vertices or edges if distances
between origins dominate their $\ell_\infty$ distances and all
designated pairs are at distance at least $m$.
\end{lemma}
\begin{proof}
At an interior point of $e$, sort the arclengths already traveled
from its $a_e$ origins as $t_1\le\cdots\le t_{a_e}$. The first $j$
origins have pairwise distance at most $2t_j$ by concatenating partial
paths at that point. Their integer coordinates give
\[
 j\le(2t_j+1)^2,\qquad
 \sum_{j=1}^{a_e}\frac{1}{1+t_j}\le\sum_{j=1}^{a_e}\frac2{\sqrt j}
                 \le4\sqrt{a_e}.
\]
At arclength $t$ charge $p/(1+pt)$ per unit of length. The summed
rate at the point is at most both $pa_e$ and $4\sqrt{a_e}$.
Integrate edge by edge. Each path has length at least $m$, which
proves \eqref{eq:paththin}. Alternatively charge $1/(1+t)$ only up
to length $1/p$. At most $(2/p+1)^2$ origins contribute, so the
summed rate is at most both $4\sqrt{a_e}$ and $12/p$. Integration
gives \eqref{eq:pathdense}.
\end{proof}

\begin{proof}[Lower bound in Theorem~\ref{th:forest}]
Choose $L$ uniformly among the $2m$ lines. For edge $e$, suppose
the $a_e$ origins occupy $u_e$ rows and $v_e$ columns. These origins
lie in their Cartesian product, so $u_ev_e\ge a_e$. Consequently
\[
 \Pp[e\text{ is bought}]=\frac{u_e+v_e}{2m}\ge\frac{\sqrt{a_e}}m .
\]
It follows from \eqref{eq:paththin} at $p=1$ and
\eqref{eq:lineopt} that
\[
 \E_L\frac{\cost_P(\cD_L)}{\OPT(\cD_L)}
   \ge \frac1{3m^2}\sum_e w(e)\sqrt{a_e}
   \ge \frac1{12}\log(1+m).
\]
In particular the argument charges each bought edge only once.
For a square of side $M$ take $m=\lfloor M/2\rfloor$.
For an arbitrary sufficiently large $N$ take $M=\lfloor\sqrt N\rfloor$
and attach unused vertices by a pendant path. The distribution on
lines is independent of the prescribed paths, so averaging over any
random table gives one fixed line with the same expected lower bound.
For a deterministic table a witness can be found by checking the
union costs of these $2m$ explicit queries and taking the largest.
\end{proof}

\subsection{Sharp dependence on the demand parameters}\label{sec:sharp}
Here worst case means the supremum over graphs of the indicated size,
followed by the best table and then the worst admissible query on that
graph. All upper bounds below hold for the same table, without knowledge
of the parameters. Each lower bound holds against randomized
preprocessing with the expectation taken for a fixed query.

\begin{theorem}[Weighted planar graphs]\label{th:weighted}
For every feasible $N,k,b$ with $k\ge2$, the optimal worst-case factor
at those parameters is
\[
                   \Theta(\log(2+\min\{k,b\})).
\]
The lower bound can use acyclic demand graphs. In particular for
even $N$ it is $\Omega(\log N)$ even for perfect matchings.
For $1\le q\le\binom N2$ distinct unordered demands the corresponding
factor is
\[
 \Theta(\log(2+\min\{q,N-L_q+1\})),\qquad
 L_q=\min\left\{j\in\mathbb Z_{>0}:\binom j2\ge q\right\}.
\]
\end{theorem}
\begin{proof}
Let $c=b-(N-k)$ be the number of nonsingleton demand components.
Feasibility means $1\le c\le\lfloor k/2\rfloor$. In the constructions
below, unless otherwise specified, extra vertices are leaves of weight $1/N$ at a corner of a
$2m$ by $m$ grid. This rectangle consists of the two
translated blocks. The line queries and their proof work unchanged inside it.
The grid distances remain unchanged. The two lines in
\eqref{eq:lineopt} can be joined to the corner at cost at most $4m$.
All pendant edges together cost at most one. Thus a
network of cost $O(m)$ suffices for all the demands described below.
We may assume the desired logarithm is larger than an absolute
constant, since every feasible solution costs at least the optimum.

\hd{Many unused vertices}
If $N-k\ge b/2$, set
$m=\lfloor\min\{k/2,\sqrt{N-k}/2\}\rfloor$.
There is room for $k-2m$ extra demanded leaves outside the grid.
Use the $m$ pairs of a random line and these leaves as the $k$
endpoints. If $c\le m$, merge the $m$ pair components into $c$
by adding demands between components, then attach each demanded
leaf to one component by a demand. If $c>m$, partition the $k-2m$
leaves into $c-m$ groups of size at least two and demand a tree
within each group. The inequality $k\ge2c$ guarantees enough leaves.
These operations preserve the hard pairs. Here $\log(1+m)$ is
$\Omega(\log(2+\min\{k,b\}))$ in the unbounded range.

\hd{Many nonsingleton components}
Otherwise $c>b/2$. Set $m=\lfloor\sqrt c/2\rfloor$.
Attach a distinct new leaf by an edge of weight $1/N$ to each of the $2m^2$ vertices
in the two translated $m$ by $m$ blocks. For the $m$ selected pairs
demand both the pair itself and the pair of leaves attached to its endpoints.
For every unselected pair demand that each endpoint connect to
its own leaf. This uses exactly $4m^2$ endpoints in $2m^2$ components.
Use $k-4m^2$ other corner leaves to form $c-2m^2$ more components,
each of size at least two, with a tree of demands in each.
There is room since $2m^2<c$ and $k\ge2c$. The rectangle and its
attached leaves account for exactly $4m^2$ vertices. Leave the
remaining $N-k$ corner leaves unused. The selected lines
require their grid connection, while the unselected endpoints need
only their incident pendant edges. Thus the optimum is still $O(m)$,
allowing these latter edges to be separate components. The lower
bound follows from $m=\Theta(\sqrt b)$. When $k=2c=N$, all the
demand components have size two.

\hd{Exactly $q$ demands}
For the upper bound $k\le2q$. If the component sizes of $(V,\cD)$
are $n_i$, then
\[
 q\le\sum_i\binom{n_i}2\le\binom{N-b+1}2 .
\]
The last inequality follows by concentrating all the excess
$n_i-1$ in one component. Thus $b\le N-L_q+1$.
For the converse choose $m=\lfloor\min\{q,\sqrt{N-L_q}/2\}\rfloor$
and reserve $L_q$ corner leaves. Query the $m$ hard pairs and
$q-m$ distinct pairs among the reserved leaves. All can be served
at cost $O(m)$, and the logarithm of $1+m$ has the asserted order
when the displayed factor is unbounded.
\end{proof}

\subsection{Exact cardinalities on a unit square grid}\label{sec:gridforest}
Write $N=M^2$ with $M\ge2$. Here $2\le k\le N$ and
$1\le q\le\binom N2$. No extra vertices or nonunit weights are needed.

\begin{theorem}[Unit grid]\label{th:gridforest}
For exactly $k$ distinct endpoints the optimal worst-case factor is
$\Theta(\log(2+\min\{k,N/k\}))$. For exactly $q$ distinct demands
it is $\Theta(\log(2+\min\{q,N/\sqrt q\}))$. The first lower bound
uses matchings whenever $k$ is even.
\end{theorem}
\begin{proof}
For the upper bounds use the construction of Section~\ref{sec:routes}
with the original grid in place of $J$. The greedy $2$-spanner in
fact keeps every unit grid edge, since any replacement walk has
length at least three. For any scale $1\le s\le 4\diam G$ the whole
grid can be covered by $O(N/s^2)$ balls of radius $s/2$. For example,
use blocks of side $\lfloor s/4\rfloor+1$ in sites, clipped at the
boundary and centered at a corner. Lemmas~\ref{lem:local}
and~\ref{lem:layer} give total cost at most
\[
 C\sum_{s\ {\rm dyadic},\ 1\le s<4W}\min\{ks,W,N/s\}.
\]
The estimates $ks$ below $W/k$ and $N/s$ above $N/W$ each sum to
$O(W)$. Since $W\ge k/2$ by counting the nontrivial tree components,
the ratio of the endpoints of the remaining range is at most
$\min\{4k,Nk/W^2\}\le4\min\{k,N/k\}$. For $q$ pairs use
$\sqrt{2q}\le k\le2q$.

For the lower bounds put $m=\lfloor M/2\rfloor$ and use the fixed
translated matching of Section~\ref{sec:lines}.
We first construct, for each $1\le p\le m^2$, a random matching of
exactly $p$ demands with optimum at most $C(m+p)$ and expected
prescribed cost at least
\begin{equation}\label{eq:pairs}
        c(m+p)\log(2+\min\{p,m^2/p\}).
\end{equation}
Padding to $p$ whenever needed uses unused origins in the order of a
fixed row-by-row serpentine traversal of $[m]^2$. The selected padding
origins lie in the first $p$ positions, since the initially sampled
origins count toward $p$. Those two translated traversal prefixes and
a constant number of grid connections to the sampled lines cost
$O(m+p)$ in addition to the line cost.

\hd{If $p\le m$}
Choose one of the $2m$ lines uniformly and sample $p$ distinct origins
uniformly on it. Put $\rho=p/m$. For any edge let $n_i,n'_j$ count
its $a=a_e$ origins in rows and columns. A line with $n$ such origins
is hit with conditional probability at least $1-\exp(-\rho n)$,
by sampling without replacement. Hence the purchase probability is
at least
\[
 \frac{c_0}{m}\left(\sum_i\min\{1,\rho n_i\}
               +\sum_j\min\{1,\rho n'_j\}\right)
 \ \ge\ \frac{c_1}{m}\min\{\rho a,\sqrt a\}.
\]
If at least half the origins have a row or column with count at most
$1/\rho$, those lines contribute at least $\rho a/2$. Otherwise
the product of the numbers of rows and columns with count above
$1/\rho$ is at least $a/2$. This proves the inequality.
Now \eqref{eq:paththin} with parameter $\rho$ gives
$\Omega(m\log(1+p))$ in expectation.

\hd{If $p>m$}
Set $h=\lfloor p/m\rfloor$ and choose $h$ distinct full rows or $h$
distinct full columns uniformly, with either direction equally likely.
Pad as described above. The chosen lines and their translates cost
$O(hm)$ to join, using one perpendicular segment in each block and a
bridge. One direction has at least $\sqrt{a_e}$ lines meeting the
edge's origins, so with $\rho=h/m$ the hit probability is at least
$c_2\min\{1,\rho\sqrt{a_e}\}$. Apply \eqref{eq:pathdense} to obtain
$\Omega(hm\log(1+m/h))$, proving \eqref{eq:pairs}.

For $k$ endpoints take $p=\lfloor k/2\rfloor$. If $p>m^2$ the
target is bounded, so any matching on $2p$ sites suffices, with
one more site attached by a demand for odd $k$. Otherwise take
the matching constructed above. For odd $k$ add a demand from a
used site to an unused neighbor. Such an edge exists by connectivity.
It increases the optimum by at most one. In the range $p\le m^2$,
$k=\Theta(p)$ and $N=\Theta(m^2)$, so the logarithm in
\eqref{eq:pairs} has the required order.

For exactly $q$ pairs choose
\[
 p=\begin{cases}
    \min\{q,m\},&q\le m^2,\\
    \lceil\sqrt q\rceil,&q>m^2 .
   \end{cases}
\]
If $p>m^2$, then $N/\sqrt q=O(1)$ and the trivial lower bound
suffices. In both remaining ranges take the matching of size $p$
above and add $q-p$ distinct unused demands among the first $L_q$
sites of a fixed serpentine traversal of the full grid. At least
$\binom{L_q}2-p\ge q-p$ such demands are available. They cost at
most $L_q-1=O(\sqrt q)$ in the comparison network and cannot
decrease the prescribed cost. For $q\le m^2$, this extra cost is
$O(m)$ and $\min\{q,N/\sqrt q\}\le p^2$, so \eqref{eq:pairs}
gives the requisite logarithm. For $q>m^2$ the extra cost is
$O(p)$, and $\min\{p,m^2/p\}=m^2/p=\Theta(N/\sqrt q)$.
This proves both lower bounds.
\end{proof}

\subsection{Many simultaneously expensive queries}\label{sec:menu}
Even allowing a choice among many complete tables after seeing the
query gives limited help. The following argument also explains why
the expectation in the lower bound cannot be attributed solely to
very rare, exceptionally costly lines.

\begin{theorem}\label{th:menu}
For an integer $1\le h\le m$, there is a distribution on submatchings
of the translated matching of Section~\ref{sec:lines}, each with at most $hm$ demands, such that for
every fixed table $P$,
\[
 \Pp\left[\frac{\cost_P(\cD)}{\OPT(\cD)}
       <\frac1{3072}\log(1+m/h)\right]\le \exp(-h/32).
\]
In particular, for any list of $B$ tables one may take
$h=\lceil32\log(2B)\rceil$ whenever $h\le m$. Some single demand set
then forces the stated loss for every table on the list. Even
$B=\lfloor\exp(N^\delta)\rfloor$ tables, for any fixed
$0<\delta<1/2$, leave an $\Omega_\delta(\log N)$ lower bound on
square grids.
\end{theorem}
\begin{proof}
Draw $h$ lines independently and uniformly with replacement from the
$2m$ lines, and take the union of their demands. By serving each line
separately the optimum is at most $3mh$. Set
\[
       R=m/h,\qquad D=\log(1+R),\qquad A=mhD/1024 .
\]
Suppose the edge set $U$ selected in earlier draws has cost below
$A$. Let $\mathcal L$ be the set of lines whose paths increase
the cost of $U$ by less than $mD/64$. We claim that $\mathcal L$
contains fewer than half the rows or fewer than half the columns.

Otherwise let $F$ consist of the intersections of rows in
$\mathcal L$ with columns in $\mathcal L$. There are at least
$m^2/4$ such origins. Charge just
their paths at rate $1/(1+t)$ for the first $R$ units of travel.
Their total charge is at least $m^2D/4$. By the pointwise calculation
in Lemma~\ref{lem:weightedcharge}, charge on $U$ is at most
$12R\,w(U)<12m^2D/1024$. Thus the charge outside $U$ exceeds
$m^2D/8$. Writing $a_e(F)$ for the number of these paths using $e$,
the same calculation gives
\[
        \sum_{e\notin U} w(e)\sqrt{a_e(F)}>m^2D/32.
\]
Each such edge occurs in at least $2\sqrt{a_e(F)}$ of the lines
in $\mathcal L$, counting rows and columns together. Their marginal costs
therefore sum to more than $m^2D/16$. The definition of $\mathcal L$ bounds the sum by
$2m\cdot mD/64$, a contradiction.

Consequently until $A$ is reached each new draw has conditional
probability at least $1/4$ of contributing $mD/64$ or more.
Count these draws as successes, and count all draws after reaching
$A$ as successes as well. The count dominates a binomial variable
with parameters $h,1/4$, by realizing conditional successes with fresh
independent uniforms. If the final cost is below $A$, there were
fewer than $h/16$ successes. The Chernoff bound at $h/8$ gives
probability at most $\exp(-h/32)$. Division by $3mh$ and a union
bound over the list finish the proof. For the last assertion,
$m=\lfloor\sqrt N/2\rfloor$ and $\log(1+m/h)=\Omega_\delta(\log N)$.
\end{proof}

The list guarantee permits selecting one entire table. It does not
hold by this proof if a different table may be selected for each
demand in the same query.

\section{Fixed paths to a prescribed root on the grid}\label{sec:singles}
The matching construction keeps the endpoints distinct. We next
give a separate argument that works at every prescribed root.
In particular, the lower bound does not rely on the freedom to
use unrelated sink vertices.

\begin{theorem}\label{th:single}
On the unit grid $[m]^2$ with $m\ge2$ and $n=m^2$, fix any root $o$. For a uniformly random
row or column $L$, demand a path from each vertex of $L$ other than
$o$ to $o$. For every fixed path system the expected ratio
of the union cost to the optimum over $L$ is $\Omega(\log m)$.
The same conclusion holds in the metric closure of the unit grid.
\end{theorem}
\begin{proof}
Set $P_o$ to the empty path. Orient each path toward the root, and
let $a_e$ count the origins using edge $e$. Each path from $x$ has
length at least $D_x=\|x-o\|_\infty$ by the triangle inequality.
At a point reached after distance $t$ charge $1/(1+t)$ per unit
length, just as in Lemma~\ref{lem:weightedcharge}. Its pointwise
estimate did not use the destinations, so
\[
   4\sum_e w(e)\sqrt{a_e}\ \ge\ \sum_{x\in[m]^2}\log(1+D_x)
                       \ =\ \Omega(m^2\log m).
\]
The inequality integrates the pathwise charges. For the last estimate,
an absolute fraction of the sites lie outside the square of radius
$m/4$ about $o$. The origins using $e$ occupy at least $2\sqrt{a_e}$
rows and columns in total by the product bound. Thus $e$ is bought
with probability at least $\sqrt{a_e}/m$. The expected cost is
$\Omega(m\log m)$. The line and a perpendicular connection from the
root have total length at most $2(m-1)$. They serve every query,
proving the ratio. A metric edge may be realized by one fixed
shortest grid path everywhere it occurs. Erase cycles from the
resulting walks. Expansion and cycle erasure cannot increase the
union cost, and every grid comparison tree is a metric solution of
the same weight. This proves the lower bound before expansion.
\end{proof}

The distribution on lines is independent of the prescribed paths.
Averaging in the opposite order proves that every distribution over
path systems admits a fixed query with the stated expected loss.
Restricting the planar construction to root pairs gives a matching
upper bound. For a root query on $k$ vertices including the root,
the number of demand components including isolates is $n-k+1$.
Thus the single planar table also guarantees
$O(\log(2+\min\{k,n-k+1\}))$ for all these queries.

\section{A superlogarithmic lower bound for universal TSP}\label{sec:generalT}
\subsection{The worst-case ratio of a cyclic order}
For a finite metric $(X,\delta)$, let $\OPT(S)$ be the length of a shortest
cyclic tour of $S\subseteq X$, with value zero for at most one point.
For two points we count both legs. Given a cyclic order $\pi$ of $X$, let
$\ell_\pi(S)$ be the length after deleting every point outside $S$ and
taking distances between consecutive remaining points, including the
closing step. The simultaneous ratio is
\[
 A(\pi)=\max_{S\subseteq X,\ |S|\ge2}\frac{\ell_\pi(S)}{\OPT(S)}.
\]
The order precedes the choice of $S$. Gupta, Hajiaghayi and R\"acke
\cite[Theorem~4.2]{ghr} state an $O(\log^2 n)$ guarantee in
this model.

\begin{theorem}\label{m03-thm:main}
For all sufficiently large $n$, some $n$-point Euclidean metric satisfies
\[
 \min_{\pi} A(\pi)\ \ge\ c\,\frac{(\log n)^{3/2}}{(\log\log n)^2}
\]
for an absolute $c>0$. The same bound holds on some connected unweighted
$n$-vertex graph with its shortest-path distances. Each instance can
be supplied with a distinguished site $o$ such that every order has
a witnessing subset containing $o$.
\end{theorem}

This bound also applies to the expectation of the maximum after random
preprocessing. Its proof allows the bad subset to depend on the realized
order. It gives no such conclusion for an adversary committed to its subset
before preprocessing.

\head{Idea}
We use the grid of mesh $d^{-5}$ in $[0,32]^d$. An order on it gives
each point a label and a color. Each label class is covered by $\exp(c_0d)$
unit balls for a small absolute $c_0$. There are $H=O(\log d)$ colors.
Within each color, a set of tour length $L$ has $O(A(1+L))$ distinct
labels. The color records a depth of a nested subdivision of the order.
Taking the union bound over colors at this stage would cost $H$.

We instead keep the colors separate. Group nearby points of a common
color into families at dyadic sizes $s$. We perturb the choice of each family
by applying independent random perturbations to the labels. Two properties of the resulting
map into $\mathbb R^d$ matter. Up to explicit weights, the
derivative contribution from size $s$ has rank $O(Hs)$ and
nuclear norm $O(A/\sqrt{s})$. At $s\approx d/H$ these estimates give the threshold
$A\asymp d^{3/2}/\sqrt H$. A singular-value argument sums the bounds over
all sizes without another logarithm. The image must still contain the
inner cube by the Brouwer fixed-point theorem.

\subsection{A labeling lemma for an arbitrary metric}
A labeling assigns one label to each point of $X$. The points
with a given label form its \emph{label class}. Each label has a
color, inherited by every point in its class. Write $\lab(S)$ for
the labels represented in $S$ and $X_t$ for the set of points of
color $t$.
\begin{theorem}\label{m03-thm:label}
Let $(X,\delta)$ have $n\ge2$ points and diameter $D$. Fix an order of
ratio $A$, a radius $0<r\le D$ and an integer $m\ge100$. Put
$J=1+\lceil\log n/\log m\rceil$ and suppose $10J\le m$.
There is a single labeling using colors from $0,\ldots,J$ such that
each label class is covered by at most $4m^{12}$ balls of radius $2r$, and
for every $t$ and every nonempty $S\subseteq X_t$,
\begin{equation}\label{m03-eq:inc}
 |\lab(S)|\le C(A/r)(D+\OPT(S)).
\end{equation}
\end{theorem}
Here and below $C$ denotes an absolute constant which can increase.
The existence argument does not require an efficient way to find the labeling.

\subsubsection{Stopping depths and interval covers}
Fix a linearization of the order. For a probability vector $\mu$ on $X$
associate to $x$ the mass interval
$[\sum_{y<x}\mu_y,\sum_{y\le x}\mu_y]$. Its midpoint
$u_x=\sum_{y<x}\mu_y+\mu_x/2$ is the position of $x$.
At depth $j=0,\ldots,J$, use the closed intervals of length
$b_j=m^{-2j}$ in the regular subdivision of $[0,1]$.
A point $x$ can stop at depth $j$ if some such interval $I$ contains $u_x$
and satisfies
\begin{equation}\label{m03-eq:stop}
 \sum_{v:\ u_v\in I,\ \delta(v,x)\le r}\mu_v\ \ge\ b_jm^{-12}.
\end{equation}
This is closed in $\mu$. The nonnegative summands are upper semicontinuous,
and the list of intervals is finite. Let $R_j$ be the points that could
not stop at any earlier depth, so $R_0=X$ and $R_{J+1}$ is the final
unresolved set. Membership in $R_j$ is open in $\mu$.

At the first possible stop, use any witnessing interval as the label
and its depth as the color. For any given label take a maximal collection of
its points at pairwise distances greater than $2r$. Their closed $r$-balls
are disjoint. The mass in the interval coming from atoms of size at most
$b_j$ is at most $2b_j$, since the corresponding mass intervals have
disjoint interiors and lie in the interval enlarged by $b_j/2$ on both
sides. At most one larger atom has midpoint in the interval. At most
one selected ball can contain it. By \eqref{m03-eq:stop} there are at most
$2m^{12}+1$ selected points, and their $2r$-balls cover the label class.

For $1\le j\le J$ let $h_j(\mu,T)$ be the fewest closed depth-$j$
intervals covering the positions of $T\cap R_j$. This is lower
semicontinuous in $\mu$. Indeed, along a convergent sequence all points
of the limiting $T\cap R_j$ eventually remain present. Pass to a
subsequence realizing the lower limit with the same minimizing family of
intervals. By closedness they cover the limiting positions.
The number of actual labels at depth $j$ hit by $T$ is at most $3h_j(\mu,T)$,
since a depth-$j$ interval meets at most three at that depth, including itself.

\subsubsection{Dual bounds at a fixed depth}
Fix $\mu$ for now. For each $1\le j\le J$ we prove there exist dual variables
$z_{j,x}\ge0$ with
\begin{equation}\label{m03-eq:prices}
 \mu\cdot z_j\le 1/m,\qquad
 h_j(\mu,T)\le C_1(A/r)(D+\OPT(T))+\sum_{x\in T}z_{j,x}
 \quad(\varnothing\ne T\subseteq X).
\end{equation}
Assign each midpoint to one interval of the regular subdivision by
taking the interval to the right at ties, except at $1$ where we take
the last interval. This rule gives nested assigned intervals. Let $Z=R_j$, $b=b_j$
and, for $T\subseteq Z$, let $h(T)$ count the distinct depth-$j$ intervals
assigned to points of $T$. Then $h_j(\mu,T)\le h(T)$. For $x\in Z$,
\begin{equation}\label{m03-eq:small}
 \mu_x\le\sum_{\substack{v:\ \text{same parent interval as }x\\
                     \delta(v,x)\le r}}\mu_v
 < b_{j-1}m^{-12}=b m^{-10}.
\end{equation}

Take nonnegative weights $\lambda_T$ on nonempty subsets of $Z$ with
$\sum_{T\ni x}\lambda_T\le\mu_x$. Write
\[
 \rho=\sum_T\lambda_T h(T),\qquad
 Q_0=\sum_T\lambda_T(D+\OPT(T)).
\]
We show $\rho-C_1(A/r)Q_0\le1/m$. Suppose $\rho\ge1/m$, since otherwise
the assertion follows immediately. For each $T$ and each interval
assigned to at least one point of $T$, mark one such point of $T$
as a representative with mass $\lambda_T$. At any $x$ the total
marked mass is at most $\mu_x$. Within each interval take the assigned
points in order from left to right. Form successive blocks by
taking the longest remaining initial segment of marked mass at
most $\rho b$. By \eqref{m03-eq:small}, all but the last in each
assigned interval have mass at least $\rho b/2$. There are at most $3/b$ blocks,
as the total marked mass is $\rho$.

In each of two independent collections draw independent Poisson numbers
of copies of each $T$, with means $\lambda_T/(\rho b)$. A block of
marked mass $a_B$ contains a representative from one collection with probability
$1-\exp(-a_B/(\rho b))$ since one copy contributes at most one mark to it.
For $0\le u\le1$, $1-\exp(-u)\ge(1-\ee^{-1})u$. By Cauchy--Schwarz
the expected number of blocks represented in both collections is at least
\[
 (1-\ee^{-1})^2\sum_B (a_B/(\rho b))^2
 \ \ge\ \frac{(1-\ee^{-1})^2}{3b}.
\]
The expected number of pairs of sampled points from opposite collections
at distance at most $r$ in a common parent interval is at most
\[
 \frac{1}{(\rho b)^2}
 \sum_{x\in Z}\mu_x
 \sum_{\substack{v\in Z:\ \text{same parent as }x\\\delta(v,x)\le r}}
 \mu_v
 \ \le\ \frac{m^{-10}}{\rho^2 b}.
\]
This includes coincident pairs. Among the blocks represented in both
collections discard those containing such a pair. At least $c/b$
blocks remain in expectation.
In each remaining block, two points occur at distance greater than $r$.
The intervening part of the restricted linear order costs at least $r$.
These portions have disjoint steps, so the expected shortcut tour costs
at least $cr/b$.

The expected optimum of the union is at most $2Q_0/(\rho b)$ by
concatenating the sampled tours, including singletons, with one link of
length at most $D$ per copy and shortcutting. Applying the ratio $A$
for each realization proves $\rho\le C_1(A/r) Q_0$.
Finite linear programming duality now proves \eqref{m03-eq:prices} for
$h$ on $Z$. Indeed, maximizing
$\sum_T\lambda_T(h(T)-C_1(A/r)(D+\OPT(T)))$ under the stated
point capacities is dual to minimizing $\sum_{x\in Z}\mu_x z_{j,x}$
with nonnegative dual variables covering each signed coefficient.
Extend dual variables by zero and restrict a general $T$ to $T\cap Z$,
which cannot increase its optimum. The empty intersection needs no dual variable.

\subsubsection{A single measure with uniformly bounded dual variables}
The total $\mu$-mass of $R_{J+1}$ is less than $1/m$, since a remaining
point has mass less than $b_J m^{-12}$ and $n b_J\le1$.
Use an additional dual variable $z_{J+1,x}\ge\mathbf 1_{\{x\in R_{J+1}\}}$ with
$\mu\cdot z_{J+1}\le1/m$. Let $\mathcal Z(\mu)$ consist of all arrays
$(z_1,\ldots,z_{J+1})$ satisfying these conditions and \eqref{m03-eq:prices}
in the box $[0,n]^{(J+1)n}$. Truncation at $n$ preserves every covering
constraint because the required lower bound on each sum of dual
variables is at most $n$. It cannot
increase a weighted sum with nonnegative coefficients. This correspondence has nonempty
compact convex values and closed graph by lower semicontinuity of $h_j$
and the unresolved indicators.

On the product of the probability simplex with the box, consider
\[
 (\mu,z)\ \longmapsto\
 \operatorname*{argmax}_{\nu\ \text{in the simplex}}\;
           \nu\cdot\Big(\sum_{j=1}^{J+1}z_j\Big)
 \quad\times\quad\mathcal Z(\mu).
\]
It has closed graph and nonempty compact convex values in a compact
convex set. Kakutani's fixed-point theorem gives a point satisfying
\[
 \max_x\sum_j z_{j,x}=\sum_j\mu\cdot z_j\le(J+1)/m\le1/4 .
\]
Consequently no point is unresolved. Fix any of the first-stop assignments
at this measure. For nonempty $S\subseteq X_t$, $t\ge1$, keep one point
per label to obtain $T$. By \eqref{m03-eq:prices},
\[
 |\lab(S)|=|T|\le3h_t(\mu,T)
 \le3C_1(A/r)(D+\OPT(S))+3|T|/4 .
\]
Depth zero has only one label. This proves Theorem~\ref{m03-thm:label}.

\subsection{A geometric lower bound with several colors}

Let $Q=[0,32]^d$ and $X=Q\cap(d^{-5}\mathbb Z)^d$. Use
$\OPT_2$ for Euclidean tour length. We write $\nuc{M}$ for the nuclear
norm of a matrix, the sum of its singular values.
\begin{theorem}\label{m03-thm:grid}
There are absolute $c_0,c>0$ with the following property for all
sufficiently large $d$. Give the grid points one label each with
$1\le H\le d^{1/2}$ colors. Suppose that the points of each label
are covered by at most $\exp(c_0d)$ Euclidean unit balls, and
\begin{equation}\label{m03-eq:color}
 |\lab(S)|\le a(1+\OPT_2(S)) \quad
 \text{for each color and each nonempty subset $S$ of that color}.
\end{equation}
Then $a\ge c d^{3/2}/\sqrt H$.
\end{theorem}
We may suppose $1\le a\le d^{3/2}$. Put $s_j=2^j$,
$j_0=\lceil\log_2(d/H)\rceil$ and, for $j\ge0$,
\[
 w_j=2^{|j-j_0|/16},\qquad
 \epsilon_j=\eta/w_j,\qquad r_j=\eta s_j/(a w_j).
\]
Choose an absolute $\eta>0$ small enough that $\sum_{j\ge0}\epsilon_j<1/100$.
Define $t_0=1$, $L_0=0$, $t_{j+1}=(2-\epsilon_j)t_j$ and
$L_{j+1}=2L_j+4r_j$. Dividing through by $s_{j+1}$ gives
$t_j\ge0.99 s_j$ and $L_j\le0.02s_j/a$.

\subsubsection{Families at a fixed level and their overlap}
At level $j$, a family consists of at most $s_j$ points of one color
meeting at least $t_j$ labels, a center $z\in Q$, and a finite Euclidean
tree of length at most $L_j$ containing $z$ and all these points.
Steiner points are allowed. At the least $J'$ with $s_{J'}\ge4a$
there is no such family. Doubling the tree would give
\[
 0.99s_{J'}\le a(1+2L_{J'})\le a+0.04s_{J'},
\]
a contradiction. At each color and level $j<J'$ take a finite
$r_j/100$-net of the set of admissible centers, with net points in this set, and
retain a witnessing family for each. Total boundedness suffices. We
omit empty classes.

At any $x\in Q$ there is a color with a level-zero center within $r_0$,
since $\sqrt d\,d^{-5}\le r_0$. In this color take the largest $j$
with an admissible center within $r_j$ of $x$. Any two families of this
color and level with centers within $2r_j$ of $x$ must share at least
$\epsilon_jt_j$ labels. Otherwise the union has at least $t_{j+1}$
labels and at most $s_{j+1}$ points. Join the two centers to $x$,
paying at most $4r_j$, and prune cycles. This gives a level-$(j+1)$
family centered at $x$, contrary to the choice of $j$.

\subsubsection{Derivative bounds from independent label perturbations}
Fix one nonempty class (color $t$, level $j$), and abbreviate
$s=s_j$, $r=r_j$, $\epsilon=\epsilon_j$. For each label $i$ of this
color draw an independent perturbation $g_i$ with density
$f(u)=\cos^2(\pi u/2)$ on $[-1,1]$, zero outside. For the finitely many
retained families $P$ of this class, with centers $z_P$ and label sets
$\lab(P)$, define
\[
 F(x,g)=\max_P\left\{\sum_{i\in\lab(P)}g_i-\frac{8s}{r}\norm{x-z_P}\right\}.
\]
Select the first maximizer $P(x,g)$. Every maximizing center is within
$r/4$ more than the distance to the nearest retained center, since every
sum of perturbations lies in $[-s,s]$.
Put $b_i(x)=\Pr(i\in\lab(P(x,g)))$.

\begin{lemma}\label{m03-lem:derivative}
These functions are Lipschitz, $\sum_i b_i\le s$, and almost everywhere
\[
 \sum_i\norm{\nabla b_i}^2\le (8\pi s/r)^2 .
\]
\end{lemma}
\begin{proof}
The sum of the inclusion probabilities is the expected number of
distinct labels in the selected family, which is at most $s$.
Distinct label sets
tie with probability zero for fixed $x$. Hence the partial derivative
of $F$ in $g_i$ equals the inclusion indicator almost surely.
With $\xi_i=-f'(g_i)/f(g_i)$, integration by parts gives
$b_i(x)=\E[\xi_i F(x,g)]$. The boundary term vanishes and the maximum
is Lipschitz in the perturbation. The scores are centered and independent.
Since $\int_{-1}^1 (f')^2/f=\pi^2$, the variables $\xi_i/\pi$
are orthonormal in $L_2$ of the joint distribution of the perturbations.

For fixed $g$ the function of $x$ is $8s/r$-Lipschitz. This and the
integrability of $\xi_i$ imply that $b_i$ is Lipschitz. By almost
everywhere differentiability, Fubini and dominated convergence on
coordinate difference quotients,
$\nabla b_i(x)=\E[\xi_i\nabla_xF(x,g)]$ for almost every $x$.
Bessel's inequality for each coordinate, followed by summation, gives
\[
 \sum_i\norm{\nabla b_i}^2
 \le \pi^2\E\norm{\nabla_xF}^2\le(8\pi s/r)^2.\qedhere
\]
\end{proof}

Let $\chi_{tj}(x)$ be a cutoff in the distance to the nearest
retained center, one up to $1.1r$, zero from $1.5r$ on, and linear
between these distances. Where $\chi_{tj}>0$, the centers of all maximizing families are
within $2r$ of $x$. For the color and maximal level selected at $x$
in the preceding subsection, $\chi_{tj}=1$ by the net property.
Two independently selected maximizing families share at least $\epsilon t_j$ labels, giving
$\sum_i b_i^2\ge\epsilon t_j$ there.

Fix a $C^1$ cutoff $\varphi$ with values in $[0,1]$, zero up to $1/8$,
one from $1/4$ on, and bounded derivative. Within each class define
\[
 v_i=s^{-1}b_i^2\varphi(b_i/\epsilon),\quad
 U=\sum_i v_i,\quad q_{tj}=\chi_{tj}\varphi(U/\epsilon),
 \quad p_i=\frac{v_i}{\max\{U,\epsilon/8\}}.
\]
Class indices on $v_i,U,p_i$ are suppressed. The loss from discarding
small probabilities is at most $\epsilon\sum_i b_i/(4s)\le\epsilon/4$.
At the maximal level, $U\ge\epsilon/2$, so $q_{tj}=1$.
Thus $p_{tj}=q_{tj}/\sum_{t',j'}q_{t'j'}$ is well-defined throughout
$Q$, and the denominator is at least one.
When $q_{tj}>0$, the vector $(p_i)_i$ is a probability vector with at
most $8s/\epsilon$ positive entries. At differentiability points zero
entries have zero derivative. From Lemma~\ref{m03-lem:derivative},
\begin{align}
 \sum_i\norm{\nabla v_i}
 &\le (C/s)\sum_i b_i\norm{\nabla b_i}
 \le C\sqrt{s}/r,\nonumber\\
 \sum_i\norm{\nabla p_i}
 &\le C\sqrt{s}/(\epsilon r) \quad\text{when } q_{tj}>0.
 \label{m03-eq:norm}
\end{align}
Here we used $\sum_i b_i^2\le s$ and differentiated the normalization.
All the weight functions have Lipschitz constants polynomial in $d$.
Indeed the first bound also controls $\|\nabla U\|_2$ regardless of
the number of labels. The cutoffs have polynomial Lipschitz constants,
$H\le\sqrt d$, $J'=O(\log d)$ and all reciprocal thresholds are polynomial.
For a Lipschitz function on the cube the almost-everywhere gradient
bound gives the same Lipschitz bound by integration on almost every
parallel translate of a segment and continuity.

\subsubsection{Weighted means of covering centers}
For each label $i$ let $Z_i$ be its list of at most $\exp(c_0d)$
covering centers. Give $z\in Z_i$ probability proportional to
$\exp(-c_0d\norm{x-z}^2)$ and let $c_i(x)$ be the mean position.
Whenever $p_{tj}p_i>0$, some maximizing family contains a point of that
label. It lies within $L_j+2r_j\le1$ of $x$, so some $z\in Z_i$ is
within two. For the displayed probability law, its entropy equals
$c_0d\,\E\norm{x-z}^2$ plus the log of the normalizing sum. The entropy
is at most $c_0d$ and the logarithm of the normalizing sum is at least $-4c_0d$. It follows that
\[
 \E\norm{x-z}^2\le5,\qquad \norm{x-c_i(x)}\le3,\qquad
 \nuc{Dc_i(x)}\le10c_0d.
\]
Indeed $Dc_i=2c_0d\,\operatorname{Cov}(z)$ is positive semidefinite
and its trace is bounded by the second moment about $x$ times $2c_0d$.

Define $G_{tj}=\sum_i p_i c_i$ and $G=\sum_{t,j}p_{tj}G_{tj}$.
These maps are Lipschitz on the compact cube. We have $\norm{G(x)-x}\le3$.
Almost everywhere, $DG=A_0+\sum_j B_j+E$, where
\[
 \begin{split}
 A_0&=\sum_{t,j,i}p_{tj}p_i Dc_i,\qquad
 B_j=\sum_t p_{tj}\sum_i(c_i-x)(\nabla p_i)^{\mathsf T},\\
 E&=\sum_{t,j}(G_{tj}-x)(\nabla p_{tj})^{\mathsf T}.
 \end{split}
\]
Only active classes and entries contribute. The subtractions of $x$
use the zero derivative of the sums of the normalized weights.
Thus $\nuc{A_0}\le10c_0d$, and $E$ has rank $O(H\log d)$ and
polynomial operator norm. By the support bound and \eqref{m03-eq:norm},
\begin{equation}\label{m03-eq:bj}
 \rk B_j\le C H s_j w_j,\qquad
 \nuc{B_j}\le C\frac{\sqrt{s_j}}{\epsilon_j r_j}
 \le C\frac{a w_j^2}{\sqrt{s_j}}.
\end{equation}
The nuclear norm uses $\sum_t p_{tj}\le1$. Only the rank bound contains a factor of $H$.

\subsection{Summing the derivative bounds}
For a real $d\times d$ matrix $M$ with singular values $\sigma_i(M)$
put $\Phi(M)=\sum_i\log(1+\sigma_i(M))$.
\begin{lemma}\label{m03-lem:phi}
The function $\Phi$ is subadditive. If $\rk M\le b$ and
$\nuc M\le u$ with $b>0$, then $\Phi(M)\le b\log(1+u/b)\le u$.
\end{lemma}
\begin{proof}
Write $M$ and $N$ as sums of rank-one terms $s_i u_i v_i^{\mathsf T}$
from their singular value decompositions with unit vectors. In the $k$th
exterior power of $M+N$, Cauchy--Binet gives a sum over $k$-subsets of
the concatenated list. Each term is rank at most one with nuclear norm
at most the product of its $s_i$, since each wedge of unit vectors has
norm at most one. The nuclear norm of the exterior power is the $k$th
elementary symmetric polynomial in the singular values of $M+N$, by
the singular value decomposition. The triangle inequality thus bounds
it by the corresponding polynomial in the concatenated list. Summing
over $k=0,\ldots,d$ and including the nonnegative higher terms on the
right gives $\exp\Phi(M+N)\le\exp(\Phi(M)+\Phi(N))$.
The second claim follows by concavity of the logarithm and monotonicity
of $b\log(1+u/b)$ in $b$, including real upper bounds.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{m03-thm:grid}]
Fix $\gamma>0$ so small that $\ee\gamma<1/4$, and set
$\alpha=a\sqrt H/d^{3/2}$. For $\Phi(DG/\gamma)$ the contributions
of $A_0$ and $E$ are at most $10c_0d/\gamma$ and $O(H\log^2 d)=o(d)$.
When $j\ge j_0$, \eqref{m03-eq:bj} bounds
$\Phi(B_j/\gamma)$ by $C(\alpha d/\gamma)2^{-3(j-j_0)/8}$.
For $l=j_0-j\ge1$, the same estimates give
\[
 \rk B_j\le C d\,2^{-15l/16},\qquad
 \nuc{B_j/\gamma}\le C(\alpha d/\gamma)2^{10l/16}.
\]
By Lemma~\ref{m03-lem:phi} the sum of the contributions with $j<j_0$,
divided by $d$, is at most
\[
 C\sum_{l\ge1}2^{-15l/16}
   \log\!\left(1+C'(\alpha/\gamma)2^{25l/16}\right).
\]
This tends to zero as $\alpha\to0$ by domination by a constant times
$(1+l)2^{-15l/16}$ for $\alpha\le1$.
Choose $c_0$ and then the permitted upper bound on $\alpha$ sufficiently
small. For all sufficiently large $d$ this gives $\Phi(DG/\gamma)\le d$
almost everywhere, whence $|\det DG|\le(\ee\gamma)^d$.

For every $z\in[3,29]^d$, the map $x\mapsto z+x-G(x)$ takes $Q$ to
itself. A Brouwer fixed point gives $G(x)=z$. The area formula for
Lipschitz maps therefore gives
\[
 26^d\le\vol(G(Q))\le\int_Q|\det DG|\le(32\ee\gamma)^d,
\]
a contradiction. This proves the required lower bound on $\alpha$.
\end{proof}

\subsection{Returning to tours}
\begin{proof}[Proof of Theorem~\ref{m03-thm:main}]
On $X$ take $\delta(x,y)=\min\{1,\norm{x-y}\}$, so $D=1$. We prove the
claim even for a chosen mandatory grid point $o$.
Let $A$ be the maximum ratio on sets of size at least two containing
$o$. Both costs vanish on $\{o\}$. For every nonempty $S$ the triangle
inequality gives
\[
 \ell_\pi(S)\le\ell_\pi(S\cup\{o\})\le A(\OPT(S)+2D).
\]
In the proof of Theorem~\ref{m03-thm:label} the order guarantee was used
only on the union of sampled sets. For the mandatory-point version,
add $o$ to each sampled copy before concatenation, at extra cost at most
$2D$ per copy. When there is no copy the length is zero. This changes
$C_1$ by at most a factor three, so \eqref{m03-eq:inc} still holds. This step
retains a bound even for subsets with arbitrarily small optimum.

Take $r=1/4$ and $m=\lfloor\exp(c_0d/16)\rfloor$. For large $d$,
$4m^{12}\le\exp(c_0d)$, and the radius-$2r$ balls are Euclidean on the
grid. Since $n_d=|X|=(32d^5+1)^d$, the color count is $H=O(\log d)$.
The capped optimum is at most $\OPT_2$, so Theorem~\ref{m03-thm:label}
implies \eqref{m03-eq:color} with $a=CA$. Theorem~\ref{m03-thm:grid} gives
\[
 A\ \ge\ c\,d^{3/2}/\sqrt{\log d}
 \ \ge\ c'\,\frac{(\log n_d)^{3/2}}{(\log\log n_d)^2}.
\]

\head{Euclidean realization}
The matrix with entries $\exp(-\norm{x-y}^2/2)$ is positive semidefinite,
as follows by taking the expectation of
$\exp(\mathrm i\langle g,x-y\rangle)$ for a standard Gaussian $g$.
Real unit vectors with this Gram matrix have pairwise distances
$\sqrt{2(1-\exp(-\norm{x-y}^2/2))}$, between absolute positive constant
multiples of $\delta$. A constant distortion changes both tour costs
and optima by at most the corresponding factors, uniformly over subsets.
For arbitrary sufficiently large $n$ take the largest $d$ with $n_d\le n$,
add distinct Euclidean points, and restrict any order to the original
points. Here $\log n_{d+1}=\Theta(\log n_d)$.

\head{Unweighted graphs}
Replace every pair $x,y$ of distinct grid vertices by a path of
$\lceil d^5\delta(x,y)\rceil$ unit edges. The internal vertices are new and distinct across paths.
On the original vertices shortest distances are between $d^5\delta$ and
$2d^5\delta$, by the triangle inequality and the minimum separation.
For arbitrary sufficiently large $n$, choose the largest $d$ with
$2d^5 n_d^2\le n$, an upper bound on the constructed graph size. Add
pendant leaves at $o$ to reach $n$ and restrict the order to the grid.
The original pair distances persist and $\log n=\Theta(\log n_d)$.
\end{proof}

\section{A superlogarithmic lower bound for fixed paths}\label{sec:generalF}
\subsection{Statement and scope}
In a connected undirected graph $G$ with positive edge lengths and a
root $o$, prescribe a path $P_x$ from every vertex $x\ne o$ to $o$.
For a nonempty set $X\subseteq V(G)\setminus\{o\}$ of possible terminals, define
\[
 K=\max_{\varnothing\ne S\subseteq X}
       \frac{w(\bigcup_{x\in S} P_x)}{\OPT_G(S\cup\{o\})}.
\]
Here $w$ counts each graph edge once, and $\OPT_G$ denotes the minimum
weight of a connected subgraph spanning its argument. Erasing cycles
can only lower the numerator, so we take the paths to be simple.

\begin{theorem}\label{m02-thm:main}
For all sufficiently large $n$ there is an unweighted connected graph
on $n$ vertices with a root and a specified set $X$ of possible
terminals on which every prescribed path system satisfies
\[
 K\ \ge\ c\,\frac{(\log n)^{3/2}}{(\log\log n)^{9/2}}
\]
for an absolute constant $c>0$.
\end{theorem}

For any all-pairs prescription the adversary can use only pairs
$\{x,o\}$ with $x\in S$. The Steiner forest optimum for these demands
equals the rooted optimum in the display. Thus Theorem~\ref{m02-thm:main}
gives the same lower bound for the integral simultaneous version of
oblivious Steiner forest in Gupta, Hajiaghayi and R\"acke
\cite[Sections 1.1.1 and 1.3, Theorem 2.1]{ghr}, whose upper bound is
$O(\log^2 n)$. This also bounds the expectation of the worst ratio after
random preprocessing. Our adversary chooses the demands after seeing
the paths.

\head{Idea}
We group prefixes into families according to their union length and
the cost of joining their initial vertices. At every point of a large
cube, two sufficiently nearby families at the largest available level
must share substantial edge mass. A convex minimization selects a
distribution of families, balancing their expected squared distance
from that point against their expected overlap. We use the positions of
edges having appreciable probability to define a map near the identity.
These positions admit a short tour. Differences along that tour bound
one side of a determinant expansion, and the curvature of the
minimization controls the other side after integration.

\subsection{A grid and families of prefixes}

Let $d$ be large, $Q=[0,32]^d$, $h=d^{-6}$ and $X=Q\cap(h\mathbb Z)^d$.
Use Euclidean distances, with $\norm{\cdot}$ denoting the Euclidean norm.
Make a complete graph on $X$, rounding every distance up to a multiple
of $h$. Attach a separate unit spoke from each grid vertex to $o$.
Replace each edge, including each spoke, by a path of edges of length
$h$. The internal vertices are new and distinct across paths. Scaling by $1/h$ gives an unweighted graph
on $n_d$ vertices, where
\[
 \log n_d=\Theta(d\log d)
\]
by $|X|=(32d^6+1)^d$ and the polynomial bound on pieces per edge.
Work before scaling. Let $R_x$ consist of the edges in the first unit of
$P_x$, with each edge $e$ having weight $w_e=h$. For $S\subseteq X$ put
\[
 R(S)=\bigcup_{x\in S}R_x,\qquad M(S)=\sum_{e\in R(S)}w_e.
\]
If a Euclidean tree of length $L$ with vertices in $X$ contains $S$, then
\begin{equation}\label{m02-eq:comp}
 M(S)\le K(1+2L).
\end{equation}
Indeed rounding multiplies nonzero distances by at most two, and the
tree together with one spoke is feasible. We may assume $1\le K\le d^2$.

Project each subdivided grid edge linearly to the segment between its
endpoints and collapse each spoke to its grid base, giving the root a
separate copy on every spoke. A prefix may end at the root but
cannot have it in its interior. Each
projected prefix is connected to its source, and the projection of
$R(S)$ has length at most $M(S)$, even charging the projected segments
of different edges separately. Let $c_e$ be the projected midpoint of
edge $e$. Its Euclidean distance to the source of each prefix
containing $e$ is at most one.

\head{Levels}
Set
\[
 a=\lceil5\log_2 d\rceil,\qquad \varepsilon=1/a,\qquad
 s_j=2^j,\qquad r_j=\varepsilon s_j/(1000 K).
\]
Let $J$ be the first index with $s_J\ge4K$. Thus $J\le a$ and
$r_J\le .008\varepsilon$. Define
\[
 L_0=0,\quad L_{j+1}=2L_j+16r_j,\qquad
 t_0=1,\quad t_{j+1}=(2-\varepsilon)t_j .
\]
For $0\le j\le J$ we have $L_j=8jr_j\le .064$ and
$t_j=s_j(1-\varepsilon/2)^j\ge s_j/2$.

A level-$j$ family $P$ consists of a center $z_P\in X$ and a set $S_P$
of at most $s_j$ sources such that $M(S_P)\ge t_j$ and some Euclidean
tree of length at most $L_j$ with vertices in $X$ contains
$S_P\cup\{z_P\}$. Define
\[
 v_P=\big(\sqrt{w_e}\,{\bf1}_{\{e\in R(S_P)\}}\big)_e,
 \qquad t_j\le\norm{v_P}^2\le s_j.
\]
At each level we index families just by their center and source set.
The number $N$ at a nonempty level satisfies $\log N\le d^5$ for large
$d$, by the bounds on $s_J$ and $|X|$. Level $J$ is empty by
\eqref{m02-eq:comp} and $t_J\ge2K$.

\begin{lemma}\label{m02-lem:ov}
For each $y\in Q$ take the largest $j$ at which some family has center
within $r_j$ of $y$. This index exists. At this level any two families
with centers within $7r_j$ of $y$ satisfy
$\langle v_P,v_{P'}\rangle\ge\varepsilon t_j$.
\end{lemma}
\begin{proof}
A nearest mesh vertex lies within $h\sqrt d\le r_0$ of $y$ and is a
level-zero center. Join both centers in the assertion to that mesh
vertex. This adds at most $16r_j$ to the combined tree lengths, and
we can prune cycles. With overlap less than $\varepsilon t_j$, the
union of sources would have prefix mass at least
$(2-\varepsilon)t_j=t_{j+1}$. It would give a level-$(j+1)$ family
centered at the mesh vertex within $r_{j+1}$ of $y$.
\end{proof}

\subsection{Entropy-regularized selection and its derivative}

At a nonempty level $j$ abbreviate $s=s_j$, $r=r_j$. For
$0\le l\le L_*=\lceil\log_2(1/\varepsilon)\rceil$ put
\[
 \sigma_l=2^l\varepsilon,\qquad
 \lambda_l=10s\varepsilon4^l=10s\sigma_l^2/\varepsilon,\qquad
 \kappa=d^{-20}.
\]
For each index $u=(j,l)$ and $y\in\R^d$ minimize over the simplex of
probability distributions on the $N$ families at level $j$:
\begin{equation}\label{m02-eq:opt}
 F_u(y)=\min_{\pi\in\Delta_N}
 \left(\frac12\norm b^2+\lambda_l D+
                  \kappa\sum_P\pi_P\log\pi_P\right),
 \quad b=\sum_P\pi_Pv_P,\quad
 D=\sum_P\pi_P\frac{\norm{y-z_P}^2}{r^2}.
\end{equation}
Here and below $\norm b$ denotes the Euclidean norm in the appropriate
edge space. We use $0\log0=0$. The negative entropy term gives a unique minimizer
with all coordinates positive, since moving positive mass into a zero coordinate
has one-sided derivative $-\infty$. The Hessian on the affine simplex
is positive definite there, so the implicit function theorem gives
smooth dependence on $y$. Write $b_u,D_u$ for the values at the
optimizer and $m_u=\norm{b_u}^2$.

\begin{lemma}\label{m02-lem:curv}
Write $Z_u(y)=\sum_P\pi_P z_P$ at the optimizer, $A_u=D_y Z_u$, and
$T_u=(r/\sqrt{2\lambda_l})D_y b_u$. Then
\[
 Z_u(Q)\subseteq Q,\qquad A_u=A_u^{\mathsf T},
 \qquad T_u^{\mathsf T} T_u\preceq A_u.
\]
The first derivatives of $b_u,D_u,m_u$ on $Q$ have norms bounded by a
fixed polynomial in $d$.
\end{lemma}
\begin{proof}
The inclusion follows by convexity. Differentiating the optimized value
gives
\[
 Z_u=\nabla\left(\frac12\norm y^2-\frac{r^2}{2\lambda_l}F_u\right),
\]
which proves symmetry. In a unit direction $v$ write a dot for the
derivative. Differentiate the stationarity conditions for $\pi$ and
test on $\dot\pi$, using $\sum_P\dot\pi_P=0$ to remove the multiplier.
This gives
\begin{align}
 \norm{\dot b}^2+\kappa\sum_P\frac{\dot\pi_P^2}{\pi_P}
 &=\frac{2\lambda_l}{r^2}\sum_P\dot\pi_P\langle z_P,v\rangle
   =\frac{2\lambda_l}{r^2}v^{\mathsf T}A_u v .\label{m02-eq:test}
\end{align}
Dropping the nonnegative entropy contribution proves the matrix
inequality. For the polynomial bound, use
$(\sum_P|\dot\pi_P|)^2\le\sum_P\dot\pi_P^2/\pi_P$ and
$\norm{z_P}\le32\sqrt d$ in \eqref{m02-eq:test}. Thus
$\sum_P|\dot\pi_P|$ is polynomially bounded. The asserted derivative
bounds follow directly from \eqref{m02-eq:opt}, since $r^{-1}$, $\kappa^{-1}$,
$\lambda_l$ and $s$ are polynomially bounded.
\end{proof}

\begin{lemma}\label{m02-lem:good}
For every $y\in Q$ some index $u=(j,l)$ satisfies
\begin{equation}\label{m02-eq:good}
 D_u\le3,\qquad m_u\ge c_0s_j\sigma_l,\qquad c_0=1/100 .
\end{equation}
\end{lemma}
\begin{proof}
Use the maximal $j$ from Lemma~\ref{m02-lem:ov}. Suppose no $l$ works.
At $l=L_*$, comparison to the single family centered within $r_j$
and $\lambda_{L_*}\ge10s$ give $D_{j,L_*}\le2$, since the entropy
term has magnitude at most $\kappa\log N\le d^{-15}$. Descend from
$l$ to $l-1$ whenever $l\ge1$ and $D_{j,l}\le3$. The failure of
\eqref{m02-eq:good} gives $m_{j,l}<c_0s\sigma_l$. Comparing the optimizer
at $l-1$ with the optimizer at $l$ yields
\[
 D_{j,l-1}\le D_{j,l}
   +\frac{m_{j,l}/2+\kappa\log N}{\lambda_{l-1}}
 \le D_{j,l}+\frac1{10}\,2^{-l}.
\]
The sum of the increments is less than one, so all $D_{j,l}\le3$.
At $l=0$ at least $1-3/49$ of the mass is on centers within $7r$ of
$y$. Sampling two independent families and using Lemma~\ref{m02-lem:ov}
on that event gives
\[
 m_{j,0}=\E\langle v_P,v_{P'}\rangle
 \ge (1-3/49)^2\varepsilon t_j>c_0s\sigma_0 .
\]
This contradiction proves the claim.
\end{proof}

\subsection{A map near the identity}

For each $u$ let $q_u$ be a smooth cutoff taking values in $[0,1]$,
equal to one on \eqref{m02-eq:good} and positive only if
\[
 D_u<4,\qquad m_u>c_0s\sigma_l/2.
\]
Take a product of fixed smooth cutoffs in $D_u$ and
$m_u/(s\sigma_l)$. Then $p_u=q_u/\sum_{u'}q_{u'}$ is well-defined
and smooth near $Q$, with first derivative polynomially bounded on
$Q$ by Lemmas~\ref{m02-lem:curv} and \ref{m02-lem:good}.

Within $u$, suppress the index on $b=b_u$. Let
$a_e=b_e/\sqrt{w_e}$, the inclusion probability of $e$. Set
$\tau=c_0\sigma_l/16$ and take a smooth function $U$ valued in
$[0,1]$, zero up to one, one from two onwards and with bounded
derivative. Put
\[
 H_e=b_e^2U(a_e/\tau),\quad H=\sum_e H_e,\quad
 g_u=\begin{cases}
       H^{-1}\sum_e H_e c_e& H>0,\\
       0 & H=0,
     \end{cases}
 \qquad g=\sum_u p_u g_u .
\]
Since $\sum_e w_e a_e\le s$, whenever $p_u>0$ we have
\[
 H\ge m_u-2\tau\sum_e w_e a_e\ge m_u/2 .
\]
This bound persists on the closure of $\{p_u>0\}$. There $H$ is
bounded away from zero for fixed $u$, so the quotient is smooth in
a neighborhood of this closure. Off the closure, the product
$p_u g_u$ is locally zero. We need smoothness only of this product.

If $p_u>0$ and $a_e\ge\tau$, then some family containing this edge
has center within $3r/\sqrt\tau$ of $y$. Indeed the probability of a
farther center is at most $4\tau/9$ by the bound on $D_u$.
Consequently
\[
 \norm{c_e-y}\le1+L_j+3r/\sqrt\tau\le2
\]
for large $d$, using $r\le .008\varepsilon$ and
$\tau\ge c_0\varepsilon/16$. Thus $\norm{g(y)-y}\le2$. For each
$z\in[2,30]^d$ the map $y\mapsto z+y-g(y)$ takes $Q$ into itself.
A Brouwer fixed point gives $g(y)=z$. In particular the area formula
gives
\begin{equation}\label{m02-eq:lower}
 28^d\le\vol(g(Q))\le\int_Q|\det D_y g|\,dy .
\end{equation}

\begin{lemma}\label{m02-lem:net}
For each $u$ with $p_u>0$, all positions $c_e$ satisfying $a_e\ge\tau$
admit a common tour of length at most $Cs/\sigma_l$.
\end{lemma}
\begin{proof}
Sample a family under its optimizing distribution. Join $y$ to its
center and include its Euclidean tree and its projected prefixes.
This gives a connected network through $y$ of expected length at
most $2r+L_j+s\le Cs$, by Cauchy--Schwarz on the distance to the
center. Each of the stated positions is hit with probability at least
$\tau$.

For completeness, let $T$ be the finite set of these positions and
$y$. At $t>0$ join pairs in $T$ at distance at most $2t$, and let
$m(t)$ be the number of components. Their closed $t$-neighborhoods
are disjoint. In each component excluding $y$ choose one point.
Whenever the network hits that point, a path to $y$ must cross the
boundary of this neighborhood where $\delta(z)=\dist(z,T)=t$.
The expected number of crossings is at least $\tau(m(t)-1)$.
On each segment parametrized by length, $\delta$ is piecewise
monotone and $1$-Lipschitz. The integral of the number of its level
preimages is at most the segment length by summing the changes on
monotone pieces, with constant pieces affecting only exceptional
levels. Summing over segments and integrating gives
\[
 \tau\int_0^\infty(m(t)-1)\,dt\le Cs.
\]
The tree produced by Kruskal's algorithm has exactly $m(t)-1$ edges
longer than $2t$. Thus its weight $\MST(T)$ is at most $Cs/\tau$
after adjusting the constant.
Double and shortcut this tree. The resulting tour can be restricted
to any sublist, with coincident positions repeated at no cost.
\end{proof}

\subsection{Integrating the determinant}

Let $\mathcal U$ be the set of indices $u$ and put
$G_*=|\mathcal U|\le J(L_*+1)=O(\log d\log\log d)$. With $T_u$ as
in Lemma~\ref{m02-lem:curv}, differentiation gives
\begin{equation}\label{m02-eq:matrix}
 D_y g=\sum_{u:p_u>0} W_u T_u+\sum_{u\in\mathcal U}g_u(\nabla p_u)^{\mathsf T},
 \qquad
 (W_u)_e=\frac{p_u\sqrt{2\lambda_l}}{Hr}
 (c_e-g_u)\frac{\partial H_e}{\partial b_e}.
\end{equation}
The column formula for $(W_u)_e$ applies when $p_u>0$.
Set $W_u=0$ otherwise. At $p_u=0$ also $\nabla p_u=0$, so the
corresponding single column can likewise be set to zero in the
matrix factorization. We have
$|\partial H_e/\partial b_e|\le C b_e$, with derivative zero for
$a_e\le\tau$.

View \eqref{m02-eq:matrix} as a product by placing the $W_u$ and the
single $g_u$ columns side by side and stacking their respective
right factors vertically. In Cauchy--Binet, fix a subset of $\ell$
of the single columns and counts $k_u$ of the columns from each
$W_u$, so $k=\sum_u k_u=d-\ell\ge d-G_*\ge d/2$. Take absolute
values of the determinant products and apply Cauchy--Schwarz over the
choices of column indices with these counts. We bound the two resulting
square roots separately.

\head{Minors of the left factor}
Discard zero left minors. In a selected block of $k_u>0$ columns
we therefore have $p_u>0$ and $a_e>\tau$ for each selected $e$.
Factor out their scalar coefficients in \eqref{m02-eq:matrix}.
Order the remaining position
columns by Lemma~\ref{m02-lem:net}. Subtract each preceding column from
the next in reverse order, preserving the absolute determinant.
The product of the resulting norms is at most
$(Cs/(\sigma_l k_u))^{k_u}$ by arithmetic-geometric mean, since the
first norm is at most four and the others sum to at most the tour
length. The elementary inequality
\[
 \sum_{|I|=k_u}\prod_{e\in I} b_e^2
       \le m_u^{k_u}/k_u!
\]
follows by expanding $(\sum b_e^2)^{k_u}$. Therefore Hadamard's bound
on the full determinant, followed by squaring and summing, gives a
factor in the square root from this block of at most
\begin{align}
 \frac1{\sqrt{k_u!}}
 \left(\frac{Cp_u\sqrt{\lambda_l}}{r\sqrt{m_u}}\,
            \frac{s}{\sigma_l k_u}\right)^{k_u}
 &\le \frac1{\sqrt{k_u!}}\left(\frac{Cp_u B_u}{k_u}\right)^{k_u},
 \qquad B_u=\frac{K}{\varepsilon^2}2^{-l/2}.
 \label{m02-eq:left}
\end{align}
To see the last inequality substitute
$m_u\ge c_0s\sigma_l/2$, $\lambda_l=10s\sigma_l^2/\varepsilon$,
$r=\varepsilon s/(1000K)$ and $\sigma_l=2^l\varepsilon$.
The subsets can be summed independently for each block after
Hadamard's bound. The single columns have polynomially bounded norm.
Thus the square root for all left determinants is bounded by
\begin{equation}\label{m02-eq:allleft}
 d^{O(\ell)}\prod_{k_u>0}
       \left(\frac{C p_u B_u}{k_u^{3/2}}\right)^{k_u}.
\end{equation}

\head{Minors of the right factor}
Write $\theta_u=k_u/d$ and $\theta_0=\max(1,\ell)/d$. The sum of
squared right determinants for our fixed counts is at most
\begin{equation}\label{m02-eq:right}
 d^{O(\ell)}\prod_{k_u>0}\theta_u^{-k_u}\,
      \det\left(\theta_0 I+\sum_u\theta_u A_u\right).
\end{equation}
Indeed first divide each of the $\ell$ chosen rows
$(\nabla p_u)^{\mathsf T}$ by the same polynomial in $d$, large
enough that the sum of their outer products is bounded by
$\theta_0 I$. Stack them with the matrices $\sqrt{\theta_u}\,T_u$.
The determinant of the resulting Gram matrix is the sum of the
squares of all maximal minors. Keep only those with the specified
counts and all the chosen single rows. The upper bound on the Gram
matrix in Lemma~\ref{m02-lem:curv} and monotonicity of determinant on
positive semidefinite matrices now imply \eqref{m02-eq:right} after
undoing the rescaling.

The counts, and hence the $\theta$'s, are fixed in this integral
even though the nonzero columns may change with $y$. Thus the
matrix inside this last determinant is the derivative of
\[
 y\longmapsto \theta_0 y+\sum_u\theta_u Z_u(y).
\]
It is bounded below by $\theta_0 I$. Integrating along a segment
shows that the map is injective on $Q$. Its image is in
$(1+1/d)Q$, since $Z_u(Q)\subseteq Q$ and
$\theta_0+\sum_u\theta_u\le1+1/d$. By change of variables and
Cauchy--Schwarz,
\begin{equation}\label{m02-eq:int}
 \int_Q \det\left(\theta_0 I+\sum_u\theta_u A_u\right)^{1/2}dy
 \le \vol(Q)^{1/2}\vol((1+1/d)Q)^{1/2}\le C^d.
\end{equation}

\head{Summing over the choices of columns and counts}
Multiplying \eqref{m02-eq:allleft} by the square root of
\eqref{m02-eq:right} gives the scalar factor
$(C p_u B_u\sqrt d/k_u^2)^{k_u}$ for each positive count.
Apply $\prod p_u^{k_u}\le\prod(k_u/k)^{k_u}$ pointwise by weighted
arithmetic-geometric mean and use $k\ge d/2$. The only remaining
dependence on $y$ is in the determinant. Applying \eqref{m02-eq:int}
with the coefficients $\theta_u$ held fixed throughout the integration
bounds the contribution for this subset and these counts by
\begin{align*}
 C^d d^{O(\ell)}
 \prod_{k_u>0}\left(\frac{B_u}{\sqrt d\, k_u}\right)^{k_u}
 &\le C^d d^{O(\ell)}
 \left(\frac{\sum_u B_u}{d^{3/2}}\right)^k\\
 &\le C^d d^{O(\ell)}
 \left(\frac{K}{\varepsilon^3 d^{3/2}}\right)^k .
\end{align*}
We used $k\ge d/2$, weighted arithmetic-geometric mean on
$B_u/k_u$, and the convergent geometric sum over $l$ with
$J\le1/\varepsilon$. There are at most
$2^{G_*}(d+1)^{G_*}=\exp(o(d))$ choices of the subset and counts. Replacing $k$ in the last
power by $d$ costs at most $d^{O(G_*)}=\exp(o(d))$ since $K\ge1$.
Absorbing these factors gives
\[
 \int_Q|\det D_y g|\,dy
 \le \left(\frac{CK}{\varepsilon^3d^{3/2}}\right)^d.
\]

\begin{proof}[Proof of Theorem~\ref{m02-thm:main}]
Combining this estimate with \eqref{m02-eq:lower} proves
$K\ge c\,d^{3/2}/(\log d)^3$. Since $\log n_d=\Theta(d\log d)$,
this gives the stated bound at sizes $n_d$. For arbitrary sufficiently
large $n$ take the largest $d$ with $n_d\le n$ and attach $n-n_d$
additional leaves to the root. A simple prescribed path from the old
grid cannot use these leaves, and they do not reduce the optimum.
The conclusion follows from $\log n=\Theta(d\log d)$.
\end{proof}
\subsection{Rooted demands and the role of path sharing}\label{sec:rooted-transfer}

Fix a root $o$. For any nonempty set $S$ of sources, consider the
demands $\{\{x,o\}:x\in S\}$. In every feasible forest, all of $S$
must lie in the component of $o$, and that component alone suffices.
The optimum is therefore the minimum cost of a connected subgraph
spanning $S\cup\{o\}$. The prescribed cost is exactly the union cost
of the paths to $o$. Consequently Theorem~\ref{m02-thm:main} applies
both to arbitrary rooted paths and to all-pairs routes, even if the
algorithm knows the root in advance. The hard query may depend on
the chosen paths.

\begin{corollary}\label{cor:rooted-hilbert}
For all sufficiently large $n$, the lower bound
$\Omega((\log n)^{3/2}/(\log\log n)^{9/2})$ for these two problems
holds on complete graphs both for Euclidean and for Manhattan
edge lengths in dimension
$O(\log n)$.
\end{corollary}

\begin{proof}
Use the grid $X$ and the graph before scaling in the proof of
Theorem~\ref{m02-thm:main}. Equip $X$ with the capped distance
$\delta(x,y)=\min\{1,\|x-y\|_2\}$. Add $o$ and any padding points
at distance one from all other points. To reach $n$ points, take
the largest $d$ for which $|X|+1\le n$. The formula
$|X|=(32d^6+1)^d$ gives $\log n=\Theta(d\log d)$.

We compare a path system on the complete graph with these edge lengths to one on the
subdivided graph. Map each padding point to $o$. Realize every edge
shorter than one by its rounded grid path and every unit edge by the
spokes from its images to $o$, omitting a spoke for an image equal
to $o$. Each realization costs at most twice its edge length, since
nonzero grid distances are at least the mesh. Use the same realization
for every occurrence of an edge, in reverse order when necessary.
Truncate at the first visit to $o$ and erase loops. Extend this
prescription arbitrarily to other nonroot graph vertices. For every query
on $X$ the graph union costs at most twice the metric union, since
each distinct metric edge contributes its realization only once.
Conversely, in an optimal graph tree prune nonterminal leaves and
suppress the new subdivision vertices. Replacing the surviving
paths by metric edges never increases cost. The ratio on the metric
is thus at least half the graph lower bound.

For the Euclidean realization use unit vectors with Gram matrix
$\big(\exp(-\|x-y\|_2^2/2)\big)_{x,y\in X}$, put $o$ at the origin,
and give the padding points orthogonal unit vectors perpendicular
to the grid span. The matrix is positive semidefinite by the Gaussian
characteristic function. The chord length at grid distance $t$ is
$\sqrt{2(1-\exp(-t^2/2))}$, within constant factors of
$\min\{1,t\}$ by the elementary bounds on $1-\exp(-u)$ for
$u\le1$ and $u\ge1$. Distances involving padding points lie in
$[1,\sqrt 2]$.

For completeness apply a matrix of $m=\lceil C\log n\rceil$
independent standard Gaussian rows to these vectors. For any fixed
normalized difference the projected coordinates are independent
standard normals. With probability $1-\exp(-\Omega(m))$ their squared
sum is at most $4m$ and at least $m/4$ coordinates have absolute value
at least $1/2$, by the chi-square and binomial tail bounds. A union
bound gives these estimates for all differences for large enough $C$.
Thus dividing by $\sqrt m$ for the Euclidean norm or by $m$ for the
Manhattan norm preserves all distances within constant factors, using
Cauchy--Schwarz for the latter upper bound. Every edge union and
every feasible comparison tree changes by at most the same distortion.
\end{proof}

\subsection{A lower bound in terms of the number of distinct path suffixes}

There is a quantitative distinction between a collection of root
paths and one spanning tree. Orient each prescribed path toward
$o$. For each oriented edge $e$ used by these paths, let
$\mathcal S_e$ be the set of distinct path suffixes beginning with
$e$. Put $\kappa=\max_e|\mathcal S_e|$. A single tree has $\kappa=1$. If every source chooses
its path from one of $r$ fixed rooted trees then $\kappa\le r$,
even if different sources choose different trees.

\begin{corollary}\label{cor:suffix}
For all sufficiently large $n$, there are instances on $n$ vertices
on which every prescription of root paths of ratio $K$, with all
nonroot vertices allowed as sources, satisfies
\[
                 \kappa K\ \ge\
                 c\left(\frac{\log n}{\log\log n}\right)^{3/2}.
\]
This holds on connected unweighted graphs and on complete graphs
with Euclidean or Manhattan edge lengths in dimension $O(\log n)$. In particular the
inequality with $\kappa=1$ holds for every universal Steiner tree
on the respective instances.
\end{corollary}

\begin{proof}
Take the grid $X$ of Theorem~\ref{m03-thm:grid} and cap Euclidean
distances at one. Add $o$ at distance one from each grid vertex.
For $S\subseteq X$ nonempty the optimum rooted cost is at most
$1+\OPT_2(S)$, by adding one edge to a Euclidean tour, where
$\OPT_2$ vanishes for a singleton.

Parametrize each path by its remaining length to $o$. For $x\in X$
let $t_x\ge1$ be the length of its path. Set $\lambda=1/2$ and
$i_x=\lfloor t_x/\lambda\rfloor$. Label $x$ by the point at
remaining length $(i_x-1)\lambda$ together with the oriented edge
along which the path approaches that point from $x$. We retain
interior points of edges and, at a vertex, specify the incoming edge.
The initial endpoint of this oriented edge is determined by the
label. The distance traveled to it is at most
$t_x-(i_x-1)\lambda<1$. No unit edge has been traversed, so the
endpoint is a grid vertex at Euclidean distance less than one from
$x$. Thus each label class fits in a unit ball.

Choose one witness in $S$ per label. For each witness charge the
segment at remaining lengths $[(i_x-1)\lambda,i_x\lambda]$. At an
interior point of an oriented edge, fixing a suffix determines
the remaining length. Away from the finitely many segment endpoints
this determines the interval that contains it. Following that suffix
down to the lower end of the interval recovers the label. Hence at
most $\kappa$ witnesses charge a given orientation almost everywhere.
Integration over the union gives
\[
   \lambda|\lab(S)|
   \le 2\kappa\,w\left(\bigcup_{x\in S}P_x\right)
   \le 2\kappa K(1+\OPT_2(S)).
\]
Theorem~\ref{m03-thm:grid} with one color implies $\kappa K\ge c d^{3/2}$.

For the unweighted instance, replace each capped edge or spoke of
length $a$ by a path of $\lceil d^5a\rceil$ edges, using new
internal vertices distinct across paths. Rescale by $d^{-5}$ for the analysis. The rooted optimum increases
by at most a factor of two because all positive distances are at
least $d^{-5}$. For a simple path from a grid vertex to $o$, each oriented edge of a
replacement path determines the initial grid vertex of that path
in the direction of traversal, since the internal vertices have degree two. That starting
vertex is reached in length less than one in the labeling argument.
The same unit-ball and multiplicity bounds follow. Pad by leaves
at the root. The number of vertices before padding lies between
$|X|$ and $O(d^5 |X|^2)$.

For the complete graphs, first add points at distance one
from every other point. None can be reached before length one.
The Gaussian embedding and dimension reduction in
Corollary~\ref{cor:rooted-hilbert} change distances by constant
factors and leave the sequences of edges unchanged. Thus the
suffix count is unchanged and the ratio changes by at most a
constant factor. In each construction choose the largest dimension
fitting the vertex budget. Since $|X|=(32d^5+1)^d$, we have
$\log n=\Theta(d\log d)$.
\end{proof}

\subsection{Reduction to perfect matchings of demands in weighted graphs}

The rooted lower bound also has a consequence for disjoint demands.
It is useful to isolate what this reduction achieves, since it
requires extra vertices and small edge weights.

\begin{proposition}\label{prop:leaves}
Given a connected weighted graph $G$ with $n\ge2$ vertices and a
specified root $o$, there is a weighted graph $G'$ on $4n-2$ vertices
preserving planarity whenever $G$ is planar, with the following
property. Every fixed routing on $G'$ induces a rooted routing on
$G$. Every nonempty set $S$ of nonroot vertices determines a perfect
matching $M_S$ of demands on the vertex set of $G'$ for which the ratio is at least half
the rooted ratio on $S$. The choice of $M_S$ is independent of the
routing.
\end{proposition}

\begin{proof}
Attach a leaf $v'$ to each old vertex $v$, including $o$. For each
$v\ne o$ attach two more leaves $a_v,b_v$ at $o$. Give the new edges
equal positive weights summing to the lightest edge weight of $G$.
For $v\in S$ use the pairs $\{v,a_v\}$ and $\{v',b_v\}$. For
$v\notin S$ with $v\ne o$ use $\{v,v'\}$ and $\{a_v,b_v\}$.
Include $\{o,o'\}$ in all matchings.

For every $v\ne o$ take the prescribed path for $\{v,a_v\}$ and
delete its last edge. Simplicity implies that the remaining path
lies in $G$ and ends at $o$. Thus the matching cost includes the
entire rooted union for $S$. Conversely an optimum rooted tree for
$S$, together with all new edges, serves $M_S$ and costs at most
twice the rooted optimum. The new vertices are pendant, so they
preserve planarity.
\end{proof}

Applying Proposition~\ref{prop:leaves} to the planar diamond
lower bound~\cite{IW91,AEFT12} already gives logarithmic loss for
weighted planar perfect matchings. Applying it to
Theorem~\ref{m02-thm:main} gives
$\Omega((\log n)^{3/2}/(\log\log n)^{9/2})$ on general weighted
graphs for perfect matchings. For any larger even target order $N$, attach the remaining vertices
as paired leaves at the root and demand each new pair in every
query. Distribute the same total pendant weight over all the leaves.
For the general case choose $n=\lfloor(N+2)/4\rfloor$. For the
diamond family choose the largest fitting depth, which gives
$\Theta(N)$ original vertices. The construction does not preserve
the unit grid. On an $n$-vertex unit grid a perfect matching costs at least $n/2$ even
in the optimum, while the whole graph costs less than $2n$. The
freedom to request a submatching in Section~\ref{sec:lines} is
therefore essential.

\section{Upper bounds in Hilbert space and the maximum norm}\label{sec:geo}
\subsection{Statement and model}
Let $X$ be a finite metric space. For the forest problem, give each edge $xy$ of
the complete graph on $X$ length $d(x,y)$. Preprocessing chooses
one path for each pair of points. The
cost of a set of demands is the sum of lengths of the distinct edges in
the union of their prescribed paths. The benchmark is the minimum cost
of a feasible forest with vertices in $X$, allowing Steiner vertices.
For the tour problem, preprocessing chooses one cyclic order of $X$.
On a subset, shortcut the order to the subset and compare its length
to the optimum closed tour of that subset. The bounds below hold for all
queries simultaneously, including queries chosen after preprocessing.
A singleton incurs zero tour cost. We may assume $n=|X|\ge2$.

\begin{theorem}\label{m04-thm:both}
For finite subsets of a Hilbert space with their induced distances,
both problems admit simultaneous ratio
$O((\log n)^{3/2})$. A randomized algorithm returns such
objects in expected polynomial time for rational coordinates, rational
pairwise distances or rational squared distances.
\end{theorem}
Theorem~\ref{m04-thm:both} follows from Lemma~\ref{m04-lem:raw} and
Theorems~\ref{m04-thm:rawforest} and~\ref{m04-thm:ordert}.
A graph with positive rational lengths whose shortest-path metric
satisfies the hypothesis can use fixed shortest paths to realize metric
edges. Use the same realization for each occurrence and erase cycles
from each resulting walk before the query. Each shared metric edge
then costs at most its length, and further sharing can decrease the
cost. Conversely each connected component of a
comparison forest in the input graph supplies a metric comparison tree
of no greater cost. Thus a bound for paths of all pairs on each such tree
also proves the stated forest bound in the graph. There is no assumption
that every graph metric is Hilbert.

Gupta, Hajiaghayi and R\"acke~\cite{ghr} give the general
$O(\log^2 n)$ bounds. We first describe the geometric input that permits
a smaller exponent. At each scale we assign to every label a
representative in $X$ and a function from $X$ to $[0,1]$. A label
can serve a vertex only if its function is positive there.
The values at the root of a comparison tree, together with the
absolute differences across its edges, control the number of labels
needed to serve its vertices. For Steiner forest we specify connections by bounded-degree
graphs. For TSP we assign each label below the top level a unique
parent, so that one depth-first traversal determines the order.

\subsection{Sampling a family of labels in Hilbert space}\label{m04-sec:raw}

Throughout put
\[
 K=\lceil\log_2(2n)\rceil
\]
and write $[u]_{[a,b]}=\max(a,\min(b,u))$. At scale $R>0$ a
family consists of labels $\ell$, each with a representative
$z_\ell\in X$ and an initial function $g_\ell:X\to[0,1]$.
We refer to $g_\ell(x)$ as the value of $\ell$ at $x$. The
positive supports of the functions in one family are disjoint.
We sample independent families and use a variable number at
each point.

\begin{lemma}\label{m04-lem:raw}
In an $n$-point Hilbert metric one can sample a family of labels at scale $R$
with the following properties.
\begin{enumerate}[label=(\roman*)]
\item At every $x$ at most one $g_\ell(x)$ is positive, and then
$d(x,z_\ell)\le2R$.
\item At each fixed $x$, with probability at least $0.9999$ some
$g_\ell(x)$ equals one.
\item For each fixed pair $x\ne y$, put
$D_*=\sum_\ell|g_\ell(x)-g_\ell(y)|$. For absolute constants
$\gamma>0$ and $C_0<\infty$,
\begin{equation}\label{m04-eq:rawmoment}
 \mathbb E\exp\left(\gamma
    \frac{R^2D_*^2}{K d(x,y)^2}\right)\le C_0 .
\end{equation}
\end{enumerate}
The family can be generated in expected polynomial time for rational
coordinates, rational pairwise distances or rational squared distances
of a Hilbert metric and rational $R$. Its output in the bit model
has polynomial size.
\end{lemma}

\begin{proof}
\head{Sampling}
Work in the affine span of the input. Let $p_x$ be the density of a
Gaussian centered at $x$ with covariance $\sigma^2 I$, where
$\sigma=R/(C_2\sqrt K)$. For each family generate $\lambda$
independent samples at each $z\in X$, independently across sites
and families. A label $\ell$ identifies its family, its site $z$
and its sample index at that site. Set $z_\ell=z$. A sample at
$z$ consists of a draw $Z$ from
$p_z$ and a draw $t$ uniform on $(0,p_z(Z))$ given $Z$.
Retain the sample only if $z$ is nearest to $Z$ among the sites
in $B(z,6R)$, breaking ties by a fixed order. This test depends
only on the sample and the site positions.

For fixed $Z$, at most one site in any ball of radius $3R$ can pass
this test, since any two such sites would compare against each other.
The joint density of a single draw $(Z,t)$ before retention is one
under the graph of $p_z$. Thus at each $(Z,t)$, summing these
densities with the retention indicators over a family and over
the sites in any such ball gives at most $\lambda$.

For a retained sample $\ell$ based at $z$ define
\[
 H_z(x)=[2-d(x,z)/R]_{[0,1]},\qquad
 s_\ell(x)=H_z(x)\,[\log(p_x(Z)/t)]_{[0,T]}.
\]
Here $\log$ in the likelihood denotes the natural logarithm.
Rejected samples have score zero. Within each family put
\[
 g_\ell(x)=
 \left[\frac{s_\ell(x)-\max_{\ell'\ne\ell}s_{\ell'}(x)}
 {\varepsilon}\right]_{[0,1]},
\]
where the maximum is over other samples in that family, or zero if there
are none. We may take $C_2=16$, $\lambda=100$, $T=40$ and
$\varepsilon=10^{-12}$. At most one $g_\ell$ per family is positive
at any point. A positive label has $d(x,z)<2R$.

\head{Coverage at a site}
Fix a site $x\in X$ and one family. A positive score requires
$z\in B(x,2R)$ and $t<p_x(Z)$. By the density bound, the sum of the
probabilities of positive scores is at most $\lambda$. The sum of
the probabilities that a retained sample in this ball has
$\log(p_x(Z)/t)\ge T$ is at most $\lambda e^{-T}$.

For any interval of length $s$ in $[1/2,\infty)$, the sum of the
probabilities of scores in this interval \emph{with the upper clipping
inactive} is at most $2\lambda s$. Indeed, if $H=H_z(x)>0$, the change
of variable $u=H\log(p_x(Z)/t)$ has absolute Jacobian
$p_x(Z)e^{-u/H}/H\le 2 p_x(Z)$ there. At fixed $Z$ only one site
in the ball can contribute. Upper clipping can create atoms at $TH$.
The preceding $\lambda e^{-T}$ bound accounts for those separately.

For $Z$ drawn from $p_x$, the nearest site among $B(x,8R)$
belongs to $B(x,R)$ except with probability at most
$n\exp(-R^2/(8\sigma^2))$. For a site $v$ farther than $R$ to beat
$x$, the scalar Gaussian displacement in its direction must be at
least $d(x,v)/2$. This proves the claim by a union bound. On the
good event the nearest site $z$ passes its own $6R$ test, since all
its competitors are in $B(x,8R)$. It has $H_z(x)=1$ and
$p_z(Z)\ge p_x(Z)$. Integrating the retained density over
$0<t\le p_x(Z)/e$ therefore shows that the sum of the probabilities
of scores at least one is at least
\[
 \lambda e^{-1}\bigl(1-n e^{-R^2/(8\sigma^2)}\bigr).
\]
The probability of no such score is bounded by the exponential of
minus this expression, by independence. Suppose a score reaches
one and no retained sample with $H_z(x)>0$ reaches the upper
cutoff in the logarithm. If the gap between the two largest scores
is less than $2\varepsilon$, two scores above $1/2$ differ by less
than $2\varepsilon$. Independence, the interval bound and the
bound on the expected number of positive scores give probability
at most $8\lambda^2\varepsilon$ for such a pair without truncation.
Consequently the largest score exceeds the second largest by
at least $2\varepsilon$ with probability at least $0.99999$.
\head{Variation on pairs}
Fix $x\ne y$ and write $\Delta=d(x,y)$. In a single family let
$D_*=\sum_\ell |g_\ell(x)-g_\ell(y)|$. There are at most two nonzero
terms, and a score gap changes by at most twice the largest change
in a score. Thus
\[
 D_*\le \min\left(2,\frac4\varepsilon
        \max_\ell |s_\ell(x)-s_\ell(y)|\right).
\]
For $\Delta\ge\sigma$ the bound two suffices. Otherwise all potentially
contributing sites lie in $B(x,3R)$. For a retained sample there, the
absolute score change is at most
\[
 T\Delta/R+
 \left|\log\frac{p_x(Z)}{p_y(Z)}\right|
 \mathbf 1_{\{t<\max(p_x(Z),p_y(Z))\}}.
\]
For tail estimates on the second term, summing over retained samples
and integrating out $t$ costs at most the measure with density
$\lambda(p_x+p_y)$. Under either Gaussian the indicated log ratio
divided by $\Delta/\sigma$ is a standard scalar Gaussian plus a
constant of absolute value at most $1/2$. This follows by expanding
the two squared distances. Put
\[
 C_*=10^3/\varepsilon,\qquad
 Y=D_*R/(C_*\sqrt K\,\Delta).
\]
For the contribution from the deterministic term in the score bound
one has $Y\le1$. Bounding the maximum by a sum for the remaining
exponential moments gives, for a standard scalar Gaussian $G_1$,
\[
 \mathbb E e^{Y^2/16}
 \le e^{1/16}+2\lambda\mathbb E e^{(|G_1|+3/2)^2/16}\le 1000 .
\]
Here we used $4(T+C_2 u)/(\varepsilon C_*)\le 1+u$ for $u\ge0$.
The last estimate follows from $(a+b)^2\le 2(a^2+b^2)$ and the
Gaussian integral.

\head{Finite precision}
We may realize the points by rational coordinates in a positive
diagonal inner product with rational entries. Indeed, with one point
translated to the origin, squared distances give a rational Gram matrix.
Symmetric elimination on independent columns, or an $LDL^{\mathsf T}$
factorization on a nonsingular principal minor, gives such coordinates.
The remaining points are expressed in that basis by linear equations.
The bit lengths are polynomial by determinant bounds. The span has
dimension at most $n-1$. Rational pairwise distances can simply be
squared. Support and scale comparisons use squared distances
and are exact.

Generate a sample from independent standard normal coordinates in the
orthonormal axes of this diagonal model, together with an independent
uniform $U_0$ on $(0,1)$. With $G$ the standard Gaussian vector, the
logarithm used in a score is exactly
\[
 \log(p_x(Z)/t)
  =-\log U_0+\langle G,x-z\rangle/\sigma
           - d(x,z)^2/(2\sigma^2),\qquad Z=z+\sigma G .
\]
Thus no Gaussian density of very small magnitude needs to be evaluated.
A nearest-site comparison against $v\ne z$ uses the sign of
$d(z,v)^2-2\sigma\langle G,v-z\rangle$, whose standard deviation
is at least $2\sigma d_{\min}$, with $d_{\min}$ the least nonzero
distance. The probability of being within $\eta$ of zero is at most
$C\eta/(\sigma d_{\min})$.

Couple every scalar draw to an ideal one by rounding the underlying
uniform to the midpoint of its dyadic interval. For normal draws use
the inverse standard normal distribution function. In the analysis of
any one test, discard the event that some underlying uniform is within
$(2n)^{-P}$ of an endpoint. Its probability is bounded by a polynomial
in $n$ times $(2n)^{-P}$. On the remaining interval the normal quantile
is $O(\sqrt{P\log(2n)})$ in magnitude and its derivative, and the
derivative of the logarithm, are at most $(2n)^{O(P)}$. These bounds
follow from the scalar Gaussian tail and the inverse derivative formula.
The coefficients in all projections are rational numbers and square
roots of rational numbers of polynomial bit size, with magnitudes
bounded by two to a polynomial in the input length. Divisors are
bounded away from zero by an inverse of the same form. Consequently
polynomially many bits of uniform randomness and working precision
suffice to approximate every score to any prescribed accuracy whose
reciprocal has polynomial binary logarithm. The normal quantile can be
computed by bisection, integrating the power series for the Gaussian
density on the stated bounded interval to polynomially many guard bits.
If a comparison during bisection is within the integration error, the
lower bound on the density already bounds the error in the argument.
Square roots and logarithms can likewise use bisection and the usual
range-reduced series.

Choose the fixed $P$ sufficiently large and the comparison error $\eta$
sufficiently small that the total probability of an endpoint or
nearest-site exception in one family is less than $(2n)^{-2000}$.
This follows from the comparison bound and a union bound over
polynomially many samples and sites. One may clamp each rounded uniform to the retained interval
before evaluation. This bounds the work even on exceptional draws.
Use fixed ties in all rounded comparisons.

Round the scores to a dyadic grid in $[0,T]$, assigning zero to
rejected samples and whenever $d(x,z)\ge 2R$. Compute the gaps and
truncation on the rounded scores. At most one label per family
has positive value at a point. An error below $\varepsilon/4$
in every score preserves value one whenever the original gap was
at least $2\varepsilon$. More generally a score error of at most
$\tau$ changes the vector of label values at one point by at most
$4\tau/\varepsilon$ in $\ell_1$, since only a maximizer before
rounding and a maximizer afterwards can contribute. The error in
$D_*$ is at most $8\tau/\varepsilon$. We choose $\tau$ small enough
that this error is at most $d_{\min}/R$.
These estimates hold outside the exceptional event above.
One can take the rounded scores dyadic and all outputs rational with
a common denominator of polynomial bit length.

For the exponential moment an exceptional event of small probability
alone need not suffice. Reject the entire family if for any distinct
pair the rounded analogue $\widehat Y$ of $Y$ exceeds $100\sqrt K$.
All these comparisons use rational squared quantities. Outside the
exceptional event $|\widehat Y-Y|\le1$. The ideal moment estimate and
a union bound show that the probability of rejection is less than
$10^{-6}$. On accepted draws outside the exception we have
$\widehat Y^2/32\le (Y^2+1)/16$. On the exceptional event the
contribution to the unconditioned expectation of
$\mathbf 1_{\{\mathrm{accepted}\}}\exp(\widehat Y^2/32)$ is at most
$(2n)^{-2000}\exp(10^4K/32)<1$. Conditioning on acceptance therefore
gives~\eqref{m04-eq:rawmoment}, for instance with
$\gamma=1/(32 C_*^2)$ and $C_0=3000$. The coverage probability
retains the stated margin. Sampling different families with separate
rejection tests keeps them independent.
\end{proof}

\subsection{Simultaneous control on intervals of scales}\label{m04-sec:window}

Use any ordered list of levels $j$ at scales $R_j$. Let $J=10K$
and let $b_{\max}$ be the smallest power of two at least $1024K$.
At each level $j$ use the dyadic indices
$\mathcal B=\{1,2,4,\ldots,b_{\max}\}$. For $b\in\mathcal B$,
group $(j,b)$ contains $m_b=Ab$ independent families from
Lemma~\ref{m04-lem:raw}, where $A$ is a sufficiently large fixed
integer. The index $i\in[m_b]$ specifies a family within the group.
Conditional on previously accepted blocks, a trial draws all new
families independently. The probability estimates concern the trial
before conditioning on acceptance.
The numbers $Z_{j,b}(x)\in[0,1]$ measure possible failures.
Compute them from the previous history and the current group,
including any fresh auxiliary choices, before generating the next
group. Include these outcomes in the history from then on.

\begin{lemma}\label{m04-lem:window}
Suppose the groups are generated in level order and, within levels,
in a fixed order. For some absolute $c>0$, assume that, conditional
on any history before the group is generated, at each fixed $x$,
\begin{equation}\label{m04-eq:rawtail}
 \Pr[Z_{j,b}(x)>0\mid\text{history}]\le e^{-c A b}.
\end{equation}
Take $A$ large enough that $c A\ge10$. The following bounds can be
enforced on every interval $I$ of at most $J$ consecutive levels.
For every $x$,
\begin{equation}\label{m04-eq:failwindow}
 \sum_{j\in I}\sum_b b\,\mathbf 1_{\{Z_{j,b}(x)>0\}}\le128K .
\end{equation}
For $x\ne y$ let $D_{j,b,i}(x,y)$ be the $\ell_1$ distance between
the two vectors of initial values in family $i$ of group $(j,b)$.
For every such pair and every sequence of nonnegative integer
thresholds $(T_j)_{j\in I}$,
\begin{equation}\label{m04-eq:energywindow}
 \sum_{j\in I}\sum_{b\le T_j}\sum_{i=1}^{m_b}
 \frac{R_j^2 D_{j,b,i}(x,y)^2}{K d(x,y)^2}
 \le C\left(K+\sum_{j\in I}T_j\right),
\end{equation}
where $C$ is an absolute constant once $A$ is fixed.
With polynomial-time tests and expected polynomial-time sampling
per group, the extra work is expected polynomial in the input size
and the number of levels.
\end{lemma}
\begin{proof}
Divide the levels into disjoint blocks of $J$ consecutive levels,
with possibly a shorter final block. Generate a whole block conditional
on all preceding accepted blocks. Test~\eqref{m04-eq:failwindow} on this
block with $64K$ in place of $128K$, and test~\eqref{m04-eq:energywindow}
there with a sufficiently large constant $C'$. If either test fails,
discard just this block and generate a fresh trial.

For a fixed $x$ the conditional exponential moment at parameter one
of the sum on the left of~\eqref{m04-eq:failwindow} is at most
\[
 \prod_{j\text{ in block}}\prod_b(1+e^{-(cA-1)b})
 \le\exp\left(10K\sum_{b\ge1}e^{-9b}\right)\le e^K
\]
by iterated conditional expectation. The chance of violating the
block test for some $x$ is therefore at most $n e^{-63K}$.
For a fixed pair and threshold sequence, put $N=\sum_j T_j$. There are at
most $2AN$ independent families in the sum by the dyadic indices. By independence
and~\eqref{m04-eq:rawmoment} the failure probability is at most
\[
 C_0^{2AN}\exp(-\gamma C'(K+N)).
\]
There are at most $2^{N+10K}$ threshold sequences with sum $N$, by the count
of weak compositions. Summing over $N\ge0$ and at most $n^2$ pairs
gives failure probability below $1/4$, for example for any integer
$C'$ with $\gamma C'\ge 2A\log C_0+100$ and $C_0\ge1$.
These estimates are uniform over the accepted history.

The test over all threshold sequences is polynomial even when $N$ is large. Subtract
$C'T_j$ from the contribution of level $j$ to the left side and
maximize separately at each level over zero and the available dyadic
indices. Each intermediate integer has the same set of groups as
the preceding dyadic index and a greater penalty. Check whether the
sum of the maxima exceeds $C'K$. In the rational implementations
below, the squared scales, squared distances and rounded label
values are rational and we choose integer $C'$. The energy test
therefore uses rational arithmetic, and the formulas for $Z$ give
exact sign tests.

Each block takes fewer than two trials in expectation. Any interval
as stated meets at most two blocks. Extend its threshold sequences by zeros
elsewhere in those blocks, then sum their inequalities, using
$C=2C'$. The failure test follows by nonnegativity as well.
\end{proof}
\begin{procedure}{alg:colors}{From local labels to the two fixed solutions}
\item For the forest use the dyadic scales and for the order use the
scale ratio $B$ from the hierarchy below. At each scale allocate space for the
groups $(j,b)$ in Lemma~\ref{m04-lem:window}.
\item Work in consecutive blocks of $J$ levels. Sample the new groups
and all auxiliary choices for the construction in question.
For the tour, process parents before children. In both constructions
resample the current block if either test in the proof of
Lemma~\ref{m04-lem:window} fails, using thresholds $64K$ and $C'$.
Keep all previously accepted blocks unchanged.
\item For paths, compute $v_j$ and the connected components described
in Section~\ref{m04-sec:forestmerge}. For each pair identify its first successful
level starting from $H$. Join the two endpoints through their large
components up to that level, realize the links and erase cycles.
\item For the tour, use the fixed parents and the bottom label chosen
for each point in Section~\ref{m04-sec:hierarchy}. List the leaves corresponding to the points
in depth-first order.
\end{procedure}

\subsection{Merging the labels for Steiner forest}\label{m04-sec:forestmerge}

Both algorithms use the following graphs on the indices of the label families.
\begin{lemma}\label{m04-lem:colorexp}
For fixed $0<\delta<1/2$, there is a bipartite graph with part sizes
$(m,m)$ or $(m,2m)$ and maximum degree bounded in terms of $\delta$
such that any two subsets of opposite parts, each of relative
size at least $\delta$, have an edge between them. There is also
a graph on $m$ vertices with the analogous property for disjoint subsets.
For $m=O(\log n)$ such graphs can be found in expected polynomial time.
\end{lemma}
\begin{proof}
For equal sides take $\lceil 4/\delta^2\rceil$ independent uniform
perfect matchings. A fixed pair of subsets as stated fails to have an
edge in a matching with probability at most $(1-\delta)^{\delta m}$,
by sampling without replacement. A union bound over at most $4^m$
pairs of subsets gives failure probability below $1/2$. For unequal
sides duplicate the smaller side, then identify its two copies.
For a graph on one set identify the two sides, forget orientations
and discard loops. Degree increases by at most a factor two in either
operation. Enumerating all subset pairs to check the property and
resampling as needed gives the time bound.
\end{proof}

\begin{theorem}\label{m04-thm:rawforest}
In a finite Hilbert metric, one can construct a fixed path system
of simultaneous Steiner forest ratio $O(K^{3/2})$, with expected
polynomial preprocessing under the input conditions of
Lemma~\ref{m04-lem:raw}.
\end{theorem}
\begin{proof}
Use levels $j=0,\ldots,H$ with $R_j=2^{-j}R_0$, starting with a
power of two between the diameter and twice the diameter, through
the first level with $R_H\le d_{\min}$. At the top use a separate constant label of value one in each
family, with the same fixed representative for all these labels.
Each such family satisfies Lemma~\ref{m04-lem:raw}.
For all other levels sample as above.

\head{Choosing how many families to use}
In group $(j,b)$ put
\[
 s_{j,b}(x)=\frac{1}{m_b}\sum_{\ell\in(j,b)}g_\ell(x),\qquad
 Z_{j,b}(x)=[1000(0.999-s_{j,b}(x))]_{[0,1]}.
\]
Each family contributes at most one to the sum and contributes one
with probability at least $0.9999$. Thus~\eqref{m04-eq:rawtail} holds for
$c=10^{-6}$ by independence and Hoeffding's inequality, since
$2(0.9999-0.999)^2>10^{-6}$. For example take $A=10^7$ in
Lemma~\ref{m04-lem:window} and enforce its conclusions.

Define
\[
 u_j(x)=1+\sum_b b Z_{j,b}(x),\qquad
 v_j(x)=\max_{0\le t\le H} 4^{-|t-j|} u_t(x).
\]
In particular $1\le u_j\le v_j\le 1+128K$ and adjacent $v$-values
at a given point differ by a factor at most four. On every interval
$I$ of at most $J$ levels,
\begin{align}
 \sum_{j\in I}v_j(x)&\le C K,\label{m04-eq:forestsize}\\
 \sum_{j\in I}R_j |v_j(x)-v_j(y)|
 &\le C K^{3/2}d(x,y).\label{m04-eq:forestsizevar}
\end{align}
To see this first use $u$ instead of $v$. The size bound is immediate
from~\eqref{m04-eq:failwindow}. For variation, take at each level $T_j$
equal to the largest $b$ with $Z_{j,b}$ positive at either endpoint,
or zero if none. Then $\sum_{j\in I}T_j\le256K$. The change of
$b Z_{j,b}$ is bounded by $1000/A$ times the sum of the changes
$D_{j,b,i}$ in its families. More generally, any threshold sequence with
$\sum_{j\in I}T_j=O(K)$ satisfies
\begin{equation}\label{m04-eq:forestschedule}
 \sum_{j\in I}\sum_{b\le T_j}\sum_{i=1}^{m_b}R_j D_{j,b,i}(x,y)
 \le C K^{3/2}d(x,y)
\end{equation}
by~\eqref{m04-eq:energywindow} and Cauchy--Schwarz over $O(K)$ families.
This proves the variation bound for $u$. To pass to $v$, bound the
change of the maximum by the sum of the absolute changes of its terms.
For every shift $k=t-j$ one has $4^{-|k|}R_j/R_t\le2^{-|k|}$.
Apply the estimates for $u$ on the shifted interval, intersected with
the level range, and sum the geometric series. The size bound uses
the same argument without the scale factors.

Let $\psi:[0,\infty)\to[0,1]$ be one on $[1/32,1/2]$, zero
outside $(1/64,1)$ and linear on the two intervening intervals.
For $\ell$ in group $(j,b)$ define
\[
 f_\ell(x)=g_\ell(x)\psi(v_j(x)/b).
\]
For each $x$ define the set of indices
\[
 \mathcal B_j(x)=\{b\in\mathcal B:2v_j(x)\le b\le32v_j(x)\}.
\]
For $b\in\mathcal B_j(x)$ the multiplier is one. Since $b>v_j(x)$,
we have $Z_{j,b}(x)<1$ and hence $s_{j,b}(x)>0.998$. Thus more than
$0.98m_b$ families contain a label with $f_\ell(x)\ge0.9$.
The indices in $\mathcal B_j(x)$ are consecutive in $\mathcal B$.
The set is nonempty since $4v_j(x)\le b_{\max}$, so the least power
of two at least $2v_j(x)$ belongs to the set. The sets for
two adjacent levels at $x$ intersect, as the least power of two
at least twice the larger $v$-value is at most sixteen times
the smaller one.

For a fixed level define
\[
 P_j(x)=\sum_{\ell\text{ at }j} f_\ell(x),\qquad
 W_j(x,y)=\sum_{\ell\text{ at }j}|f_\ell(x)-f_\ell(y)|.
\]
We have
\begin{equation}\label{m04-eq:forestactivation}
 P_j(x)\le C v_j(x),\qquad
 \sum_{j\in I}R_j W_j(x,y)\le C K^{3/2}d(x,y).
\end{equation}
Only a constant number of groups have positive multiplier at an
endpoint, all with index at most $64v_j$ there. This gives the mass
bound. For the factors $g_\ell$ use~\eqref{m04-eq:forestschedule} with
$T_j=\lceil64\max(v_j(x),v_j(y))\rceil$, whose sum is $O(K)$
by~\eqref{m04-eq:forestsize}. For the multiplier the total contribution
of one group is at most
$64(m_b/b)|v_j(x)-v_j(y)|$. Use~\eqref{m04-eq:forestsizevar} and the
constant number of contributing groups. This proves both estimates.

\head{Allowed links}
Use Lemma~\ref{m04-lem:colorexp} with $\delta=0.05$ on the family indices
within each group, between groups with the same index $b$ on consecutive levels,
and between consecutive indices $b,2b$ at a level. A family has bounded
total degree in these graphs. Whenever families are adjacent allow a
link between any label of one and any label of the other. Realize
each link by the direct metric edge between the representatives, using
the same edge every time that link occurs. Coincident representatives
cost zero.

For $b\in\mathcal B_j(x)$ consider the subgraph induced by the
families containing a label with $f_\ell(x)\ge0.9$. The label
is unique within its family. This induced
graph has a component with more than
$0.9m_b$ vertices. Indeed, if a largest component had between
$0.05m_b$ and $0.9m_b$ vertices, the remaining components together
would have size at least $0.05m_b$. If all components were smaller
than $0.05m_b$, one could collect components to a total in
$[0.05m_b,0.1m_b)$, again leaving at least $0.05m_b$ vertices.
Both cases contradict the graph property. Use this large component
at $x$ in group $(j,b)$.

The bipartite graph property joins these components for consecutive
indices in $\mathcal B_j(x)$ and for a common index on neighboring
levels. Thus they form a connected graph at $x$ from level $H$ up
to any specified level. Attach $x$ once to a representative in one
of its components at level $H$ by an edge of length at most $2R_H$.

\head{The meeting level of a pair}
For distinct $x,y$ call level $j>0$ successful if some
$b\in\mathcal B_j(x)\cap\mathcal B_j(y)$ has a common label in
the two large components. Level zero is always successful since
all its labels have the same representative. Starting at level
$H$, stop at the first successful level. For each endpoint choose
a path from its attachment to the common label or top representative,
using only its own large components and the links between them up
to this level. Break ties consistently. Concatenate the two paths
and erase cycles after realizing the links. All choices precede the
query.

Every unsuccessful level satisfies
\begin{equation}\label{m04-eq:forestfail}
 \max(v_j(x),v_j(y))\le
 C\bigl(|v_j(x)-v_j(y)|+W_j(x,y)\bigr).
\end{equation}
If $v_j(x)$ and $v_j(y)$ differ by more than a factor of four,
the first term suffices. Otherwise the same rounding argument gives
$b\in\mathcal B_j(x)\cap\mathcal B_j(y)$. More than $0.8m_b$
families are in both large
components. If none of them shares its label, each such family has
different labels of value at least $0.9$ at the two points. Their
changes cost at least $0.9$ per family by uniqueness. This proves
the bound since $b\ge2\max(v_j(x),v_j(y))$.

In particular $R_j\le C K^{3/2}d(x,y)$ on each unsuccessful level
by the single-level bounds~\eqref{m04-eq:forestsizevar}
and~\eqref{m04-eq:forestactivation}. The same estimate with a doubled
constant holds at the stopping level by the preceding failure, or
by $R_H\le d_{\min}$ if already successful there.

\head{Simultaneous accounting}
Fix a comparison tree $F$ of cost $W>0$ and take all prescribed
paths for pairs of vertices of $F$. Choose a pair $x_0,y_0$ whose
stopping scale $R_{j_*}$ is largest. Only levels $j\ge j_*$ can be
used. Let $I$ consist of these levels with $R_j\ge W/n$. As
$R_{j_*}\le C K^{3/2}W$, this interval has length $O(K)$.
All preceding interval estimates apply after splitting it into a
constant number of intervals of at most $J$ levels.

Assign each link to the coarser of its endpoint levels and let its
product be $p_{ab}(x)=f_a(x)f_b(x)$ for endpoint labels $a,b$.
Every used link has product at least $0.81$ at some vertex of $F$
and costs at most $4R_j$ at its assigned level $j$. At one vertex,
the sum of products for links assigned to $j$ is at most
$C(v_j+v_{j+1})\le C'v_j$, omitting nonexistent levels. Indeed
each label sees boundedly many positive neighbors since its family
has bounded degree and there is at most one positive label per family.
For the same reason the sum of the absolute product differences
on an edge $xy$ is at most $C(W_j(x,y)+W_{j+1}(x,y))$, by the
two-term product difference inequality.

Root $F$ at $x_0$. Bound each product maximum by its root value plus
the absolute increments on all edges. Thus the links at levels in
$I$ cost at most
\[
 C\sum_{j\in I}R_j v_j(x_0)
 +C\sum_{xy\in E(F)}\sum_{j\in I}
      R_j\bigl(W_j(x,y)+W_{j+1}(x,y)\bigr).
\]
The second sum is $O(K^{3/2}W)$ by~\eqref{m04-eq:forestactivation},
including the shifted interval since $R_j=2R_{j+1}$.
For the first sum, all $j>j_*$ are unsuccessful for the \emph{same}
pair $x_0,y_0$. Equations~\eqref{m04-eq:forestfail},
\eqref{m04-eq:forestsizevar} and~\eqref{m04-eq:forestactivation} bound
these terms in total by $C K^{3/2}d(x_0,y_0)$. If $j_*<H$ the
stopping term itself is at most eight times the term at $j_*+1$
since $v_{j_*}\le4v_{j_*+1}$. That one term is bounded by the
same single-level argument even if $j_*+1\notin I$. If $j_*=H$,
use $R_H v_H(x_0)\le C K d_{\min}$.

Below $W/n$ the direct incidence bound $O(nK)$ links per level
suffices by geometric summation, at cost $O(KW)$. The bottom
attachments cost $O(|V(F)|R_H)=O(W)$ by minimum separation.
Summing over components of an optimum comparison forest gives the
simultaneous ratio. The construction uses polynomially many levels
in the bit length of the input. Its functions $u_j$ and $v_j$, multipliers and
group tests use polynomial-bit rational arithmetic, and all label
graphs and paths are polynomial in size.
\end{proof}

\subsection{Constructing the order from a hierarchy of labels}
\label{m04-sec:hierarchy}
\begin{theorem}\label{m04-thm:ordert}
Suppose the random families of Lemma~\ref{m04-lem:raw} are available.
One can construct a single cyclic order with simultaneous ratio
$O(K^{3/2})$. The additional preprocessing takes expected polynomial
time under the input and sampling conditions of that lemma.
\end{theorem}

A group at a fine scale may use a smaller group at the preceding
scale. This limits the number of labels needed at coarser scales,
but a change in a single parent value may affect many children.
We sum the squared $\ell_1$ changes over the families.
The squared scale ratio in this estimate permits the number of
families to decrease faster than the scale increases.

\head{Setup}
Let $B$ be a sufficiently large constant power of two and put $P=2B$.
Use scales $R_j=R_0 B^{-j}$ for $0\le j\le H$, starting at a power of
two between $\operatorname{diam}(X)$ and $2\operatorname{diam}(X)$
and ending at the first scale below $d_{\min}$.
Use all groups in Lemma~\ref{m04-lem:window}. At the top, the output
labels $F_\ell$ are the initial labels $g_\ell$. At any later level the
output labels of a family will inherit the representative of the
corresponding initial label. Each output label has at most one parent,
fixed throughout the space, and at each point at most one output label
of each family is positive. Every positive child will have its parent
at value greater than $1/2$ at the same point.

Let $\mathcal L_{j,b,i}$ denote the output labels of family $i$
in group $(j,b)$. At each point $x$ define the average
\begin{equation}\label{m04-eq:quality}
 a_{j,b}(x)=\frac1{m_b}\sum_{i=1}^{m_b}
 \left[\frac{\max_{a\in\mathcal L_{j,b,i}} F_a(x)-0.8}{0.1}\right]_{[0,1]} .
\end{equation}
An empty maximum is zero. If $a_{j,b}(x)\ge0.95$, at least
$0.95m_b$ families have a label of value above $0.8$ at $x$.

\head{Choosing a parent group}
For $j>0$ the eligible indices for the parent group of $(j,b)$ are
\[
 {\cal P}(b)=\{p\in\mathcal B: b/P\le p\le 2b\}.
\]
Let $\iota(p)$ be the position of $p$ in increasing order, starting at
one. Put $G=2+\log_2 P$, an upper bound on $|{\cal P}(b)|$. For each
child family $i$ and eligible index $p$ use independent offsets
$\zeta_{ip}$ on a fine fixed uniform grid in $[0,1/(32G)]$. Put
\[
 Q_p(x)=\left[\frac{a_{j-1,p}(x)-0.93}{0.01}\right]_{[0,1]},
 \qquad t_{ip}(x)=Q_p(x)-\frac{\iota(p)}{16G}+\zeta_{ip},
\]
and define
\[
 w_{ip}(x)=\left[
 \frac{t_{ip}(x)-\max(3/4,\max_{p'\ne p}t_{ip'}(x))}
 {\varepsilon_g}\right]_{[0,1]} .
\]
Empty competing maxima are omitted. Take
$\varepsilon_g=10^{-9}G^{-4}$ and use a uniform grid of
$2^{\lceil\log_2(10^8G^2)\rceil}$ equally spaced offsets in the
specified interval.
Only one weight per family can be positive. A positive weight implies
$a_{j-1,p}>0.93$. Once $Q_p=1$ no larger parent index can have
positive weight, since the penalty between consecutive indices exceeds the
offset range. If any $Q_p=1$, the top score is at least $15/16$.
The probability of no weight one is then at most $10^{-4}$ per family.
Indeed, conditional on one offset in a pair, the probability of a
gap below $\varepsilon_g$ is at most $64 G\varepsilon_g$ plus two
grid point masses. Summing over at most $G^2$ pairs gives the claim.

\head{Choosing a parent label}
For each $p$ use a bipartite graph from Lemma~\ref{m04-lem:colorexp}
on two copies of $[m_p]$, with $\delta=10^{-4}/G$ and maximum degree
$D=O(G^2)$. The permitted parent families for $i$ are the neighbors of
$1+((i-1)\bmod m_p)$. Each parent family occurs at most
$D(1+m_b/m_p)$ times. Whenever $a_{j-1,p}>0.93$, more than $0.93m_p$
parent families have an entry above $0.8$. At most
$\delta(m_b+m_p)$ child families miss all such neighbors, by
dividing into complete periods and one partial period. Summing over
the eligible groups satisfying $a_{j-1,p}>0.93$ accounts for at most
$3\delta G m_b$ exceptions, regardless of the choices of $w$.

Discard parent labels that are identically zero and take empty
maxima in the comparison below as zero. Discarded labels cannot
exceed the threshold $3/4$. For each initial label $\ell$ of family $i$, eligible $p$, and permitted
parent family $u$, draw an independent offset $\xi_{\ell p u}$ uniform
on a fine fixed dyadic grid in $[0,1/16]$. In this comparison let
$r_a(x)=F_a(x)+\xi_{\ell p u}$ for each parent label $a$ of a
permitted family $u$ in group $p$. Put
\begin{align*}
 H_{\ell p a}(x)&=\left[
 \frac{r_a(x)-\max\{3/4,\max_{a'\ne a}r_{a'}(x)\}}{\varepsilon_0}
 \right]_{[0,1]},\\
 F_{\ell p a}(x)&=\min\{g_\ell(x), w_{ip}(x), H_{\ell p a}(x)\}.
\end{align*}
The inner maximum ranges over the other permitted labels in $p$,
and is omitted if empty. A child $(\ell,p,a)$ has parent $a$.
At a point there is at most one positive entry per family, since this
holds at all three stages. A positive child has
$F_a>3/4-1/16>1/2$. These assertions are deterministic.

\head{Bounding the probability that $Z_{j,b}>0$}
Take $\varepsilon_0=10^{-9}D^{-2}$ and use
$2^{\lceil\log_2(10^8D^2)\rceil}$ equally spaced offsets, starting
at zero and omitting the right endpoint. Conditional on the earlier
levels, the group choice and
the initial labels, suppose a fixed family has $w_{ip}=1$, an initial value
equal to one and a permitted parent entry above $0.8$ in $p$.
The highest parent score exceeds $0.8$. A competitor within
$\varepsilon_0$ must be positive before adding the offset. There are
at most $D$ such labels, all in different families. A union bound over
pairs, using the same grid estimate as above, gives probability
at most $10^{-4}$ that no corresponding $H$ is one.

At each $x$ put $I_{0,b}=1$ and, for $j>0$, put
\[
 I_{j,b}=\left[\frac{\max_{p\in{\cal P}(b)}a_{j-1,p}-0.94}{0.01}
 \right]_{[0,1]},\qquad
 Z_{j,b}=I_{j,b}\left[\frac{0.96-a_{j,b}}{0.01}\right]_{[0,1]},
\]
using the same formula for $Z$ at the top. Conditional on the past,
if $I_{j,b}>0$ then at least one eligible $Q_p$ equals one, except
at the top where no parent is needed. Apart from the at most
$3\delta G m_b$ exceptional child families above, each family has an
entry equal to one with probability at least $1-3\cdot10^{-4}$,
by the three probability bounds above. Events for distinct child
families are independent given the past. The graphs on families can all be
fixed before sampling. Thus the probability that fewer than $0.97m_b$
families have such an entry is at most $e^{-c A b}$. Indeed
$3\delta G=0.0003$ and $(1-0.0003)^2-0.97>0.029$, so Hoeffding's
inequality again permits $c=10^{-6}$. In particular
\eqref{m04-eq:rawtail} holds. Generate the hierarchy
by the block procedure of Lemma~\ref{m04-lem:window} and henceforth use
its two deterministic conclusions.

\head{Which ancestors can be used}
At each point set
\[
 u_j=1+\sum_b b Z_{j,b},\qquad
 s_j=\max_{0\le t\le j}2^{t-j}u_t,\qquad
 v_j=\max_{j\le t\le H}P^{j-t}s_t .
\]
All three lie in $[1,1+128K]$. On any interval $I$ of at most $J$
levels we have
\begin{equation}\label{m04-eq:ordsize}
 \sum_{j\in I} v_j(x)\le C K .
\end{equation}
Indeed, this holds for $u$ by~\eqref{m04-eq:failwindow}. Bound each
maximum by a sum and apply the bound on shifted intervals, intersected
with the range of levels, then sum the geometric weights.

We claim $a_{j,b}\ge0.95$ whenever $b\ge 2s_j$. At the top
$a_{0,b}<0.95$ forces $Z_{0,b}=1$, impossible since $b>u_0$.
For $j>0$ the index $\min(2b,b_{\max})$ is eligible and is
at least $2s_{j-1}$ since $s_j\ge s_{j-1}/2$ and
$b_{\max}\ge2(1+128K)$. Hence $I_{j,b}=1$ by induction,
and again $a_{j,b}<0.95$ would imply $Z_{j,b}=1$.
At level $H$ choose the least dyadic index $b\ge 2s_H(x)$
and a label of value above $0.8$ at $x$ in group $(H,b)$.
Such an index exists, and $b\le4s_H(x)$.

Suppose a label in group $(j+1,b)$ has positive value at $x$.
Its parent lies in a group $(j,p)$ with $p\le\max\{b/P,4s_j\}$.
Indeed, if $b/P\ge2s_j$, the first eligible index $b/P$ already
satisfies $Q_{b/P}=1$. Otherwise let $p'$ be the least dyadic
index at least $2s_j$, so $p'\le4s_j$. It either belongs to
$\mathcal P(b)$ with $Q_{p'}=1$ or exceeds every eligible index.
In the first case the comparison of the scores $t_{ip}$ rules
out all indices above $p'$. Iteration proves that every ancestor
at level $j$ of the selected bottom label belongs to a group
with index at most $4v_j(x)$ and has value above $1/2$ there.

\head{Squared changes along the hierarchy}
Fix $x\ne y$, write $\Delta=d(x,y)$ and denote differences between
these points by $\partial$. Let $D'_{j,b,i}$ be the sum of absolute
changes of the output labels of the indicated family, and set
$E_{j,b}=\sum_i (D'_{j,b,i})^2$. Then
\[
 |\partial a_{j,b}|\le\frac{10}{m_b}\sum_i D'_{j,b,i}
 \le10\sqrt{E_{j,b}/m_b}.
\]
We claim that, with numerical constants $C,c_1$ independent of $B,A$,
\begin{equation}\label{m04-eq:ordrec}
 E_{j,b}\le C\sum_i D_{j,b,i}^2+
 C G^{c_1} P\sum_{p\in{\cal P}(b)}E_{j-1,p}
\end{equation}
with the parent term omitted at the top. To see this, only two
output entries of a family can contribute to its change. Each change
is bounded by the sum of the changes of the three arguments of its
minimum. The change in $g_\ell$ is at most $D_{j,b,i}$. For
the change in $w_{ip}$ use
$200\varepsilon_g^{-1}\max_p|\partial a_{j-1,p}|$.
Squaring and summing this bound over $i$ costs at most
$C\varepsilon_g^{-2}\sum_p(m_b/m_p)E_{j-1,p}$.
For the change in $H_{\ell p a}$ use
\[
 2\varepsilon_0^{-1}
 \max_{p,\,u\text{ permitted for }i\text{ in }p} D'_{j-1,p,u}
\]
since the offsets are the same at both points. Bound the square of
the maximum by a sum of squares. Each summand occurs at most
$D(1+m_b/m_p)$ times. Using $m_b/m_p\le P$ and the polynomial
bounds on both inverse widths in $G$ proves~\eqref{m04-eq:ordrec}.

For $T\ge0$ set
\[
 {\cal E}_j(T)=\frac{R_j^2}{K\Delta^2}\sum_{b\le T} E_{j,b},
 \qquad
 {\cal D}_j(T)=\frac{R_j^2}{K\Delta^2}
       \sum_{b\le T}\sum_i D_{j,b,i}^2 .
\]
Any fixed $p$ occurs for at most $G$ child indices, and $p\le2b$.
Consequently
\[
 {\cal E}_j(T)\le C{\cal D}_j(T)+
 \rho\,{\cal E}_{j-1}(2T),\qquad
 \rho=C G^{c_1+1}P/B^2 .
\]
Take $B$ large enough that $\rho<1/4$, possible since $P=2B$.
The squared scale ratio here permits $P>B$. Set terms with indices
outside the level range to zero. For every interval $I$ of at most
$J$ levels and nonnegative integer threshold sequence $(T_j)$, unrolling and
applying~\eqref{m04-eq:energywindow} gives
\[
 \sum_{j\in I}{\cal E}_j(T_j)
 \le C\sum_{k\ge0}\rho^k
       \left(K+2^k\sum_{j\in I}T_j\right)
 \le C'\left(K+\sum_{j\in I}T_j\right).
\]
Here the $k$th estimate uses the shifted interval $I-k$ with
thresholds $2^k T_j$. Cauchy--Schwarz over at most $2A\sum_j T_j$
families shows that whenever $\sum_{j\in I}T_j=O(K)$,
\begin{equation}\label{m04-eq:ordlin}
 \sum_{j\in I}R_j\sum_{b\le T_j}\sum_i D'_{j,b,i}
 \le C K^{3/2}\Delta .
\end{equation}

\head{Variation of $v_j$}
On each interval $I$ as above, we have
\begin{equation}\label{m04-eq:ordenv}
 \sum_{j\in I}R_j|\partial v_j|\le C K^{3/2}\Delta.
\end{equation}
First use $u_j$ in place of $v_j$. Let $T_j$ be the largest $b$
for which $Z_{j,b}$ is positive at either point, or zero if none
exists. Then $\sum_{j\in I}T_j\le256K$ by~\eqref{m04-eq:failwindow}.
The product rule for differences gives
\[
 |\partial u_j|
 \le 100\sum_{b\le T_j} b
 \left(|\partial a_{j,b}|+
       \sum_{p\in{\cal P}(b)}|\partial a_{j-1,p}|\right)
\]
with missing terms omitted. Apply the first bound on
$|\partial a|$ and~\eqref{m04-eq:ordlin} on $I$ and $I-1$, using
thresholds $T_j$ and $2T_j$ respectively. In the second sum use
$b/m_p\le P/A$, at most $G$ repetitions, and $R_j=R_{j-1}/B$.
This proves the bound for $u$. To pass from $u$ to $s$, bound the
change of the maximum by the sum of the changes of its terms. A
backward shift by $k$ gives weight $(2B)^{-k}$ after including the
scale ratio. From $s$ to $v$ a forward shift by $k$ gives weight
$(B/P)^k=2^{-k}$. Both series converge, proving~\eqref{m04-eq:ordenv}.

For counting purposes only, multiply every output label in group
$(j,b)$ by $\theta_b(v_j)=[8v_j/b-1]_{[0,1]}$, denoting the
result by $\widetilde F_a$. This leaves all labels on a chosen
chain unchanged at its point. Put
$W_j(x,y)=\sum_{a\text{ at }j}|\partial\widetilde F_a|$. Then
\begin{equation}\label{m04-eq:ordact}
 \sum_{a\text{ at }j}\widetilde F_a(x)\le C v_j(x),\qquad
 \sum_{j\in I}R_j W_j(x,y)\le C K^{3/2}\Delta .
\end{equation}
Indeed, at $x$ only groups $b<8v_j(x)$ contribute. Use dyadic
summation for the mass bound. The output factors in the variation
estimate are charged by~\eqref{m04-eq:ordlin} with
$T_j=\lceil8\max\{v_j(x),v_j(y)\}\rceil$, whose sum is $O(K)$
by~\eqref{m04-eq:ordsize}. The multiplier changes contribute at most
$\sum_b m_b|\partial\theta_b(v_j)|\le16 A|\partial v_j|$.
To see this integrate the absolute slopes along the interval
between the two $v_j$ values. At most two dyadic indices can have
a nonzero slope at any interior differentiability point, and
$m_b(8/b)=8A$. Now use~\eqref{m04-eq:ordenv}.

\head{One order for all subsets}
Retain every label $a$ with $F_a(x)>0$ at some point $x$.
Attach each label below level zero to its fixed parent and locate
each label at its own representative. A link from level $j>0$
has length at most $2R_j+2R_{j-1}=O(R_j)$ since both labels are
positive at a common point. Add an auxiliary root above the top
labels. For each $x$ attach a distinct leaf to its selected bottom
label. Read these leaves cyclically in any fixed depth-first traversal.

For a subset with at least two points, let $F$ be a comparison
tree with vertices in $X$ of cost $W>0$ containing the subset, for instance a path formed by
deleting one edge of an optimum tour. For any $x_0\in V(F)$ the
number of labels used at level $j$ by the selected chains of the
subset is at most
\[
 C v_j(x_0)+2\sum_{xy\in E(F)}W_j(x,y).
\]
Indeed each used label has $\widetilde F_a>1/2$ at a queried
point. Bound each maximum by its value at $x_0$ plus the sum of the
absolute increments along the tree, then apply~\eqref{m04-eq:ordact}.

Start at the last level with $R_j\ge W$, or at the top if none
exists. Prune all branches that contain no queried leaf. This
preserves the restricted cyclic order. The descendants of each
remaining label at the starting level form a consecutive interval.
A transition between intervals costs at most $\min(W,R_0)$, hence
at most the starting scale. Within each interval, shortcut the
doubled traversal of its remaining subtree. Thus each used label costs
$O(R_j)$ at all included levels. Since the starting scale is at
most $BW$, the terms $C v_j(x_0)$ cost $O(KW)$ by geometric
summation. Below $W/n$ directly count at most $n$ labels per level
for cost $O(W)$. The intervening levels form an interval of length
$O(K)$. Split it into constantly many intervals of length at most
$J$ and apply~\eqref{m04-eq:ordact} on every tree edge, giving cost
$O(K^{3/2}W)$. Edges incident to these leaves cost $O(W)$ since the comparison tree $F$ has at
most $1+W/d_{\min}$ vertices and $R_H<d_{\min}$. This proves the
simultaneous tour guarantee.

\head{Implementation}
There are at most $nm_b$ retained labels per group, and even the
candidate lists before discarding zeros have polynomial size by the
parent rule. Take rational widths and finite rational grids throughout.
The recursion for output labels uses minima, maxima, additions and multiplication by
fixed rational scalars, including the group averaging factors. In
particular the minimum defining the child label never multiplies two
previous-level quantities. The product in $Z$ is computed separately and does not feed back into the labels. A common denominator can be formed from
the preceding one times the denominators for the new data and
scalar operations at this level, repeated up to their bounded depth.
Thus the bit lengths grow only polynomially over all levels. The
number of levels is polynomial in input length. Together with the
block tests and family graph checks this proves Theorem~\ref{m04-thm:ordert}.
\qed

\subsection{Extension to the maximum norm}\label{m04-sec:maxnorm}
\begin{theorem}\label{m04-thm:maxnorm}
Let $X\subset\mathbb R^q$ with distance $d(x,y)=\lVert x-y\rVert_\infty$.
Both problems admit simultaneous ratio $O(K\sqrt{q})$. In particular
the ratio is $O(K^{3/2})$ if $q=O(\log n)$. Given rational coordinates,
preprocessing takes expected polynomial time.
\end{theorem}

We may first reduce $q$ to at most $\binom n2$ by keeping one
maximizing coordinate per pair. This preserves the distances and
keeps $\log(2+q)=O(K)$ in the counts of relevant levels.
It suffices to prove Lemma~\ref{m04-lem:raw} with $q$ in place of $K$
in~\eqref{m04-eq:rawmoment}. In Lemma~\ref{m04-lem:window} change the
denominator in~\eqref{m04-eq:energywindow} accordingly, keeping $J$,
$b_{\max}$ and the right side unchanged. Equivalently bound all
pair variations in terms of $\sqrt{q/K}\,d(x,y)$, still using
the original metric for support, scales and edge lengths. The
two constructions use these bounds linearly after taking square roots,
so their variation terms cost $O(K\sqrt q)$. All other charges are
$O(KW)$ or smaller, which suffices even when $q<K$.
In particular the bound on the largest stopping scale becomes
$R_{j_*}\le C K\sqrt q\,W$. The interval down to $W/n$ still has
$O(K)$ levels since $q\le n^2$. A pair stopping immediately at the
bottom uses only $R_H\le d_{\min}$.

We design a translation density with substantial mass in a cube
and subgaussian control of its log likelihood ratios in every fixed
direction. The construction uses the freedom to smooth all
coordinates by a common amount depending on position.

\begin{lemma}\label{m04-lem:translate}
There is a positive density $p$ on $\mathbb R^q$ with mass at least
$1/e$ on $[-1,1]^q$ and the following property. Put
$p_0(u)=p(u)$, $p_1(u)=p(u-v)$ and $a=C\sqrt q\,\lVert v\rVert_\infty$
for an absolute $C$. For $0<a\le1$ and $h\ge4$, under either density,
\[
 \Pr\left[\left|\log(p_0/p_1)\right|>ha\right]\le 2e^{-h^2/8}.
\]
\end{lemma}

\begin{proof}
\head{A common smoothing parameter}
For $|w|<1$ put $\phi(w)=-4\log(1-w^2)$. For $s>0$ define
\[
 \phi_s(u)=\min_{|w|<1}\left(\phi(w)+\frac{(u-w)^2}{2s}\right).
\]
The unique minimizer solves $u=w+s\phi'(w)$ and
$\phi_s'(u)=(u-w)/s$. Put
$Z_0=\int_{-1}^1 e^{-\phi(w)}\,dw$,
$C_1=Z_0^{-1}\int_{-1}^1\phi''(w)e^{-\phi(w)}\,dw$.
Both are finite positive rational numbers. Indeed,
$\phi''(w)=8(1+w^2)/(1-w^2)^2$.
By this change of variables,
\[
 Z_s=\int_{\mathbb R} e^{-\phi_s(u)}\,du
 =\int_{-1}^1 e^{-\phi(w)-s\phi'(w)^2/2}(1+s\phi''(w))\,dw
 \le Z_0(1+C_1s).
\]
Direct integration gives $Z_0=256/315$ and $C_1=12$.
In this maximum-norm construction take $C_2=64\ge 4C_1$. Use
$s_j=2^j/(C_2q)$ for $j\ge0$ and set
\[
 W_j(u)=\exp\left(-2^j-\sum_{i=1}^q\phi_{s_j}(u_i)\right),
 \qquad W(u)=\max_{j\ge0}W_j(u),\qquad p=W/\!\int W.
\]
The integral of $W$ is at most
$Z_0^q\sum_{j\ge0}e^{-3\cdot2^j/4}<Z_0^q$.
On the open cube, $\phi_s\le\phi$ and the term $W_0$ alone gives
integral at least $e^{-1}Z_0^q$.

Evaluating $\phi_{2s}$ at the minimizer for $\phi_s$ gives
$\phi_{2s}(u)\le\phi_s(u)-s\phi_s'(u)^2/4$. Thus wherever
$W_j(u)=W(u)$, comparison with $W_{j+1}(u)$ shows
\[
 \frac{s_j}{4}\sum_i\phi_{s_j}'(u_i)^2\le2^j,
 \qquad \lVert\nabla\log W_j(u)\rVert_2\le 2\sqrt{C_2 q}.
\]
The maximum is locally over a finite family because $W_j\le e^{-2^j}$.
Along every segment the logarithm is absolutely continuous and
where differentiable along the segment its derivative agrees with
that of an active term. Hence $\log p$ is globally Lipschitz in the
Euclidean norm with this same bound.

\head{Directional changes}
For $U$ drawn from $p$, conditional on the coordinate magnitudes its
signs are independent uniform signs. By Rademacher's theorem the
Lipschitz function $\log p$ is differentiable almost everywhere.
The union of the exceptional set and all its coordinate reflections
is still null. Off this union the gradient transforms by the same
sign changes. Therefore,
with $a=2\sqrt{C_2q}\,\lVert v\rVert_\infty$, for every real $\theta$,
\[
 \mathbb E\exp(\theta\langle\nabla\log p(U),v\rangle)
 \le \exp(\theta^2a^2/2).
\]
Indeed, the conditional expectation is a product of hyperbolic
cosines, each bounded by the exponential of half its squared argument.

Here is the passage from the gradient to a finite displacement.
Let $p_t(u)=p(u-tv)$ and $Y_t=\log(p_0/p_t)$.
For a fixed $\lambda_*\ge1$, set for $0<t\le1$
\[
 \lambda(t)=(1+\lambda_*)/t-1,\quad
 F(t)=\log\int p_0 e^{\lambda(t)Y_t},\qquad
 d\nu_t=p_0e^{\lambda(t)Y_t-F(t)}\,du .
\]
The Lipschitz estimate gives
$|Y_t|\le 2t\sqrt{C_2q}\,\lVert v\rVert_2$, so $tF(t)\to0$ as
$t\downarrow0$. On every compact subinterval of $(0,1]$ it also
gives absolute continuity of $F$ and justifies differentiation
almost everywhere under the integral by dominated convergence.
With $G_t=\partial_t\log p_t$, this yields
\[
 F'(t)=\lambda'(t)\mathbb E_{\nu_t}Y_t
       -\lambda(t)\mathbb E_{\nu_t}G_t .
\]
Under $p_t$, $G_t$ obeys the preceding exponential bound. Jensen's
inequality applied to the likelihood change from $p_t$ to $\nu_t$
gives
\begin{align*}
 -t\lambda(t)\mathbb E_{\nu_t}G_t
 &\le \mathbb E_{\nu_t}\log\frac{d\nu_t}{p_t\,du}
       +\log\mathbb E_{p_t}e^{-t\lambda(t)G_t}\\
 &\le (1+\lambda(t))\mathbb E_{\nu_t}Y_t-F(t)
          +t^2\lambda(t)^2a^2/2 .
\end{align*}
Since $t\lambda'(t)=-(1+\lambda(t))$, we obtain
$(tF(t))'\le (1+\lambda_*-t)^2a^2/2$.
Integration gives $F(1)\le 2\lambda_*^2a^2$.
Choose $\lambda_*=h/(4a)\ge1$ to get the asserted upper tail of
$Y_1$ under $p_0$. On the negative tail $p_0\le p_1$, so reversing
the endpoints controls that tail as well. The argument is symmetric
in the two endpoints.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{m04-thm:maxnorm}]
\head{Sampling at each site}
Use the sampling and score construction of Lemma~\ref{m04-lem:raw},
changing the translation density and the retention rule.
Let $p_z$ be the density of $z+(R/4)U$ with $U$ drawn from
Lemma~\ref{m04-lem:translate}. For each sample independently draw a vector
$(\xi_v)_{v\in X}$ of independent uniform offsets in $[0,1/4]$.
At a given location $Z$, among sites $v$ with
$\lVert Z-v\rVert_\infty\le R/4$ choose the one maximizing
$\log p_v(Z)+\xi_v$, with fixed ties. Retain the sample at $z$ only
if $z$ is this maximizer. Reject the sample if the set is empty.

At fixed $Z$ the probabilities that the respective sites are
selected as maximizers under this common distribution of offsets
sum to at most one. Thus the retained joint intensity in
$(Z,t)$ is bounded by $\lambda$ as before. The interval bound for
unclipped scores holds too, by summing the Jacobian bounds with these
selection probabilities. The draws for distinct samples are independent.
When $\lVert Z-x\rVert_\infty\le R/4$ a maximizer $z$ exists, has
$d(z,x)\le R/2$ and satisfies $p_z(Z)\ge e^{-1/4}p_x(Z)$. The
integral over $0<t\le p_x(Z)/e$ now gives a sum of probabilities of
scores at least one of at least $\lambda/e^2$. With the same
$\lambda,T,\varepsilon$ the failure probability for margin
$2\varepsilon$ is at most
$\exp(-\lambda/e^2)+\lambda e^{-T}+8\lambda^2\varepsilon<10^{-5}$.

In the variation estimate take $a=8\sqrt{C_2 q}\,d(x,y)/R$.
If $a>1$, $D_*\le2$ suffices. Otherwise the bound of
Lemma~\ref{m04-lem:translate} under each endpoint applies to the
likelihood term, integrated against at most $\lambda(p_x+p_y)$.
In this construction take $C_*=2048/\varepsilon$ and put
$Y=D_*R/(C_*\sqrt{q}\,d(x,y))$. For $a\le1$ when all contributing
log ratios have magnitude at most $ha$, the score estimate gives
\[
  Y\le \frac4{2048}\left(\frac{40}{\sqrt q}+64h\right)
       \le (1+h)/4 .
\]
For $a>1$ we have $Y\le128/C_*\le1$. In particular for $h\ge4$,
$\Pr[Y>(1+h)/4]\le4\lambda e^{-h^2/8}$. Integrating this tail yields
\[
 \mathbb E e^{Y^2/16}
 \le e^{25/256}+4\lambda\int_4^\infty
       \frac{1+h}{128}e^{(1+h)^2/256-h^2/8}\,dh
 \le e^{25/256}+4\lambda e^{-7/4}/14<1000,
\]
using $1+h\le2h$ in the integral.

\head{Sampling the density}
Here are details for the bit model. First consider ideal arithmetic.
Truncate the index set at $j_0$ with
\[
 2^{j_0}\ge 100 C_2q^2+P_0K
\]
using the first such power, for a sufficiently large absolute integer
$P_0$. This changes the normalized density by at most
$O(e^{-3\cdot2^{j_0}/4})$ in total variation by the integral bounds.
For arguments with $\lVert u\rVert_\infty\le9$ it does not change
$W(u)$ at all, since $\phi_{s_0}(u_i)\le u_i^2/(2s_0)$.
These are all the arguments needed for likelihood comparisons and
scores, after testing eligibility and support. Normalizing constants
cancel in the comparisons and log ratios.

Write $W^{\circ}=\max_{0\le j\le j_0} W_j$. Choose an index
with probability $r_j=2^{-j-1}$ for $0\le j\le j_0$ by counting
initial zeroes before the first one in $j_0+1$ fair bits.
If all bits are zero, count this as one failed proposal.
For the chosen $s=s_j$, independently draw $q$ scalars $w_i$ on
$(-1,1)$ with density
\[
 \frac{e^{-\phi(w)}(1+s\phi''(w))}{Z_0(1+C_1s)}
\]
and set $u_i=w_i+s\phi'(w_i)$. Accept the proposal with probability
\[
 \frac{e^{-2^j}(1+C_1s)^q}{4r_j}
 \exp\left(-\frac s2\sum_i\phi'(w_i)^2\right)
 \frac{W^{\circ}(u)}{\sum_{k=0}^{j_0}W_k(u)} .
\]
The first factor is at most one by
$e^{-2^j}(1+C_1s)^q\le e^{-3\cdot2^j/4}$, and so are the others.
By the scalar change of variables the accepted density before
normalization is $W^{\circ}/(4Z_0^q)$. Acceptance probability is
at least $1/(4e)$.

\head{Rounding}
For completeness the following bounds give polynomial working
precision. Cap the number of proposals per sample at
$16P_0K$, with ideal cap failure at most
$\exp(-16P_0K/(4e))\le(2n)^{-P_0}$,
using an empty sample on failure. The scalar density on $(-1,1)$ is
a polynomial of fixed degree with bounded coefficients uniformly
in $s$, and on $[-1+\rho,1-\rho]$ it is bounded below by
$c\rho^4$ for $0<\rho<1/2$. Thus outside an event of probability
$O(q\rho)$ per proposal we may invert its rational polynomial
distribution by bisection with loss of only $O(\log(1/\rho))$
guard bits. Use $\rho=(2n+q)^{-P_0}$.
In the finite sampler clamp the scalar quantiles to
$[-1+\rho/2,1-\rho/2]$ and the uniform used inside the score
logarithm to $[\rho/2,1]$. These clamps affect only the exceptional
cases at the precision under consideration. All resulting arguments
$u_i$ have magnitude polynomial in
$n+q$ for fixed $P_0$. The minimizer defining $\phi_s$ is found by
bisection on $w+s\phi'(w)=u$, whose left side has derivative at
least one. Its solution stays an inverse polynomial away from
the endpoints by the explicit formula $\phi'(w)=8w/(1-w^2)$
and $s\ge1/(C_2q)$. Logarithms can be evaluated by range reduction.
In the last acceptance factor subtract the largest log weight before
exponentiating. Thus each acceptance probability is approximable to
$2^{-M}$ error in time polynomial in $n+q+M$ by elementary series
and bisection. Comparing to an independent uniform incurs
$O(2^{-M})$ probability of a different decision.

For the ideal continuous accepted draw under truncation, each
coordinate has bounded marginal density before rounding.
Indeed the integral of $W^{\circ}$ over the other coordinates is
at most $\sum_j e^{-2^j}Z_{s_j}^{q-1}\le Z_0^{q-1}$, and the
normalization is at least $Z_0^q/e$. A face test for a sample
proposed at $z$ and a candidate site $v$ has the normalized form
$|u_i+4(z_i-v_i)/R|\le1$. Use the exact rational translation.
The preceding density bound controls the probability of being
within the rounding tolerance of either face under the ideal law.
For the maximizing-site test, conditional on the ideal sampled location,
the difference of two jittered log weights has bounded density because
of the independent offsets. All tested scores use only log differences
and a logarithm of a uniform, as in Lemma~\ref{m04-lem:raw}. Excluding
uniforms within $\rho$ of zero bounds the latter derivative by
$1/\rho$. For example, require the final absolute errors in acceptance
probabilities, normalized coordinates, perturbed log weights and
scores to be at most
\[
 (2n+q)^{-P_0}\min\{1,\varepsilon/8,\varepsilon d_{\min}/(32R)\}.
\]
The preceding derivative bounds allow this precision with polynomially
many bits, including extra bits for intermediate computations. Take
$P_0$ sufficiently large and round the uniforms to at least the same
precision. First couple one rounded family to the exact sampler
with the truncated proposal law. Outside the exceptional event, all
proposal acceptance, eligibility and maximizing-site decisions agree,
and each score error is below
$\min(\varepsilon/4,\varepsilon d_{\min}/(16R))$.
Couple the accepted locations under truncation to those under the
original law using the total variation estimate above. A union bound
over proposals, samples, coordinates and site comparisons, including
this last coupling error, bounds the total exceptional probability
by $(2n)^{-2000}$. The prescribed score
accuracy has polynomial binary logarithm of its reciprocal because
the coordinates and $R$ are rational. Support is checked exactly.
As in Lemma~\ref{m04-lem:raw} reject any rounded family with a pair
having $\widehat Y>100\sqrt K$. The same estimates give the claimed
moment, coverage and expected polynomial running time. This proves
the theorem.
\end{proof}

\subsection{Scope and consequences}
\head{Other metrics by transfer}
If a map to either of our two classes has distances in
$[d(x,y),D d(x,y)]$, its path system and order transfer with
factor $D$ loss, by comparing each fixed solution in both metrics and
mapping a comparison forest or tour forward. This observation applies
whenever the map is given or can be computed in polynomial time with
the required encoding.


\section*{AI Use Statement}
OpenAI Astra assisted in developing the arguments and in preparing and
revising the exposition of this manuscript through lots of feedbacks and interaction with the author.

\bibliographystyle{plain}
\bibliography{Universal_Tours_and_Fixed_Routes_Second_Revision}
\end{document}